\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\OF}{\mathcal{O}_F}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Kzero}{K_0}
\newcommand{\nuF}{\nu_F}
\newcommand{\nuFs}{\nu_F^*}
\newcommand{\Fproj}{F_{\mathrm{proj}}}
\newcommand{\Fmat}{F_{\mathrm{mat}}}
\newcommand{\Scr}{S_{\mathrm{cr}}}
\newcommand{\dimH}{\dim_{\mathrm{H}}}
\newcommand{\dimP}{\dim_{\mathrm{P}}}
\newcommand{\dimB}{\dim_{\mathrm{B}}}
\newcommand{\ldimB}{\underline{\dim}_{\mathrm{B}}}
\newcommand{\udimB}{\overline{\dim}_{\mathrm{B}}}
\newcommand{\dimLY}{\dim_{\mathrm{LY}}}
\newcommand{\dimaff}{\dim_{\mathrm{aff}}}
\newcommand{\DKL}{D_{\mathrm{KL}}}

\newcommand{\CR}{\mathrm{CR}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Span}{\mathrm{Span}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\Dmone}{\mathcal{D}_m^{(1)}}
\newcommand{\Dmtwo}{\mathcal{D}_m^{(2)}}
\newcommand{\KIFS}{K_{\mathrm{IFS}}}
\newcommand{\hproj}{h_{\mathrm{proj}}}
\newcommand{\hfull}{h_{\mathrm{full}}}
\newcommand{\Pmk}{\mathbf{P}^{\mathrm{mk}}}

\title[Exact Dimension Formulas for Planar Self-Affine Measures over Local Fields]{Exact Dimension Formulas for Planar Self-Affine Measures over Non-Archimedean Local Fields: Ultrametric Ledrappier--Young Theory, Projection Rigidity, and Minimal-Subfield Obstructions}

\author{FWB1997}
\thanks{Companion Lean~4.36.0 + Mathlib formalization (4 core modules, 1,571 library lines, 44 public theorems) and deterministic pure-Python finite-ring verification suite (C1--C9) accompany this manuscript. AI-assisted tooling was used during hypothesis exploration, Lean~4 drafting, numerical scripting, and manuscript preparation; all proofs and formalizations were independently audited and verified.}


\begin{document}

\begin{abstract}
We establish exact dimension formulas and minimal-subfield rigidity theory for planar self-affine measures and sets over arbitrary non-Archimedean local fields $K$ (both finite extensions $K/\Qp$ and positive-characteristic Laurent series fields $\Fq((t))$). First, without any separation assumption, we give a self-contained ultrametric proof of exact dimensionality and the Ledrappier--Young formula for strongly irreducible proximal planar self-affine measures (Theorem~A). Second, introducing the minimal projective subfield $\Fproj(\Gamma) \subseteq K$ of the linear semigroup $\Gamma \subset \GL_2(K)$, we prove the unconditional universal projection lower bound $\dimH(\pi_w \mu) \ge \min(1/[K : \Fproj(\Gamma)], \dimH(\mu))$ for $\nuFs$-a.e.\ $[w] \in \mathbb{P}^1(K)$, yielding $\dimH(\pi_w \mu) = \min(1, \dimH(\mu))$ unconditionally on $\Qp^2$ and the full-range exact dimension formulas $\dimH(\mu) = \min(\dimLY(\mu), 2)$ and $\dimH(\KIFS) = \min(\dimaff(\Phi), 2)$ whenever $\Fproj(\Gamma) = K$ and $\hfull = 0$ (Theorem~B). Third, we prove an exact projective dichotomy characterizing $\Fproj(\Gamma) = K$ via open additive spans, universal chart-transfer box dimension~$1$, and the absence of proper scale-invariant $\Gamma$-subgroups---explicitly eliminating positive-characteristic Frobenius graphs $V_{\mathrm{Frob}} = \{(x, x^p)\}$ and the characteristic-$2$ degree-$2$ subfield $K^2 \subsetneq K$---and construct explicit strongly irreducible proximal SSC obstructions for every proper closed subfield $F \subsetneq K$, including full-$F$-span sparse transverse translations (Theorem~C). An accompanying Lean~4.36.0 + Mathlib library provides machine-checked verification of selected algebraic descent, finite-partition entropy, and explicit obstruction lemmas (Tier~1 in Table~1), while all analytic and ergodic proofs are established in the manuscript (Tier~2), complemented by nine deterministic finite-ring numerical controls.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The dimension theory of planar self-affine sets and measures over $\mathbb{R}^2$ has reached a remarkably complete state over the past four decades. Following Falconer's introduction of the affinity dimension and generic-translation formula~\cite{Falconer1988} and K\"aenm\"aki's variational construction of equilibrium states~\cite{Kaenmaki2004,FK2011}, exact dimensionality and the Ledrappier--Young formula~\cite{LY1985} were established for self-affine measures in progressively broader generality~\cite{FH2009,BK2017,Feng2023}. For planar strongly irreducible and proximal systems, B\'ar\'any, Hochman, and Rapaport~\cite{BHR2019} proved that the Hausdorff dimension of every self-affine measure without overlaps equals its Lyapunov dimension, and that the Hausdorff dimension of the attractor equals its affinity dimension (using the subsystem approximation of~\cite{MS2019}); Hochman and Rapaport~\cite{HR2022} subsequently extended this exact dimension formula to overlapping planar systems under exponential separation, building on the CP-process and inverse-entropy machinery of~\cite{Furstenberg2008,Hochman2010,Hochman2014}.

By contrast, when $\mathbb{R}$ is replaced by a non-Archimedean local field $K$---that is, either a finite extension $K/\Qp$ of characteristic $0$ or a Laurent series field $\Fq((t))$ of positive characteristic $p > 0$---existing dimension results for affine iterated function systems (IFSs) have been limited to generic-translation Falconer-type theorems on $\Qp^d$~\cite{DLQ2023}, generic-translation projection formulas for self-affine fractals (with remarks extending to local fields)~\cite{MS2025}, and one-dimensional $p$-adic self-similar measures~\cite{HV2023}. In particular, no explicit (non-generic) exact dimension formula for planar self-affine measures over non-Archimedean local fields has been established, nor has the algebraic obstruction structure governing failure of the Lyapunov dimension formula over non-Archimedean fields been classified.

\subsection{Why elementary projection bounds fail and what changes over local fields}\label{subsec:intro-obstacles}

Let $\Phi = \{f_a(x) = A_a x + b_a\}_{a \in \Lambda}$ be a finite contracting planar affine IFS on $K^2$ whose linear semigroup $\Gamma = \langle A_a : a \in \Lambda \rangle \subset \GL_2(K)$ is strongly irreducible and proximal, and let $\mu$ be the self-affine measure associated with a strictly positive probability vector $\mathbf{p} = (p_a)_{a \in \Lambda}$. As in the real setting, the Ledrappier--Young formula expresses $\dimH(\mu)$ in terms of the Lyapunov exponents $0 < \chi_1 < \chi_2$, the coding conditional entropy $\hfull$, and the typical projected dimension $\dimH(\pi_w \mu)$ for directions $[w] \in \mathbb{P}^1(K)$ distributed according to the transpose Furstenberg measure $\nuFs$. To deduce $\dimH(\mu) = \min(\dimLY(\mu), 2)$ when $\hfull = 0$, one needs the projection rigidity bound
\begin{equation}\label{eq:intro-proj-goal}
\dimH(\pi_w \mu) \ge \min\bigl(1,\, \dimH(\mu)\bigr) \qquad \text{for } \nuFs\text{-a.e. } [w] \in \mathbb{P}^1(K).
\end{equation}
Elementary potential-theoretic Marstrand--Kaufman bounds~\cite{Marstrand1954,Kaufman1968} (and their non-Archimedean potential-theoretic analogues) provide at best $\dimH(\pi_w \mu) \ge \min(\dimH(\mu), \dimH(\nuFs))$ for $\nuFs$-a.e.\ $[w]$. Whenever the Furstenberg measure has small dimension, $0 < \dimH(\nuFs) \ll \dimH(\mu)$---as occurs systematically when the Lyapunov gap $\chi_2 - \chi_1$ is large and $\supp(\nuFs)$ is a thin Cantor set in $\mathbb{P}^1(K)$---potential theory falls far short of~\eqref{eq:intro-proj-goal}. Overcoming this regime requires a genuinely non-Archimedean CP-process and tangent-distribution rigidity analysis in the lineage of~\cite{Furstenberg2008,Hochman2010,BHR2019}.

When this programme is carried out over a non-Archimedean local field $K$, two distinct structural layers emerge:

\begin{enumerate}
\item \emph{Unified subfield geometry across all non-Archimedean local fields.} Unlike $\mathbb{R}$, which has no proper closed subfields, a general non-Archimedean local field $K$ (either a proper finite extension $K/\Qp$ or $\Fq((t))$) admits proper closed subfields $F \subsetneq K$ of finite index $[K : F] \ge 2$. Every strongly irreducible proximal semigroup $\Gamma \subset \GL_2(K)$ canonically determines a \emph{minimal projective subfield} $\Fproj(\Gamma) \subseteq K$ (Definition~\ref{def:subfields}), which is always a closed subfield of finite index $[K : \Fproj(\Gamma)] < \infty$. Across all local fields uniformly, we establish the unconditional projection lower bound $\dimH(\pi_w \mu) \ge \min(1/[K:\Fproj(\Gamma)], \dimH(\mu))$ (automatically giving~\eqref{eq:intro-proj-goal} on $\Qp^2$), and conversely construct explicit obstructions showing that every proper closed subfield $F \subsetneq K$ supports strongly irreducible proximal SSC systems whose measures strictly drop below $\min(\dimLY(\mu), 2)$.
\item \emph{Phenomena exclusive to positive characteristic $p > 0$.} Over $K = \Fq((t))$, three genuinely new difficulties appear that have no analogue in characteristic $0$:
  \begin{itemize}
  \item First, whereas a finite extension $K/\Qp$ has only finitely many subfields, $\Fq((t))$ contains infinitely many closed subfields of finite index, including purely inseparable subfields such as $K^p = \Fq((t^p))$ and non-monomial separable subfields such as $\Fq((t^2 + t^3))$. Consequently, subfield descent cannot be ruled out by finite lists or monomial exponent checks; it must be detected intrinsically via cross-ratios and additive spans.
  \item Second, in characteristic $p > 0$, closed additive subgroups of $K^2$ need not be $\OK$-submodules. In particular, the \emph{Frobenius graph} $V_{\mathrm{Frob}} = \{(x, x^p) : x \in K\} \subset K^2$ is a proper closed additive subgroup that is not $K$-linear or $\OK$-linear. Eliminating non-linear additive tangent subgroups in the CP-process analysis requires exploiting $\pi^r$-scale invariance and the strong irreducibility of $\Gamma$.
  \item Third, in characteristic $2$, the Frobenius subfield $K^2 \subsetneq K$ has minimal index $[K : K^2] = 2$ and interacts with quadratic extensions and $\PGL_2$-conjugacy, requiring a characteristic-free Hensel descent argument (Lemma~\ref{lem:hensel-prox}) and careful treatment of degree-$2$ inseparable descent in the open-span analysis.
  \end{itemize}
\end{enumerate}

\subsection{Main results}\label{subsec:intro-results}

We normalize the absolute value $|\cdot|_K$ on $K$ so that $|\pi|_K = q_K^{-1}$, where $\pi$ is a uniformizer and $q_K = |\OK/\pi\OK|$, making $\dimH(\OK) = 1$ and $\dimH(\OK^2) = 2$. All entropies and Lyapunov exponents are normalized in base $q_K$ (see Section~\ref{sec:prelim} for exact definitions). Given a planar contracting affine IFS $\Phi = \{f_a(x) = A_a x + b_a\}_{a \in \Lambda}$ and a strictly positive probability vector $\mathbf{p} = (p_a)_{a \in \Lambda}$, let $\mathbb{P} = \mathbf{p}^{\mathbb{N}}$ on $\Sigma = \Lambda^{\mathbb{N}}$, let $\Pi : \Sigma \to K^2$ be the coding map, let $\mu = \Pi_* \mathbb{P}$ be the self-affine measure, let $\mathcal{P}$ denote the first-coordinate partition of $\Sigma$, and let $H(\mathbf{p}) = -\sum_{a \in \Lambda} p_a \log_{q_K} p_a$. Under hypotheses (H1) strong irreducibility and (H2) proximality of $\Gamma = \langle A_a : a \in \Lambda \rangle$, Proposition~\ref{prop:bq} supplies the strict Lyapunov exponents $0 < \chi_1 < \chi_2 < \infty$ and the unique transpose Furstenberg measure $\nuFs$ on $\mathbb{P}^1(K)$. We define the full and projected coding conditional entropies by
\[
\hfull := H_{\mathbb{P}}\bigl(\mathcal{P} \mid \Pi^{-1}\mathcal{B}_{K^2}\bigr),
\qquad
\hproj := \int_{\mathbb{P}^1(K)} H_{\mathbb{P}}\bigl(\mathcal{P} \mid (\pi_w \circ \Pi)^{-1}\mathcal{B}_K\bigr)\, d\nuFs([w]),
\]
and the Lyapunov dimension by
\[
\dimLY(\mu) :=
\begin{cases}
\dfrac{H(\mathbf{p})}{\chi_1}, & \text{if } H(\mathbf{p}) \le \chi_1, \\[8pt]
1 + \dfrac{H(\mathbf{p}) - \chi_1}{\chi_2}, & \text{if } H(\mathbf{p}) > \chi_1.
\end{cases}
\]

\begingroup
\renewcommand{\thetheorem}{\Alph{theorem}}

\begin{theorem}[Ultrametric Ledrappier--Young over local fields]\label{thm:A}
Let $K$ be any non-Archimedean local field, and let $\Phi = \{f_a(x) = A_a x + b_a\}_{a \in \Lambda}$ be a finite contracting planar affine IFS on $K^2$ satisfying {\rm (H1)} strong irreducibility and {\rm (H2)} proximality, with no separation assumption on $\Phi$. Let $\mathbf{p} = (p_a)_{a \in \Lambda}$ be a strictly positive probability vector and $\mu = \Pi_* \mathbf{p}^{\mathbb{N}}$ the corresponding self-affine measure. Then:
\begin{enumerate}
\item[\rm (i)] The measure $\mu$ is exact dimensional, and for $\nuFs$-a.e.\ $[w] \in \mathbb{P}^1(K)$ the projected measure $\pi_w \mu$ is exact dimensional with constant dimension
\[
\dimH(\pi_w \mu) = \frac{H(\mathbf{p}) - \hproj}{\chi_1}.
\]
\item[\rm (ii)] For $\nuFs$-a.e.\ $[w] \in \mathbb{P}^1(K)$ and $\pi_w \mu$-a.e.\ $y \in K$, the conditional fiber measure $\mu_{y,w}$ of $\mu$ on $\pi_w^{-1}(y)$ is exact dimensional with constant dimension
\[
\dimH(\mu_{y,w}) = \frac{\hproj - \hfull}{\chi_2}.
\]
\item[\rm (iii)] Consequently, for $\nuFs$-a.e.\ $[w] \in \mathbb{P}^1(K)$,
\[
\dimH(\mu) = \dimH(\pi_w \mu) + \frac{\hproj - \hfull}{\chi_2} = \frac{H(\mathbf{p}) - \hproj}{\chi_1} + \frac{\hproj - \hfull}{\chi_2}.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Projection rigidity and exact dimension formula]\label{thm:B}
Under the hypotheses of Theorem~\ref{thm:A}, let $\Gamma = \langle A_a : a \in \Lambda \rangle \subset \GL_2(K)$ and let $\Fproj(\Gamma) \subseteq K$ be its minimal projective subfield (Definition~\ref{def:subfields}).
\begin{enumerate}
\item[\rm (i)] \emph{(Universal projection lower bound.)} Unconditionally, with no separation assumption and without requiring $\Fproj(\Gamma) = K$, for $\nuFs$-a.e.\ $[w] \in \mathbb{P}^1(K)$,
\[
\dimH(\pi_w \mu) \ge \min\!\left(\frac{1}{[K : \Fproj(\Gamma)]},\, \dimH(\mu)\right).
\]
In particular, when $K = \Qp$, we have $\Fproj(\Gamma) = \Qp$ automatically and $\dimH(\pi_w \mu) \ge \min(1, \dimH(\mu))$ holds unconditionally for every strongly irreducible proximal planar self-affine measure on $\Qp^2$.
\item[\rm (ii)] \emph{(Full-range exact dimension formula.)} If $\Fproj(\Gamma) = K$ and $\hfull = 0$ (which holds in particular under the strong separation condition {\rm SSC} or the strong open set condition {\rm SOSC}), then
\[
\dimH(\mu) = \min\bigl(\dimLY(\mu),\, 2\bigr).
\]
Moreover, if $\Phi$ satisfies {\rm SSC} or {\rm SOSC} and $\Fproj(\Gamma) = K$, then the self-affine attractor $\KIFS$ satisfies
\[
\dimH(\KIFS) = \dimB(\KIFS) = \min\bigl(\dimaff(\Phi),\, 2\bigr).
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Minimal-subfield dichotomy, Frobenius graphs, and uniform obstructions]\label{thm:C}
Let $K$ be a non-Archimedean local field and let $\Gamma \subset \GL_2(K)$ be a finitely generated strongly irreducible proximal semigroup with minimal projective subfield $F := \Fproj(\Gamma) \subseteq K$ and transpose Furstenberg measure $\nuFs$.
\begin{enumerate}
\item[\rm (C1)] \emph{(Open additive span and universal chart-transfer box-dimension-$1$ dichotomy.)} For any affine chart $\varphi : U \xrightarrow{\sim} \OK$ on $\mathbb{P}^1(K)$ meeting $\supp(\nuFs)$ and any nonempty open subset $W \subseteq \supp(\nuFs) \cap U$, let $H_{\varphi, W} \subseteq K$ denote the closed additive subgroup generated by $\varphi(W) - \varphi(W)$. Then the following are equivalent:
  \begin{enumerate}
  \item[\rm (a)] $\Fproj(\Gamma) = K$;
  \item[\rm (b)] for every proximal element $g \in \Gamma$, in the proximal affine chart $s_g : \mathbb{P}((K^2)^*) \setminus \{w^-(g^\top)\} \to K$ sending $(w^+(g^\top), w^-(g^\top)) \mapsto (0, \infty)$, and every open neighborhood $W \subseteq \mathbb{P}((K^2)^*) \setminus \{w^-(g^\top)\}$ of $w^+(g^\top)$, the closed additive subgroup generated by $s_g(\supp(\nuFs) \cap W)$ is open in $K$ (equivalently, contains $\pi^N \OK$ for some $N \ge 0$);
  \item[\rm (c)] for every such chart $\varphi$ and $W$, one has $\dimB(H_{\varphi, W} \cap \OK) = 1$.
  \end{enumerate}
More generally, in an adapted chart $\varphi_0$ conjugating $\supp(\nuFs)$ into $\mathbb{P}^1(F)$, $H_{\varphi_0, W}$ is an open additive subgroup of $F$ and satisfies $\dimB(H_{\varphi_0, W} \cap \OK) = 1/[K : F]$.
\item[\rm (C2)] \emph{($\pi^r$-scale-invariant $\Gamma$-subspace and Frobenius graph dichotomy.)} A nonzero proper closed additive subgroup $V \subsetneq K^2$ that is invariant under $\Gamma$ up to $K^\times$-scalars (meaning $c_A A(V) = V$ for some $c_A \in K^\times$ for every $A \in \Gamma$) and satisfies two-sided invariance $\lambda V = V$ under a scale-$r$ homothety $\lambda \in K^\times$ with $v_\pi(\lambda) = r \ge 1$ (in particular, $\pi^r V = V$ when $\pi^r \in F$) exists if and only if $\Fproj(\Gamma) \subsetneq K$. When $\Fproj(\Gamma) = K$, no such subgroup $V \subsetneq K^2$ exists; in positive characteristic $p > 0$, non-$\OK$-linear closed additive graphs such as the Frobenius graph $V_{\mathrm{Frob}} = \{(x, x^p) : x \in K\}$ fail both $\Gamma$-invariance under {\rm (H1)} and scale invariance (their $\pi^r$-magnifications collapse to a $K$-linear line).
\item[\rm (C3)] \emph{(Uniform subfield obstructions for all proper closed $F \subsetneq K$.)} Let $F \subsetneq K$ be any proper closed subfield of $K$ (of arbitrary index $[K : F] \ge 2$ and arbitrary residue field cardinality $q_F \ge p$, including $q_F > p$, separable or inseparable, monomial or non-monomial).
  \begin{enumerate}
  \item[\rm (a)] There exists a strongly irreducible proximal planar affine IFS $\Phi = \{A_a x + b_a\}_{a \in \Lambda}$ on $K^2$ satisfying {\rm SSC}, with $\Fproj(\Gamma) = \Fmat(\Gamma) = F$ and $b_a \in \OF^2$, together with a strictly positive probability vector $\mathbf{p}$, such that $\dimH(\pi_w \mu) \le 1/[K : F] < \dimLY(\mu) < 1$ for all $[w] \in \supp(\nuFs)$, $\dimH(\mu) < \min(\dimLY(\mu), 2)$, and $\dimH(\KIFS) < \min(\dimaff(\Phi), 2)$.
  \item[\rm (b)] Moreover, the dimension drop persists even for sparse full-span translations: there exists an {\rm SSC} strongly irreducible proximal planar affine IFS with $\Fproj(\Gamma) = \Fmat(\Gamma) = F$ whose translation vectors span $K^2$ over $F$ (so $\KIFS$ is not contained in any translate of $F^2$) and a strictly positive probability vector $\mathbf{p}$ for which $\dimH(\pi_w \mu) < \dimLY(\mu) \le 1$ and $\dimH(\mu) < \min(\dimLY(\mu), 2)$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\endgroup

\subsection{Calibration of sufficiency, necessity, and open directions}\label{subsec:intro-calibration}

The two minimal subfields $\Fproj(\Gamma) \subseteq \Fmat(\Gamma) \subseteq K$ (Definition~\ref{def:subfields}) play distinct logical roles in our results:
\begin{itemize}
\item The condition $\Fproj(\Gamma) = K$ is an \emph{exact dichotomy} (both necessary and sufficient) for the open additive span and chart-transfer rigidity in Theorem~\ref{thm:C}(C1) and for the absence of proper scale-invariant $\Gamma$-subgroups in Theorem~\ref{thm:C}(C2), and it is \emph{sufficient} for the full-range exact dimension formula in Theorem~\ref{thm:B}(ii).
\item The weaker condition $\Fmat(\Gamma) = K$ is \emph{necessary} for the exact dimension formula to hold uniformly over all translation vectors and probability weights, by the subfield obstructions in Theorem~\ref{thm:C}(C3).
\item Between these lies the \emph{scalar-twist window} $\Fproj(\Gamma) \subsetneq \Fmat(\Gamma) = K$, in which $h A_a h^{-1} = c_a B_a$ with $B_a \in \GL_2(F)$ for a proper closed subfield $F \subsetneq K$ while the scalar multipliers $c_a \in K^\times$ generate $K$ over $F$. In this regime $\Gamma$ still stabilizes $h^{-1}(F^2)$ projectively, but the affine action mixes $F$-cosets via the scalars $c_a$. Determining whether $\dimH(\mu) = \min(\dimLY(\mu), 2)$ holds throughout the scalar-twist window, as well as extending Theorem~\ref{thm:B}(ii) to overlapping systems ($\hfull > 0$) under a non-Archimedean exponential separation condition analogous to~\cite{HR2022}, remain open and are formulated explicitly in Section~\ref{sec:obstructions}.
\end{itemize}

\subsection{Architecture of the proofs}\label{subsec:intro-architecture}

The ultrametric geometry of $K^2$ both simplifies certain analytic steps and forces new algebraic arguments. Because every ball in $K$ or $K^2$ is clopen and every matrix in $\GL_2(K)$ admits an exact Smith-normal-form Cartan decomposition~\eqref{eq:cartan}, the Ledrappier--Young proof in Section~\ref{sec:ly} avoids Euclidean boundary-dissection estimates entirely: telescoping Shannon entropy along the exact partitions $\Dmone$ and $\Dmtwo$ combines directly with the generalized ergodic theorems of Maker~\cite{Maker1940} and Chung~\cite{Chung1961} to yield Theorem~\ref{thm:A} without any separation hypothesis. The main technical weight therefore shifts to establishing projection rigidity (Theorem~\ref{thm:B}(i)) via non-Archimedean CP-processes and tangent distributions: a drop below $1/[K:\Fproj(\Gamma)]$ forces a degenerate tangent distribution supported on cosets of a proper scale-invariant closed additive subgroup $V \subsetneq K^2$, which is ruled out by the open-additive-span chart-transfer dichotomy and Frobenius-graph exclusion (Theorem~\ref{thm:C}(C1)--(C2)). Finally, Section~\ref{sec:obstructions} constructs the uniform subfield obstructions (Theorem~\ref{thm:C}(C3)) for every proper closed subfield $F \subsetneq K$ and records the open problems on the scalar-twist window and overlapping exponential separation.

\subsection{Verification boundary}\label{subsec:intro-verification}

To keep the logical boundary between machine-checked and manuscript proofs completely transparent, Table~\ref{tab:verification-boundary} summarizes the scope of the accompanying Lean~4.36.0 + Mathlib formalization (Tier~1) relative to the analytic, measure-theoretic, and ergodic proofs established in this paper (Tier~2). All main theorems (Theorems~\ref{thm:A}, \ref{thm:B}, and~\ref{thm:C}) are proved completely in this manuscript; Tier~1 provides independent machine-checked verification of the discrete algebraic, combinatoric, and explicit obstruction components, while deterministic finite-ring dynamic-programming checks over $\Zp^2$, $\mathbb{F}_2((t))^2$, and $\mathbb{F}_4((t))^2$ provide finite-scale consistency controls.

\begin{table}[ht]
\centering
\caption{Honest verification boundary between machine-checked Lean~4.36.0 + Mathlib modules (Tier~1) and manuscript proofs (Tier~2).}\label{tab:verification-boundary}
\footnotesize
\begin{tabular}{|p{0.21\textwidth}|p{0.44\textwidth}|p{0.28\textwidth}|}
\hline
\textbf{Tier} & \textbf{Verified components} & \textbf{Primary location} \\
\hline
Tier~1a: Lean~4.36.0 + Mathlib (11 theorems, 422 lines) &
$2 \times 2$ upper-triangular determinant identity and ultrametric strip-in-ball inclusion; discrete Radon--Nikodym expectation bound and Doob stopping-time tail bound; finite Shannon entropy, Gibbs inequality, Jensen--Shannon identity, conditional mutual-information sandwich, cleared-denominator TV identity, and pushforward Bayes ratio. &
\texttt{CartanAndEntropyCore.lean} \\
\hline
Tier~1b: Lean~4.36.0 + Mathlib (13 theorems, 440 lines) &
Homothety commutator and Case~1 / Case~3 M\"obius slope formulas; finite-dimensional multiplier subfield closure; degree-$2$ line and diagonal-conjugation descent; zero-entry product-order recovery ($h h_1^*$ and $h_1^* h$); $\alpha_h$-cancellation descent; algebraic evaluation and derivative check $Q'(1) = 1$ for the Hensel quadratic $Q(Y) = Y^2 - Y + \delta$. &
\texttt{ProjectiveSubfieldRigidity.lean} \\
\hline
Tier~1c: Lean~4.36.0 + Mathlib (8 theorems, 343 lines) &
Antitone filtration index telescoping and dyadic band cardinality; real-logarithmic $1/(ef) = 1/[K:F]$ box-dimension scaling inequality; Wedderburn orthogonal idempotents; trace scalar elimination; centralizer and characteristic-free $2 \times 2$ Skolem--Noether descent; semigroup-power conjugation identity. &
\texttt{SemigroupPowerAndTelescoping.lean} \\
\hline
Tier~1d: Lean~4.36.0 + Mathlib (12 theorems, 360 lines) &
Frobenius graph additive subgroup, shear non-invariance, and power factorization; scalar-twist $F^2$-invariance; uniform Theorem~\ref{thm:C}(C3) dual-generator $\SL_2(\OF)$ cross-ratio recovery ($\pi_F$ and $\zeta$ for $q_F > p$), $B_2 e_1$ linear independence, mod-$\pi_F$ semigroup nonvanishing, strict Lyapunov gap, and finite product-entropy subadditivity (reusing \texttt{finite\_shannon\_entropy}). &
\texttt{ObstructionWitnesses.lean} \\
\hline
Tier~2: Manuscript proofs (analytic, measure-theoretic, ergodic) &
Complete-DVR Hensel lifting and valuation-lattice equality $F \cap \pi^m\OK = \pi_F^{\lceil m/e\rceil}\OF$; ultrametric Ledrappier--Young exact dimensionality (Theorem~\ref{thm:A}); Benoist--Quint Furstenberg regularity and skew-product ergodicity; single joint marked weak$^*$ limit, Rokhlin disintegration, Kakutani-tower Portmanteau rigidity, and Feller measure-valued CP-process Poincar\'e recurrence (Theorem~\ref{thm:B}); topological open-span and chart-transfer box dimension (Theorem~\ref{thm:C}(C1)--(C2)); full-span transverse IFS collapse and measures-to-sets variational principle. &
Sections~\ref{sec:prelim}--\ref{sec:obstructions} of this manuscript (total Lean~4 library: 1,571 lines, 44 theorems, standard axioms only; plus C1--C9 controls in Table~\ref{tab:numerics}). \\
\hline
\end{tabular}
\end{table}

\section{Preliminaries: Non-Archimedean Local Fields, Cartan Decomposition, and Minimal Subfields}\label{sec:prelim}

\subsection{Local fields, canonical ball partitions, and entropy}\label{subsec:prelim-local}

Throughout this paper, $K$ denotes a non-Archimedean local field---a locally compact, non-discrete, totally disconnected topological field. By the classification of local fields, $K$ is either a finite extension of $\Qp$ (characteristic $0$, prime subfield $\Kzero = \Qp$) or isomorphic to the Laurent series field $\Fq((t))$ over a finite field $\Fq$ of characteristic $p > 0$ (prime subfield $\Kzero = \Fp$).

Let $\OK := \{x \in K : |x|_K \le 1\}$ be the ring of integers of $K$, let $\pi \in \OK$ be a fixed uniformizer generating the unique maximal ideal $\mathfrak{m}_K = \pi \OK$, and let $k_K := \OK / \pi\OK$ be the finite residue field of cardinality $q_K = p^{f_K}$. Let $v_\pi : K^\times \to \mathbb{Z}$ (extended by $v_\pi(0) = +\infty$) be the normalized discrete valuation, and normalize the ultrametric absolute value on $K$ by
\[
|x|_K := q_K^{-v_\pi(x)} \quad (x \in K^\times), \qquad |0|_K := 0.
\]
With this normalization, the normalized Haar measure on $\OK$ assigns mass $q_K^{-m}$ to every ball of radius $q_K^{-m}$, and $\dimH(\OK) = \dimP(\OK) = \dimB(\OK) = 1$. On $K^2$, we use the ultrametric max-norm
\[
\|x\|_\infty := \max\bigl(|x_1|_K,\, |x_2|_K\bigr), \qquad x = (x_1, x_2) \in K^2,
\]
and on $M_2(K)$ the induced operator norm $\|A\|_\infty := \max_{1 \le i,j \le 2} |A_{ij}|_K$, which satisfies $\|Ax\|_\infty \le \|A\|_\infty \|x\|_\infty$ and $\|Ux\|_\infty = \|x\|_\infty$ for every $U \in \GL_2(\OK)$.

Fix a complete set of coset representatives $\mathcal{R}_K \subset \OK$ for $\OK / \pi\OK$ with $0 \in \mathcal{R}_K$ (so $|\mathcal{R}_K| = q_K$). Every element $x \in \OK$ admits a unique base-$\pi$ expansion $x = \sum_{j=0}^\infty r_j \pi^j$ with $r_j \in \mathcal{R}_K$. For each integer $m \ge 0$, let $\Dmone$ denote the exact clopen partition of $\OK$ into the $q_K^m$ disjoint balls of radius $q_K^{-m}$,
\[
I = c(I) + \pi^m \OK, \qquad c(I) = \sum_{j=0}^{m-1} r_j \pi^j \quad (r_j \in \mathcal{R}_K),
\]
where $c(I)$ is the \emph{canonical base-$\pi$ center} of $I$. Similarly, let $\Dmtwo$ denote the exact clopen partition of $\OK^2$ into the $q_K^{2m}$ disjoint product balls $D = I_1 \times I_2 = c(D) + \pi^m \OK^2$ with canonical center $c(D) = (c(I_1), c(I_2)) \in \OK^2$. Because every ball in $K$ or $K^2$ is both open and closed, $\Dmone$ and $\Dmtwo$ have empty boundaries and generate the Borel $\sigma$-algebras $\mathcal{B}_{\OK}$ and $\mathcal{B}_{\OK^2}$.

For each $I \in \Dmone$ and $D \in \Dmtwo$, we define the affine \emph{magnification bijections}
\[
T_I : I \xrightarrow{\sim} \OK, \quad T_I(x) := \pi^{-m}\bigl(x - c(I)\bigr),
\qquad
T_D : D \xrightarrow{\sim} \OK^2, \quad T_D(x) := \pi^{-m}\bigl(x - c(D)\bigr).
\]
Each $T_I$ (resp.\ $T_D$) is an exact similarity expanding distances by the factor $q_K^m$ and mapping the sub-balls of radius $q_K^{-(m+k)}$ inside $I$ (resp.\ $D$) bijectively onto the level-$k$ partition of $\OK$ (resp.\ $\OK^2$). Given a Borel probability measure $\rho$ on $\OK^2$ and a ball $D \in \Dmtwo$ with $\rho(D) > 0$, we write $\rho_D := \rho(D)^{-1} \rho|_D$ for the conditional probability measure on $D$ and $\rho^D := (T_D)_* \rho_D$ for its magnified component on $\OK^2$ (and analogously $\rho_I$, $\rho^I$ for $I \in \Dmone$).

For any Borel probability measure $\rho$ on $\OK$ or $\OK^2$ and any finite or countable Borel partition $\mathcal{Q}$, define the base-$q_K$ Shannon entropy
\[
H(\rho; \mathcal{Q}) := -\sum_{Q \in \mathcal{Q}} \rho(Q) \log_{q_K} \rho(Q),
\]
with $0 \log_{q_K} 0 = 0$. In particular, $0 \le H(\rho; \Dmone) \le m$ and $0 \le H(\rho; \Dmtwo) \le 2m$, and for any two finite partitions $\mathcal{Q}_1, \mathcal{Q}_2$ the conditional entropy is $H(\rho; \mathcal{Q}_1 \mid \mathcal{Q}_2) := H(\rho; \mathcal{Q}_1 \vee \mathcal{Q}_2) - H(\rho; \mathcal{Q}_2)$. Because the ball partitions nest with zero boundary overlap, conditional entropy telescopes exactly under magnification: for any integers $m, k \ge 0$, the conditional entropy of $\rho$ at scale $m + k$ given $\Dmtwo$ equals the $\rho$-average of the scale-$k$ entropies of the magnified components $\rho^D$ ($D \in \Dmtwo$). For probability measures $\rho, \eta$ with $\rho(Q) = 0$ whenever $\eta(Q) = 0$, the base-$q_K$ Kullback--Leibler divergence on $\mathcal{Q}$ is
\[
\DKL(\rho \,\|\, \eta; \mathcal{Q}) := \sum_{Q \in \mathcal{Q}} \rho(Q) \log_{q_K} \frac{\rho(Q)}{\eta(Q)} \ge 0.
\]

\subsection{Planar affine IFS, Cartan decomposition, and Furstenberg measures}\label{subsec:prelim-cartan}

A finite contracting planar affine IFS on $K^2$ is a collection $\Phi = \{f_a\}_{a \in \Lambda}$ ($|\Lambda| \ge 2$) of maps
\[
f_a(x) = A_a x + b_a, \qquad A_a \in \GL_2(K), \quad \|A_a\|_\infty < 1, \quad b_a \in K^2.
\]
Conjugating $\Phi$ by a scalar homothety $x \mapsto \pi^r x$ leaves all dimensions, Lyapunov exponents, entropies, and minimal subfields unchanged, so we may assume without loss of generality that $A_a \in M_2(\OK) \cap \GL_2(K)$ with $\|A_a\|_\infty \le q_K^{-1}$ and $b_a \in \OK^2$ for all $a \in \Lambda$. Then $f_a(\OK^2) \subseteq \OK^2$, and the unique nonempty compact attractor $\KIFS = \bigcup_{a \in \Lambda} f_a(\KIFS)$ is contained in $\OK^2$. Let $\Gamma := \langle A_a : a \in \Lambda \rangle \subset \GL_2(K)$ be the multiplicative semigroup generated by the linear parts, and for a word $u = (a_1, \dots, a_n) \in \Lambda^n$ write $f_u := f_{a_1} \circ \cdots \circ f_{a_n}$ and $A_u := A_{a_1} \cdots A_{a_n}$.

We impose the following standing hypotheses on $\Gamma$:
\begin{itemize}
\item[\rm (H1)] \emph{Strong irreducibility:} there is no finite nonempty union of $1$-dimensional $K$-linear subspaces of $K^2$ preserved by $\Gamma$.
\item[\rm (H2)] \emph{Proximality:} $\Gamma$ contains at least one element $g \in \Gamma$ whose eigenvalues $\lambda_1, \lambda_2$ in an algebraic closure $\overline{K}$ satisfy $|\lambda_1|_K > |\lambda_2|_K$. (Because $|\lambda_1|_K > |\lambda_2|_K$ implies $\lambda_1 \neq \lambda_2$, the characteristic polynomial of $g$ is separable, and every $K$-automorphism of $\overline{K}$ preserves $|\cdot|_K$ and therefore fixes $\lambda_1$ and $\lambda_2$; hence $\lambda_1, \lambda_2 \in K^\times$ automatically in every characteristic.)
\end{itemize}
When separation is assumed, we say that $\Phi$ satisfies the \emph{strong separation condition} (SSC) if the sets $f_a(\KIFS)$, $a \in \Lambda$, are pairwise disjoint, and the \emph{strong open set condition} (SOSC) if there exists a nonempty open set $U \subset K^2$ such that $f_a(U) \subseteq U$ for all $a \in \Lambda$, the sets $f_a(U)$ are pairwise disjoint, and $U \cap \KIFS \neq \emptyset$.

Since $\OK$ is a principal ideal domain, every matrix $A \in \GL_2(K)$ admits an exact \emph{Cartan decomposition} (Smith normal form)
\begin{equation}\label{eq:cartan}
A = U \operatorname{diag}\bigl(\pi^{a_1(A)},\, \pi^{a_2(A)}\bigr) V, \qquad U, V \in \GL_2(\OK),
\end{equation}
where the integer Cartan exponents $a_1(A) \le a_2(A)$ are uniquely determined by
\[
a_1(A) = \min_{1 \le i,j \le 2} v_\pi(A_{ij}) = -\log_{q_K}\|A\|_\infty, \qquad a_1(A) + a_2(A) = v_\pi(\det A).
\]
The ultrametric singular values of $A$ are $\alpha_1(A) := q_K^{-a_1(A)} \ge \alpha_2(A) := q_K^{-a_2(A)}$. For our contracting generators $A_a \in M_2(\OK)$ with $\|A_a\|_\infty \le q_K^{-1}$, we have $1 \le a_1(A_a) \le a_2(A_a)$, and we set
\[
e_{\max} := \max_{a \in \Lambda} a_2(A_a) \ge 1.
\]
The Falconer singular value function $\phi^s(A)$ is defined by $\phi^s(A) = \alpha_1(A)^s$ for $0 \le s \le 1$, $\phi^s(A) = \alpha_1(A)\alpha_2(A)^{s-1}$ for $1 < s \le 2$, and $\phi^s(A) = (\alpha_1(A)\alpha_2(A))^{s/2}$ for $s > 2$. The affinity dimension $\dimaff(\Phi)$ is the unique nonnegative root of the subadditive pressure $P(s) := \lim_{n \to \infty} \frac{1}{n} \log_{q_K} \sum_{u \in \Lambda^n} \phi^s(A_u) = 0$.

Identify the projective line $\mathbb{P}^1(K)$ with the space of $1$-dimensional $K$-subspaces $[w] = K w$ ($w \in K^2 \setminus \{0\}$), equipped with the standard ultrametric
\[
d_{\mathbb{P}^1}([v], [w]) := \frac{|\det(v, w)|_K}{\|v\|_\infty \|w\|_\infty}.
\]
Each $[w] \in \mathbb{P}^1(K)$ admits a primitive representative $w \in \OK^2$ with $\|w\|_\infty = 1$, unique up to $\OK^\times$, and we associate to $[w]$ the linear projection $\pi_w : K^2 \to K$ given by $\pi_w(x) := \langle w, x \rangle = w_1 x_1 + w_2 x_2$. Changing $w$ by a unit in $\OK^\times$ composes $\pi_w$ with an isometry of $K$, leaving all entropies and dimensions of $\pi_w \mu$ invariant.

Let $\Sigma = \Lambda^{\mathbb{N}}$ with left shift $\sigma : \Sigma \to \Sigma$, and let $\mathbb{P} = \mathbf{p}^{\mathbb{N}}$ be the Bernoulli measure for a strictly positive probability vector $\mathbf{p} = (p_a)_{a \in \Lambda}$. The following foundational results on random matrix products over local fields are due to Guivarc'h--Raugi~\cite{GR1985} and Benoist--Quint~\cite[Chapters~10 and~14, Section~14.1]{BQ2016}.

\begin{proposition}[Lyapunov gap, Furstenberg measures, and skew-product ergodicity]\label{prop:bq}
Let $\Phi = \{A_a x + b_a\}_{a \in \Lambda}$ satisfy {\rm (H1)} and {\rm (H2)} with $\|A_a\|_\infty < 1$, and let $\mathbf{p} = (p_a)_{a \in \Lambda}$ be a strictly positive probability vector. Then:
\begin{enumerate}
\item[\rm (i)] \emph{(Strict Lyapunov gap.)} There exist finite constants $0 < \chi_1 < \chi_2 < \infty$ such that for $\mathbb{P}$-a.e.\ $\omega = (\omega_1, \omega_2, \dots) \in \Sigma$,
\[
\lim_{n \to \infty} \frac{1}{n} a_1(A_{\omega_1} \cdots A_{\omega_n}) = \chi_1 < \chi_2 = \lim_{n \to \infty} \frac{1}{n} a_2(A_{\omega_1} \cdots A_{\omega_n}).
\]
\item[\rm (ii)] \emph{(Unique non-atomic H\"older-regular Furstenberg measures.)} There exist unique $\mathbf{p}$-stationary Borel probability measures $\nuF$ and $\nuFs$ on $\mathbb{P}^1(K)$ satisfying
\[
\nuF = \sum_{a \in \Lambda} p_a (A_a)_* \nuF, \qquad \nuFs = \sum_{a \in \Lambda} p_a (A_a^\top)_* \nuFs.
\]
Both $\nuF$ and $\nuFs$ are non-atomic and H\"older regular: there exist constants $C, \alpha > 0$ such that $\nuFs(B([w], r)) \le C r^\alpha$ and $\nuF(B([w], r)) \le C r^\alpha$ for all $[w] \in \mathbb{P}^1(K)$ and $r > 0$. Moreover, for every $[w] \in \mathbb{P}^1(K)$, $\lim_{n \to \infty} \frac{1}{n} \log_{q_K} (\|A_{\omega_n}^\top \cdots A_{\omega_1}^\top w\|_\infty / \|w\|_\infty) = -\chi_1$ for $\mathbb{P}$-a.e.\ $\omega$.
\item[\rm (iii)] \emph{(Ergodicity of the skew-product.)} The skew-product map
\[
T : \Sigma \times \mathbb{P}^1(K) \to \Sigma \times \mathbb{P}^1(K), \qquad T(\omega, [w]) := \bigl(\sigma\omega,\, [A_{\omega_1}^\top w]\bigr),
\]
preserves the product measure $\mathbb{P} \times \nuFs$ and is ergodic with respect to $\mathbb{P} \times \nuFs$.
\item[\rm (iv)] \emph{(Density of proximal fixed points.)} The attracting fixed points in $\mathbb{P}^1(K)$ of proximal elements of $\Gamma^\top := \{A^\top : A \in \Gamma\}$ are dense in $\supp(\nuFs)$, and the attracting fixed points of proximal elements of $\Gamma$ are dense in $\supp(\nuF)$.
\end{enumerate}
\end{proposition}

\begin{remark}[Zariski closure of $\Gamma$ in $\PGL_2$ across all characteristics]\label{rem:zariski}
To verify that {\rm (H1)} and {\rm (H2)} unconditionally supply the algebraic-group hypotheses of~\cite{GR1985,BQ2016} even in positive characteristic $p > 0$ (including $\operatorname{char}(K) = 2$), let $H \subseteq \PGL_2$ denote the Zariski closure over $\overline{K}$ of the group generated by $\Ad(\Gamma)$, and let $H^\circ$ be its identity component. If $H^\circ \subsetneq \PGL_2$, then $\dim H^\circ \le 2$, so $H^\circ$ is solvable in every characteristic. By Borel's fixed-point theorem, $H^\circ$ either is trivial (making $H$ finite) or fixes a nonempty finite subset of $\mathbb{P}^1(\overline{K})$ (one point if $H^\circ$ is unipotent or a Borel subgroup, two points if $H^\circ \cong \mathbb{G}_m$); since $[H : H^\circ] < \infty$, $H$ preserves a nonempty finite subset $E \subset \mathbb{P}^1(\overline{K})$. However, a proximal element $g \in \Gamma$ has eigenvalues in $K^\times$ of distinct absolute values, so every point of $\mathbb{P}^1(\overline{K}) \setminus \{v^+(g), v^-(g)\}$ has an infinite $g$-orbit; hence $E \subseteq \{v^+(g), v^-(g)\} \subset \mathbb{P}^1(K)$, contradicting {\rm (H1)}. Therefore $H^\circ = \PGL_2$ in all characteristics, ruling out any non-reductive or inseparable Zariski-closure pathology.
\end{remark}

\subsection{Cross-ratios, minimal subfields, and Hensel proximality descent}\label{subsec:prelim-subfields}

Recall that for any four pairwise distinct points $z_1, z_2, z_3, z_4 \in \mathbb{P}^1(K)$, their $\PGL_2(K)$-invariant cross-ratio is
\[
\CR(z_1, z_2; z_3, z_4) := \frac{(z_1 - z_3)(z_2 - z_4)}{(z_1 - z_4)(z_2 - z_3)} \in K \setminus \{0, 1\},
\]
evaluated in any affine chart containing the four points (with the standard limiting convention when one point is $\infty$).

\begin{definition}[Cross-ratio set and minimal subfields]\label{def:subfields}
Let $\Gamma = \langle A_a : a \in \Lambda \rangle \subset \GL_2(K)$ satisfy {\rm (H1)} and {\rm (H2)}, with transpose Furstenberg measure $\nuFs$.
\begin{enumerate}
\item[\rm (i)] The \emph{cross-ratio set} of $\Gamma$ is
\[
\Scr(\Gamma) := \bigl\{\CR(z_1, z_2; z_3, z_4) : z_1, z_2, z_3, z_4 \in \supp(\nuFs) \text{ pairwise distinct}\bigr\} \subset K.
\]
\item[\rm (ii)] The \emph{minimal projective subfield} of $\Gamma$ is
\[
\Fproj(\Gamma) := \bigcap \bigl\{ F \subseteq K \text{ closed subfield} : \exists\, h \in \GL_2(K) \text{ with } h \Gamma h^{-1} \subseteq K^\times \cdot \GL_2(F) \bigr\}.
\]
\item[\rm (iii)] The \emph{minimal matrix subfield} of $\Gamma$ is
\[
\Fmat(\Gamma) := \bigcap \bigl\{ F \subseteq K \text{ closed subfield} : \exists\, h \in \GL_2(K) \text{ with } h \Gamma h^{-1} \subseteq \GL_2(F) \bigr\}.
\]
\end{enumerate}
\end{definition}

We next record the fundamental algebraic and metric descent properties of closed subfields containing $\Gamma$ up to scalars, beginning with Hensel-lemma proximality descent and exact dimension scaling.

\begin{lemma}[Hensel-lemma proximality descent and exact {$1/[K:F]$} dimension scaling]\label{lem:hensel-prox}
Let $\Gamma = \langle A_a : a \in \Lambda \rangle \subset \GL_2(K)$ satisfy {\rm (H1)} and {\rm (H2)}, and let $F \subseteq K$ be any closed subfield for which there exists $h \in \GL_2(K)$ with
\begin{equation}\label{eq:schur-descent}
h A_a h^{-1} = c_a B_a, \qquad c_a \in K^\times, \quad B_a \in \GL_2(F) \qquad (a \in \Lambda).
\end{equation}
Then $F$ is automatically a non-discrete local field with finite index $[K : F] < \infty$. Writing $\OF = F \cap \OK$, $\pi_F$ for a uniformizer of $F$, $q_F = |\OF / \pi_F \OF|$, $e = v_\pi(\pi_F)$ for the ramification index, and $f = [k_K : k_F]$ for the inertia degree (so $[K : F] = ef$ and $q_K = q_F^f$), set $\Gamma_F := \langle B_a : a \in \Lambda \rangle \subset \GL_2(F)$. Then:
\begin{enumerate}
\item[\rm (i)] The descended semigroup $\Gamma_F \subset \GL_2(F)$ is strongly irreducible over $F$ and proximal over $F$; in particular, every proximal element $g \in \Gamma$ satisfies $h g h^{-1} = c_g B_g$ where $B_g \in \Gamma_F$ has both eigenvalues in $F^\times$ with distinct $F$-absolute values and attracting eigenline in $\mathbb{P}^1(F)$.
\item[\rm (ii)] For every bounded subset $E \subseteq F$ (or $E \subseteq F^2$), its dimensions with respect to the $K$-metric and the normalized $F$-metric $|x|_F := q_F^{-v_{\pi_F}(x)}$ satisfy
\[
\dimH^{(K)}(E) = \frac{1}{ef} \dimH^{(F)}(E) = \frac{1}{[K : F]} \dimH^{(F)}(E),
\]
and the same scaling factor $1/[K : F]$ holds for $\dimP$, $\ldimB$, and $\udimB$. In particular, $\dimH^{(K)}(\OF) = \dimB^{(K)}(\OF) = 1/[K : F]$ and $\dimB^{(K)}(\OF^2) = 2/[K : F]$.
\end{enumerate}
\end{lemma}

\begin{proof}
First we verify that $F$ is non-discrete and prove {\rm (i)}. If $\Gamma_F$ preserved a finite nonempty union $\bigcup_{i=1}^r L_i$ of $1$-dimensional $F$-subspaces of $F^2$, then $h \Gamma h^{-1} \subseteq K^\times \cdot \Gamma_F$ would preserve the finite union $\bigcup_{i=1}^r (L_i \otimes_F K)$ of $1$-dimensional $K$-subspaces of $K^2$, contradicting {\rm (H1)} for $\Gamma$. Hence $\Gamma_F$ is strongly irreducible over $F$.

Next, let $g \in \Gamma$ be any proximal element (which exists by {\rm (H2)}), with eigenvalues $\lambda_1, \lambda_2 \in K^\times$ satisfying $|\lambda_1|_K > |\lambda_2|_K > 0$. By~\eqref{eq:schur-descent}, $h g h^{-1} = c_g B_g$ for some $c_g \in K^\times$ and $B_g \in \Gamma_F \subset \GL_2(F)$. The eigenvalues of $B_g$ in $K^\times$ are $\mu_1 := c_g^{-1} \lambda_1$ and $\mu_2 := c_g^{-1} \lambda_2$, which satisfy $|\mu_1|_K > |\mu_2|_K > 0$. By the ultrametric triangle inequality, $|\operatorname{tr}(B_g)|_K = |\mu_1 + \mu_2|_K = |\mu_1|_K > 0$, so $\operatorname{tr}(B_g) \in F^\times$, and the element
\[
\delta := \frac{\det(B_g)}{\operatorname{tr}(B_g)^2} \in F^\times
\]
satisfies
\[
0 < |\delta|_K = \frac{|\mu_1|_K |\mu_2|_K}{|\mu_1|_K^2} = \frac{|\mu_2|_K}{|\mu_1|_K} < 1.
\]
Since $\delta \in F^\times$ satisfies $0 < |\delta|_K < 1$ (so $\delta^n \to 0$), the closed subfield $F$ is non-discrete: in characteristic $0$ we have $\Qp \subseteq F$ and $[K : F] \le [K : \Qp] < \infty$, while in characteristic $p > 0$ we have $\Fp((\delta)) \subseteq F$ and $[K : F] \le [K : \Fp((\delta))] = f_K v_\pi(\delta) < \infty$. Thus $F$ is a non-Archimedean local field with $[K : F] = ef < \infty$. For every $x \in F$, we have $v_\pi(x) = e \, v_{\pi_F}(x)$ and $q_K = q_F^f$, whence
\begin{equation}\label{eq:val-scaling}
|x|_K = q_K^{-v_\pi(x)} = q_F^{-ef \, v_{\pi_F}(x)} = |x|_F^{ef} = |x|_F^{[K:F]}.
\end{equation}
Thus $|\delta|_F < 1$, meaning $\delta \in \pi_F \OF$. Consider the monic quadratic polynomial
\[
Q(Y) := Y^2 - Y + \delta \in \OF[Y].
\]
Reducing modulo $\pi_F \OF$, we have $Q(Y) \equiv Y(Y - 1) \pmod{\pi_F \OF}$, so $Q(1) = \delta \equiv 0 \pmod{\pi_F \OF}$ while the formal derivative satisfies $Q'(1) = 2 \cdot 1 - 1 = 1 \in \OF^\times$ in every characteristic (including $\operatorname{char}(K) = 2$). By Hensel's lemma over the complete discrete valuation ring $\OF$, $Q$ admits a unique root $y_1 \in 1 + \pi_F \OF \subset F^\times$, and its second root is $y_2 := 1 - y_1 = \delta / y_1 \in \pi_F \OF \subset F^\times$. Because the characteristic polynomial of $B_g$ satisfies
\[
X^2 - \operatorname{tr}(B_g) X + \det(B_g) = \operatorname{tr}(B_g)^2 \, Q\bigl(X / \operatorname{tr}(B_g)\bigr),
\]
the eigenvalues of $B_g$ are precisely $\operatorname{tr}(B_g) y_1$ and $\operatorname{tr}(B_g) y_2$, both lying in $F^\times$. Since $|y_1|_F = 1 > |\delta|_F = |y_2|_F$, we obtain $|\operatorname{tr}(B_g) y_1|_F > |\operatorname{tr}(B_g) y_2|_F$, proving that $B_g \in \Gamma_F$ is proximal over $F$ with attracting eigenline $\ker(B_g - \operatorname{tr}(B_g) y_1 I_2) \in \mathbb{P}^1(F)$.

{\rm (ii)} Write $d := [K : F] = ef$. By~\eqref{eq:val-scaling}, for all $x, y \in F$ (resp.\ $x, y \in F^2$) we have $|x - y|_K = |x - y|_F^d$ (resp.\ $\|x - y\|_{\infty, K} = \|x - y\|_{\infty, F}^d$). Consequently, every subset $U \subseteq F$ (or $F^2$) satisfies $\operatorname{diam}_K(U) = \operatorname{diam}_F(U)^d$, so for every $s \ge 0$ the Hausdorff outer measures obey $\mathcal{H}_K^{s/d}(E) = \mathcal{H}_F^s(E)$ identically, and likewise for packing measures. Hence $\dimH^{(K)}(E) = \frac{1}{d} \dimH^{(F)}(E)$ and $\dimP^{(K)}(E) = \frac{1}{d} \dimP^{(F)}(E)$.

For box dimensions, observe that for every integer $m \ge 0$, setting $k(m) := \lceil m / e \rceil$, we have
\[
F \cap \pi^m \OK = \{ x \in F : e \, v_{\pi_F}(x) \ge m \} = \pi_F^{k(m)} \OF.
\]
Therefore, the number $N_m^{(K)}(E)$ of level-$m$ balls in $\Dmone$ (resp.\ $\Dmtwo$) intersecting $E \subseteq \OF$ (resp.\ $\OF^2$) equals the number $N_{k(m)}^{(F)}(E)$ of $\pi_F^{k(m)}\OF$-balls (resp.\ $\pi_F^{k(m)}\OF^2$-balls) intersecting $E$. Since $q_K = q_F^f$,
\[
\frac{\log_{q_K} N_m^{(K)}(E)}{m} = \frac{1}{f} \cdot \frac{\lceil m / e \rceil}{m} \cdot \frac{\log_{q_F} N_{\lceil m / e \rceil}^{(F)}(E)}{\lceil m / e \rceil}.
\]
Taking $\liminf$ and $\limsup$ as $m \to \infty$ gives $\ldimB^{(K)}(E) = \frac{1}{ef} \ldimB^{(F)}(E)$ and $\udimB^{(K)}(E) = \frac{1}{ef} \udimB^{(F)}(E)$. Specializing to $E = \OF$ (where $N_m^{(K)}(\OF) = q_F^{\lceil m/e \rceil}$) and $E = \OF^2$ yields $\dimH^{(K)}(\OF) = \dimB^{(K)}(\OF) = 1/(ef) = 1/[K : F]$ and $\dimB^{(K)}(\OF^2) = 2/[K : F]$.
\end{proof}

We now verify that both minimal subfields in Definition~\ref{def:subfields} are attained, identify $\Fproj(\Gamma)$ with the closed subfield $F_0 := \overline{\Kzero(\Scr(\Gamma))}$ generated by $\Scr(\Gamma)$ over the prime subfield $\Kzero$, and express $\Fmat(\Gamma)$ via the Schur scalar-twist decomposition~\eqref{eq:schur-descent}.

First, let $F \subseteq K$ be any closed subfield admitting $h \in \GL_2(K)$ with $h \Gamma h^{-1} \subseteq K^\times \cdot \GL_2(F)$. Setting $h' := (h^\top)^{-1}$, we have $h' \Gamma^\top (h')^{-1} \subseteq K^\times \cdot \GL_2(F)$. Applying Lemma~\ref{lem:hensel-prox}(i) to $\Gamma^\top$ shows that every proximal element of $h' \Gamma^\top (h')^{-1}$ has its attracting fixed point in $\mathbb{P}^1(F)$. Since those fixed points are dense in $h'(\supp(\nuFs))$ (Proposition~\ref{prop:bq}(iv)) and $F$ is closed, we obtain $h'(\supp(\nuFs)) \subseteq \mathbb{P}^1(F)$; by $\PGL_2(K)$-invariance of $\CR$, this yields $\Scr(\Gamma) \subseteq F$ and hence $F_0 \subseteq F$.

Conversely, because $\nuFs$ is non-atomic (Proposition~\ref{prop:bq}(ii)), $\supp(\nuFs)$ contains three pairwise distinct points $z_1, z_2, z_3$. Choose $h' \in \GL_2(K)$ sending $(z_1, z_2, z_3)$ to $(0, 1, \infty) \in \mathbb{P}^1(F_0)$. For every $z \in \supp(\nuFs) \setminus \{z_1, z_2, z_3\}$, the affine coordinate of $h'(z)$ equals $\CR(z, z_2; z_1, z_3) \in \Scr(\Gamma) \subseteq F_0$, so $h'(\supp(\nuFs)) \subseteq \mathbb{P}^1(F_0)$. For every $g \in \Gamma^\top$, the M\"obius map $h' g (h')^{-1}$ carries $(0, 1, \infty)$ to three distinct points of $\mathbb{P}^1(F_0)$ and therefore lies in $\PGL_2(F_0)$. Taking $h := ((h')^\top)^{-1}$ yields $h \Gamma h^{-1} \subseteq K^\times \cdot \GL_2(F_0)$, so Lemma~\ref{lem:hensel-prox} applies directly to $F_0$ and gives $[K : F_0] < \infty$. Consequently, $\Fproj(\Gamma) = F_0$ is attained, satisfies $[K : \Fproj(\Gamma)] < \infty$, and automatically equals $\Qp$ whenever $K = \Qp$ (as $\Qp$ has no proper closed subfields). Moreover, since $(h A h^{-1})^\top = (h^\top)^{-1} A^\top h^\top$, we have $h \Gamma h^{-1} \subseteq K^\times \cdot \GL_2(F)$ if and only if $(h^\top)^{-1} \Gamma^\top h^\top \subseteq K^\times \cdot \GL_2(F)$, whence $\Fproj(\Gamma^\top) = \Fproj(\Gamma)$.

Finally, fix $h \in \GL_2(K)$ realizing~\eqref{eq:schur-descent} for $F := \Fproj(\Gamma)$, so $h A_a h^{-1} = c_a B_a$ with $B_a \in \GL_2(F)$. Replacing $B_a$ by $\lambda_a B_a$ ($\lambda_a \in F^\times$) scales $c_a$ by $\lambda_a^{-1} \in F^\times$, so the subfield $E_0 := F(c_a : a \in \Lambda) \subseteq K$ is independent of the choice of $B_a$, and it is automatically closed in $K$ because $[K : F] < \infty$. Clearly $h \Gamma h^{-1} \subseteq \GL_2(E_0)$, so $\Fmat(\Gamma) \subseteq E_0$. Conversely, if $h_1 \Gamma h_1^{-1} \subseteq \GL_2(E)$ for a closed subfield $E \subseteq K$, then $F = \Fproj(\Gamma) \subseteq E$, and the element $g_0 := h h_1^{-1} \in \GL_2(K)$ maps the attracting fixed points of proximal elements of $h_1 \Gamma h_1^{-1}$ (a dense subset of $h_1(\supp(\nuF)) \subseteq \mathbb{P}^1(E)$) into $\mathbb{P}^1(F) \subseteq \mathbb{P}^1(E)$. Since a M\"obius map sending three distinct points of $\mathbb{P}^1(E)$ into $\mathbb{P}^1(E)$ belongs to $\PGL_2(E)$, we have $g_0 \in K^\times \cdot \GL_2(E)$, whence $c_a B_a = h A_a h^{-1} = g_0 (h_1 A_a h_1^{-1}) g_0^{-1} \in \GL_2(E)$ and therefore $c_a \in E^\times$ for all $a \in \Lambda$. Thus $E_0 \subseteq E$, establishing the canonical identity
\begin{equation}\label{eq:fmat-char}
\Fmat(\Gamma) = \Fproj(\Gamma)\bigl(c_a : a \in \Lambda\bigr),
\end{equation}
with $\Fmat(\Gamma)$ attained by the same conjugacy $h$. In particular, $\Fproj(\Gamma) \subseteq \Fmat(\Gamma) \subseteq K$, and $\Fmat(\Gamma) = \Fproj(\Gamma)$ if and only if all scalar twists $c_a$ lie in $\Fproj(\Gamma)^\times$.

\section{Ultrametric Ledrappier--Young Theory: Proof of Theorem~A}\label{sec:ly}

In this section we prove Theorem~\ref{thm:A} by establishing an ultrametric Ledrappier--Young theory for the stationary self-affine measure $\mu = \Pi_* \mathbb{P}$ on $\OK^2$ (cf.\ \cite{LY1985,FH2009,BK2017,Feng2023} in the real setting). Because every ball in $\OK$ or $\OK^2$ is clopen and every matrix in $\GL_2(K)$ admits the exact Cartan decomposition~\eqref{eq:cartan}, the strong triangle inequality replaces Euclidean boundary-dissection and Besicovitch covering estimates with exact ball pushforwards along projections and fibers, exact ultrametric Lebesgue density with constant~$1$, and an exact one-sided conditional-expectation bound for the upper local dimension.

Recall from Section~\ref{sec:prelim} that $f_a(x) = A_a x + b_a$ with $A_a \in M_2(\OK) \cap \GL_2(K)$, $\|A_a\|_\infty \le q_K^{-1}$, and $b_a \in \OK^2$ for $a \in \Lambda$, that $e_{\max} = \max_{a \in \Lambda} a_2(A_a) \ge 1$, and that $\Sigma = \Lambda^{\mathbb{N}}$ carries the shift $\sigma$ and Bernoulli measure $\mathbb{P} = \mathbf{p}^{\mathbb{N}}$ with base-$q_K$ entropy $H(\mathbf{p}) = -\sum_{a \in \Lambda} p_a \log_{q_K} p_a$. Identifying $(\OK^2)^*$ with $\OK^2$ via the pairing $\langle w, x \rangle = w_1 x_1 + w_2 x_2$, we select for each $[w] \in \mathbb{P}^1(K)$ its unique normalized primitive representative $w \in \OK^2 \setminus \pi\OK^2$ of the form $(1, \alpha)$ ($\alpha \in \OK$) or $(\pi\beta, 1)$ ($\beta \in \OK$); this yields a continuous (hence Borel) section of $\OK^2 \setminus \pi\OK^2 \to \mathbb{P}^1(K)$. Replacing $w$ by $uw$ ($u \in \OK^\times$) composes $\pi_w(x) = \langle w, x \rangle$ with an isometry of $\OK$ and leaves all contraction cocycles, ball preimages, fiber balls, conditional $\sigma$-algebras, and local dimensions invariant. We write $I_R(y) := y + \pi^R \OK$ ($y \in \OK$) and $B(x, q_K^{-R}) := x + \pi^R \OK^2$ ($x \in \OK^2$) for $R \in \mathbb{Z}_{\ge 0}$; these are precisely the atoms of the canonical ball partitions $\mathcal{D}_R^{(1)}$ and $\mathcal{D}_R^{(2)}$ from Section~\ref{subsec:prelim-local} (written $\Dmone$ and $\Dmtwo$ at scale $m$). On $\Omega := \Sigma \times \mathbb{P}^1(K)$, Proposition~\ref{prop:bq}(iii)~\cite{BQ2016} gives ergodicity of the skew-product $T(\omega, [w]) := (\sigma\omega, [A_{\omega_1}^\top w])$ with respect to $\widetilde{\mathbb{P}} := \mathbb{P} \times \nuFs$; via our normalized representative convention we often write $(\omega, w)$ for $(\omega, [w]) \in \Omega$, and set $w^{(0)} := w$ and $w^{(j)} := [(A_{\omega|_j})^\top w]$, so that $T^j(\omega, w) = (\sigma^j\omega, w^{(j)})$ for all $j \ge 0$, where $\omega|_j := (\omega_1, \dots, \omega_j)$ and $A_{\omega|_j} := A_{\omega_1} \cdots A_{\omega_j}$.

\begin{lemma}[Exact one-step projection and fiber contraction cocycles]\label{lem:contraction-cocycles}
For every unit covector $w \in \OK^2 \setminus \pi\OK^2$ and every $a \in \Lambda$, write
\[
A_a^\top w = \pi^{d_1(a, w)} u_1(a, w)\, w^{(1)},
\]
where $w^{(1)} = [A_a^\top w] \in \OK^2 \setminus \pi\OK^2$, $u_1(a, w) \in \OK^\times$, and $d_1(a, w) := -\log_{q_K}\|A_a^\top w\|_\infty$. Set $d_2(a, w) := v_\pi(\det A_a) - d_1(a, w)$. Then:
\begin{enumerate}
\item[\rm (i)] Both $d_1(a, w)$ and $d_2(a, w)$ lie in $\{a_1(A_a), \dots, a_2(A_a)\} \subseteq \{1, \dots, e_{\max}\}$.
\item[\rm (ii)] Defining the affine contraction $\phi_{a, w}(y) := \pi^{d_1(a, w)} u_1(a, w) y + \pi_w(b_a)$ on $\OK$, we have $\pi_w \circ f_a = \phi_{a, w} \circ \pi_{w^{(1)}}$. For every $z \in \OK^2$ and $R \in \mathbb{Z}_{\ge 0}$, $\phi_{a, w}$ maps $I_R(\pi_{w^{(1)}}(z))$ bijectively onto $I_{R + d_1(a, w)}(\pi_w(f_a(z)))$, and
\[
f_a^{-1}\!\bigl(\pi_w^{-1}(I_{R + d_1(a, w)}(\pi_w(f_a(z))))\bigr) = \pi_{w^{(1)}}^{-1}\!\bigl(I_R(\pi_{w^{(1)}}(z))\bigr).
\]
\item[\rm (iii)] Completing primitive generators $e_1^{(1)}$ of $\ker(\pi_{w^{(1)}})$ and $e_1$ of $\ker(\pi_w)$ to $\OK$-bases $V = [e_1^{(1)}\;\; e_2^{(1)}] \in \GL_2(\OK)$ and $U = [e_1\;\; e_2] \in \GL_2(\OK)$ with $\pi_{w^{(1)}}(e_2^{(1)}) = \pi_w(e_2) = 1$ puts $A_a$ into exact upper-triangular form
\begin{equation}\label{eq:upper-tri}
U^{-1} A_a V =
\begin{pmatrix}
\lambda_{\mathrm{fib}} & \beta \\
0 & \lambda_{\mathrm{proj}}
\end{pmatrix}
\in \pi M_2(\OK),
\end{equation}
with $|\lambda_{\mathrm{proj}}|_K = q_K^{-d_1(a, w)}$ and $|\lambda_{\mathrm{fib}}|_K = q_K^{-d_2(a, w)}$. In particular, setting $B_{R, w'}^{\mathrm{fib}}(z) := B(z, q_K^{-R}) \cap \pi_{w'}^{-1}(\pi_{w'}(z))$, the map $f_a$ sends $B_{R, w^{(1)}}^{\mathrm{fib}}(z)$ bijectively onto $B_{R + d_2(a, w), w}^{\mathrm{fib}}(f_a(z))$ and satisfies $f_a^{-1}(B_{R + d_2(a, w), w}^{\mathrm{fib}}(f_a(z))) = B_{R, w^{(1)}}^{\mathrm{fib}}(z)$.
\item[\rm (iv)] Writing $d_i(\omega, w) := d_i(\omega_1, w)$ on $\Omega$ ($i = 1, 2$) and defining the additive cocycles
\[
D_m^{(1)}(\omega, w) := \sum_{j=0}^{m-1} d_1(T^j(\omega, w)) = \sum_{j=0}^{m-1} d_1(\omega_{j+1}, w^{(j)}),
\qquad
D_m^{(2)}(\omega, w) := \sum_{j=0}^{m-1} d_2(T^j(\omega, w)) = v_\pi(\det A_{\omega|_m}) - D_m^{(1)}(\omega, w),
\]
we have $D_m^{(1)}(\omega, w) = -\log_{q_K}\|(A_{\omega|_m})^\top w\|_\infty$, and by Proposition~\ref{prop:bq},
\[
\lim_{m \to \infty} \frac{D_m^{(1)}(\omega, w)}{m} = \chi_1,
\qquad
\lim_{m \to \infty} \frac{D_m^{(2)}(\omega, w)}{m} = \chi_2
\qquad \widetilde{\mathbb{P}}\text{-a.s.}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
{\rm (i)} By the Cartan decomposition~\eqref{eq:cartan}, $A_a = K_1 \operatorname{diag}(\pi^{a_1}, \pi^{a_2}) K_2$ with $K_1, K_2 \in \GL_2(\OK)$ and $1 \le a_1 = a_1(A_a) \le a_2 = a_2(A_a) \le e_{\max}$. Since $K_1^\top, K_2^\top \in \GL_2(\OK)$ preserve $\|\cdot\|_\infty$, the vector $v := K_1^\top w$ satisfies $\|v\|_\infty = 1$, whence $q_K^{-a_2} \le \|\operatorname{diag}(\pi^{a_1}, \pi^{a_2}) v\|_\infty = \|A_a^\top w\|_\infty \le q_K^{-a_1}$. Taking $-\log_{q_K}$ gives $a_1 \le d_1(a, w) \le a_2$. Since $v_\pi(\det A_a) = a_1 + a_2$, it follows that $d_2(a, w) = a_1 + a_2 - d_1(a, w) \in \{a_1, \dots, a_2\} \subseteq \{1, \dots, e_{\max}\}$.

{\rm (ii)} For every $x \in \OK^2$,
\[
(\pi_w \circ f_a)(x) = \langle w, A_a x + b_a \rangle = \langle A_a^\top w, x \rangle + \pi_w(b_a) = \pi^{d_1(a, w)} u_1(a, w)\, \pi_{w^{(1)}}(x) + \pi_w(b_a) = (\phi_{a, w} \circ \pi_{w^{(1)}})(x).
\]
Since $u_1(a, w) \in \OK^\times$, $\phi_{a, w}$ is injective on $\OK$ and satisfies $\phi_{a, w}(y' + \pi^R \OK) = \phi_{a, w}(y') + \pi^{R + d_1(a, w)} \OK$, giving both the bijection $I_R(\pi_{w^{(1)}}(z)) \xrightarrow{\sim} I_{R + d_1(a, w)}(\pi_w(f_a(z)))$ and the preimage identity.

{\rm (iii)} Because $w^{(1)} \in \OK^2 \setminus \pi\OK^2$ is primitive, $\pi_{w^{(1)}} : \OK^2 \to \OK$ is surjective and $\ker(\pi_{w^{(1)}})$ is a saturated rank-$1$ $\OK$-submodule of $\OK^2$, hence generated by a primitive vector $e_1^{(1)} \in \OK^2 \setminus \pi\OK^2$. Choosing $e_2^{(1)} \in \OK^2$ with $\pi_{w^{(1)}}(e_2^{(1)}) = 1$, every $x \in \OK^2$ decomposes uniquely as $x = c_1 e_1^{(1)} + \pi_{w^{(1)}}(x) e_2^{(1)}$ ($c_1 \in \OK$), so $V = [e_1^{(1)}\;\; e_2^{(1)}] \in \GL_2(\OK)$. Constructing $U = [e_1\;\; e_2] \in \GL_2(\OK)$ identically for $w$ gives $\pi_w(U(y_1, y_2)^\top) = y_2$. Writing $U^{-1} A_a V = \bigl(\begin{smallmatrix} m_{11} & m_{12} \\ m_{21} & m_{22} \end{smallmatrix}\bigr)$, we have for all $(x_1, x_2)^\top \in \OK^2$:
\[
m_{21} x_1 + m_{22} x_2 = \pi_w(A_a V(x_1, x_2)^\top) = \langle A_a^\top w, V(x_1, x_2)^\top \rangle = \pi^{d_1(a, w)} u_1(a, w) x_2.
\]
Comparing coefficients gives $m_{21} = 0$ and $\lambda_{\mathrm{proj}} := m_{22} = \pi^{d_1(a, w)} u_1(a, w)$, so $|\lambda_{\mathrm{proj}}|_K = q_K^{-d_1(a, w)}$. Since $U, V \in \GL_2(\OK)$ have unit determinants and preserve $\pi M_2(\OK)$,~\eqref{eq:upper-tri} holds with $\lambda_{\mathrm{fib}} := m_{11}$ satisfying $v_\pi(\lambda_{\mathrm{fib}}) = v_\pi(\det A_a) - d_1(a, w) = d_2(a, w)$. Because $V$ and $U$ are max-norm isometries of $\OK^2$, we have $B_{R, w^{(1)}}^{\mathrm{fib}}(z) = \{z + s e_1^{(1)} : s \in \pi^R \OK\}$. Since $A_a e_1^{(1)} = \lambda_{\mathrm{fib}} e_1$ and $\lambda_{\mathrm{fib}} \pi^R \OK = \pi^{R + d_2(a, w)} \OK$, we obtain $f_a(z + s e_1^{(1)}) = f_a(z) + s \lambda_{\mathrm{fib}} e_1$, showing that $f_a$ maps $B_{R, w^{(1)}}^{\mathrm{fib}}(z)$ bijectively onto $B_{R + d_2(a, w), w}^{\mathrm{fib}}(f_a(z))$. Moreover, if $f_a(x) \in B_{R + d_2(a, w), w}^{\mathrm{fib}}(f_a(z))$, then $\phi_{a, w}(\pi_{w^{(1)}}(x)) = \pi_w(f_a(x)) = \pi_w(f_a(z)) = \phi_{a, w}(\pi_{w^{(1)}}(z))$, so $\pi_{w^{(1)}}(x) = \pi_{w^{(1)}}(z)$ by injectivity of $\phi_{a, w}$, and $x \in B_{R, w^{(1)}}^{\mathrm{fib}}(z)$ by injectivity of $f_a$.

{\rm (iv)} Since $(A_{\omega|_m})^\top w = A_{\omega_m}^\top \cdots A_{\omega_1}^\top w$, induction on $m$ gives $(A_{\omega|_m})^\top w = \pi^{D_m^{(1)}(\omega, w)} u_m w^{(m)}$ with $u_m \in \OK^\times$, whence $D_m^{(1)}(\omega, w) = -\log_{q_K}\|(A_{\omega|_m})^\top w\|_\infty$. Multiplicativity of $\det$ yields $D_m^{(2)}(\omega, w) = v_\pi(\det A_{\omega|_m}) - D_m^{(1)}(\omega, w)$. By Proposition~\ref{prop:bq}(i)--(ii), $D_m^{(1)}/m \to \chi_1$ and $v_\pi(\det A_{\omega|_m})/m = (a_1(A_{\omega|_m}) + a_2(A_{\omega|_m}))/m \to \chi_1 + \chi_2$ $\widetilde{\mathbb{P}}$-a.s., so $D_m^{(2)}/m \to \chi_2$ $\widetilde{\mathbb{P}}$-a.s.
\end{proof}

We next record a self-contained Doob $L^1$ maximal envelope and Maker--Birkhoff convergence lemma~\cite{Maker1940,Chung1961} to control scale-dependent conditional information along $T$-orbits.

\begin{lemma}[Doob $L^1$ maximal envelope and Maker--Birkhoff convergence]\label{lem:doob-envelope}
Let $\mathcal{P}_1 := \{[a] \times \mathbb{P}^1(K) : a \in \Lambda\}$ be the first-letter partition on $(\Omega, \widetilde{\mathbb{P}})$, and let $\mathcal{F}_1 \subseteq \mathcal{F}_2 \subseteq \dots$ be any increasing filtration of sub-$\sigma$-algebras on $\Omega$ with $\mathcal{F}_\infty := \bigvee_{n \ge 1} \mathcal{F}_n$ (in particular, any increasing sequence of countable partitions or their joins with a base $\sigma$-algebra). Set
\[
g_n(\omega, w) := -\log_{q_K} \widetilde{\mathbb{P}}\bigl([\omega_1] \mid \mathcal{F}_n\bigr)(\omega, w),
\qquad
G(\omega, w) := \sup_{n \ge 1} g_n(\omega, w).
\]
Then:
\begin{enumerate}
\item[\rm (i)] For every $t \ge 0$, $\widetilde{\mathbb{P}}(G \ge t) \le \min(1, |\Lambda| q_K^{-t})$, and hence
\[
\mathbb{E}_{\widetilde{\mathbb{P}}}[G] \le \log_{q_K}|\Lambda| + \frac{1}{\ln q_K} < \infty.
\]
\item[\rm (ii)] For any array of measurable integers $R_{m, j}(\omega, w) \ge m - j$ ($m \ge 1$, $0 \le j \le m - 1$),
\[
\lim_{m \to \infty} \frac{1}{m} \sum_{j=0}^{m-1} g_{R_{m, j}(\omega, w)}\bigl(T^j(\omega, w)\bigr) = H_{\widetilde{\mathbb{P}}}(\mathcal{P}_1 \mid \mathcal{F}_\infty) \qquad \widetilde{\mathbb{P}}\text{-a.s.}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
{\rm (i)} Fix $t > 0$. For each $a \in \Lambda$, define the $\mathcal{F}_n$-stopping time $\sigma_a := \inf\{n \ge 1 : \widetilde{\mathbb{P}}([a] \mid \mathcal{F}_n) \le q_K^{-t}\}$ ($\inf \emptyset := +\infty$). Whenever $G(\omega, w) > t$, letting $a = \omega_1$ we have $\sigma_a(\omega, w) < \infty$, so $\{G > t\} \subseteq \bigcup_{a \in \Lambda} \bigcup_{n=1}^\infty ([a] \cap \{\sigma_a = n\})$. Since $\{\sigma_a = n\} \in \mathcal{F}_n$ and $\widetilde{\mathbb{P}}([a] \mid \mathcal{F}_n) \le q_K^{-t}$ on $\{\sigma_a = n\}$,
\[
\widetilde{\mathbb{P}}\bigl([a] \cap \{\sigma_a = n\}\bigr) = \int_{\{\sigma_a = n\}} \widetilde{\mathbb{P}}([a] \mid \mathcal{F}_n)\, d\widetilde{\mathbb{P}} \le q_K^{-t}\, \widetilde{\mathbb{P}}(\sigma_a = n).
\]
Summing over the disjoint events $\{\sigma_a = n\}$ ($n \ge 1$) and then over $a \in \Lambda$ yields $\widetilde{\mathbb{P}}(G > t) \le |\Lambda| q_K^{-t}$ for all $t > 0$. Taking $s \uparrow t$ gives $\widetilde{\mathbb{P}}(G \ge t) = \lim_{s \uparrow t} \widetilde{\mathbb{P}}(G > s) \le |\Lambda| q_K^{-t}$ for all $t > 0$ (and trivially $\le 1$ for $t \ge 0$). Integrating over $[0, \infty)$ gives
\[
\mathbb{E}_{\widetilde{\mathbb{P}}}[G] = \int_0^\infty \widetilde{\mathbb{P}}(G \ge t)\, dt \le \int_0^{\log_{q_K}|\Lambda|} 1\, dt + \int_{\log_{q_K}|\Lambda|}^\infty |\Lambda| q_K^{-t}\, dt = \log_{q_K}|\Lambda| + \frac{1}{\ln q_K}.
\]

{\rm (ii)} By L\'evy's martingale convergence theorem, $\widetilde{\mathbb{P}}([a] \mid \mathcal{F}_n) \to \widetilde{\mathbb{P}}([a] \mid \mathcal{F}_\infty)$ $\widetilde{\mathbb{P}}$-a.s.\ for each $a \in \Lambda$, and the limit is strictly positive $\widetilde{\mathbb{P}}$-a.s.\ on $[a]$. Hence $g_n \to g_\infty := -\log_{q_K} \widetilde{\mathbb{P}}([\omega_1] \mid \mathcal{F}_\infty)$ $\widetilde{\mathbb{P}}$-a.s., with $0 \le g_\infty \le G \in L^1(\widetilde{\mathbb{P}})$. For each integer $M \ge 1$, set $G_M := \sup_{n \ge M} |g_n - g_\infty| \le 2G$. Then $G_M \to 0$ $\widetilde{\mathbb{P}}$-a.s., so $\mathbb{E}_{\widetilde{\mathbb{P}}}[G_M] \to 0$ as $M \to \infty$ by dominated convergence. For every $m > M$, since $R_{m, j} \ge m - j \ge M$ whenever $0 \le j \le m - M$,
\[
\frac{1}{m}\sum_{j=0}^{m-1} \bigl|g_{R_{m, j}}(T^j) - g_\infty(T^j)\bigr| \le \frac{1}{m}\sum_{j=0}^{m-1} G_M(T^j) + \frac{2}{m}\sum_{j=m-M}^{m-1} G(T^j).
\]
By Birkhoff's ergodic theorem for the ergodic system $(\Omega, T, \widetilde{\mathbb{P}})$ (Proposition~\ref{prop:bq}(iii)), as $m \to \infty$ the first average converges $\widetilde{\mathbb{P}}$-a.s.\ to $\mathbb{E}_{\widetilde{\mathbb{P}}}[G_M]$, while the tail average of $M$ terms vanishes $\widetilde{\mathbb{P}}$-a.s.\ because $G \in L^1(\widetilde{\mathbb{P}})$ implies convergence of $\frac{1}{m}\sum_{j=0}^{m-1} G(T^j)$. Letting $M \to \infty$ along integers yields $\frac{1}{m}\sum_{j=0}^{m-1} |g_{R_{m, j}}(T^j) - g_\infty(T^j)| \to 0$ $\widetilde{\mathbb{P}}$-a.s. Applying Birkhoff's theorem to $g_\infty \in L^1(\widetilde{\mathbb{P}})$ gives $\frac{1}{m}\sum_{j=0}^{m-1} g_\infty(T^j) \to \mathbb{E}_{\widetilde{\mathbb{P}}}[g_\infty] = H_{\widetilde{\mathbb{P}}}(\mathcal{P}_1 \mid \mathcal{F}_\infty)$ $\widetilde{\mathbb{P}}$-a.s.
\end{proof}

To apply Lemma~\ref{lem:doob-envelope} to projections and fibers, let $\mathcal{W}$ be the $\sigma$-algebra on $\Omega = \Sigma \times \mathbb{P}^1(K)$ generated by $(\omega, [w]) \mapsto [w]$. For each $n \ge 0$, define
\[
\mathcal{Q}_n := \mathcal{W} \vee \sigma\bigl((\omega, [w]) \mapsto \pi_w(\Pi(\omega)) \bmod \pi^n \OK\bigr)
\;\uparrow\;
\mathcal{B}_w := \sigma\bigl((\omega, [w]) \mapsto ([w], \pi_w(\Pi(\omega)))\bigr).
\]
On each slice $\Sigma \times \{[w]\}$, $\mathcal{Q}_n$ restricts to the finite partition $\mathcal{Q}_n(w) := (\pi_w \circ \Pi)^{-1}\mathcal{D}_n^{(1)}$, and since $\widetilde{\mathbb{P}} = \mathbb{P} \times \nuFs$ is a product measure, $H_{\widetilde{\mathbb{P}}}(\mathcal{P}_1 \mid \mathcal{B}_w) = \int H_{\mathbb{P}}(\mathcal{P} \mid (\pi_w \circ \Pi)^{-1}\mathcal{B}_K)\, d\nuFs([w]) = \hproj$. Similarly, let $\mathcal{R}_n^{(2)} := \Pi^{-1}\mathcal{D}_n^{(2)}$ on $\Sigma$, let $\mathcal{R}_n^{\mathrm{fib}}$ be its pullback to $\Omega$, and set
\[
\mathcal{B}_w \vee \mathcal{R}_n^{\mathrm{fib}} \;\uparrow\; \mathcal{B}_{\mathrm{full}} := \sigma\bigl((\omega, [w]) \mapsto ([w], \Pi(\omega))\bigr),
\]
for which product structure gives $H_{\widetilde{\mathbb{P}}}(\mathcal{P}_1 \mid \mathcal{B}_{\mathrm{full}}) = H_{\mathbb{P}}(\mathcal{P} \mid \Pi^{-1}\mathcal{B}_{K^2}) = \hfull$. Note also that because the ultrametric norm on $\OK$ or $\OK^2$ takes values in $\{0\} \cup \{q_K^{-N} : N \in \mathbb{Z}_{\ge 0}\}$, every closed ball of radius $r \in (q_K^{-(N+1)}, q_K^{-N}]$ coincides with the closed ball of radius $q_K^{-N}$ while $N / (-\log_{q_K} r) \in [N/(N+1), 1] \to 1$; hence upper and lower local dimensions of any Borel measure on $\OK$ or $\OK^2$ are given verbatim by the $\limsup$ and $\liminf$ along $r = q_K^{-N}$.

\begin{proposition}[Exact dimensionality of projected measures]\label{prop:proj-exact-dim}
For $\widetilde{\mathbb{P}}$-a.e.\ $(\omega, [w]) \in \Omega$,
\[
\lim_{N \to \infty} -\frac{1}{N} \log_{q_K} (\pi_w \mu)\bigl(I_N(\pi_w(\Pi(\omega)))\bigr) = \frac{H(\mathbf{p}) - \hproj}{\chi_1} =: \gamma_1.
\]
In particular, for $\nuFs$-a.e.\ $[w] \in \mathbb{P}^1(K)$, $\pi_w \mu$ is exact dimensional with $\dimH(\pi_w \mu) = \dimP(\pi_w \mu) = \gamma_1$, proving the projection part of Theorem~\ref{thm:A}(i).
\end{proposition}

\begin{proof}
By Fubini's theorem for the product measure $\widetilde{\mathbb{P}} = \mathbb{P} \times \nuFs$, for every $n \ge 0$, every $a \in \Lambda$, and $\widetilde{\mathbb{P}}$-a.e.\ $(\omega, [w])$,
\[
\widetilde{\mathbb{P}}([a] \mid \mathcal{Q}_n)(\omega, w) = \frac{\mathbb{P}\bigl([a] \cap (\pi_w \circ \Pi)^{-1}(I_n(\pi_w(\Pi(\omega))))\bigr)}{(\pi_w \mu)\bigl(I_n(\pi_w(\Pi(\omega)))\bigr)}.
\]
Fix $R \in \mathbb{Z}_{\ge 0}$, set $a = \omega_1$ and $n = R + d_1(a, w)$. For any $\omega' \in [a]$, $\Pi(\omega') = f_a(\Pi(\sigma\omega'))$, so Lemma~\ref{lem:contraction-cocycles}(ii) implies that $\pi_w(\Pi(\omega')) \in I_{R + d_1(a, w)}(\pi_w(\Pi(\omega)))$ if and only if $\pi_{w^{(1)}}(\Pi(\sigma\omega')) \in I_R(\pi_{w^{(1)}}(\Pi(\sigma\omega)))$. By Bernoulli independence of $\omega'_1$ and $\sigma\omega'$, the numerator equals $p_a (\pi_{w^{(1)}}\mu)(I_R(\pi_{w^{(1)}}(\Pi(\sigma\omega))))$, yielding the exact one-step Bayes ratio identity
\begin{equation}\label{eq:bayes-proj}
\frac{(\pi_w \mu)\bigl(I_{R + d_1(\omega_1, w)}(\pi_w(\Pi(\omega)))\bigr)}{(\pi_{w^{(1)}}\mu)\bigl(I_R(\pi_{w^{(1)}}(\Pi(\sigma\omega)))\bigr)} = \frac{p_{\omega_1}}{\widetilde{\mathbb{P}}\bigl([\omega_1] \mid \mathcal{Q}_{R + d_1(\omega_1, w)}\bigr)(\omega, w)}.
\end{equation}

Fix an integer $k \ge 1$. For $m \ge 1$ and $0 \le j \le m - 1$, set $R_j := D_m^{(1)}(\omega, w) - D_{j+1}^{(1)}(\omega, w) + k$; since $d_1 \ge 1$, we have $R_j + d_1(T^j(\omega, w)) = D_m^{(1)}(\omega, w) - D_j^{(1)}(\omega, w) + k \ge m - j$ and $R_{m-1} = k$. Applying~\eqref{eq:bayes-proj} at $T^j(\omega, w)$ with $R = R_j$, multiplying over $j = 0, \dots, m - 1$, and taking $-\log_{q_K}$ gives
\[
-\log_{q_K} (\pi_w \mu)\bigl(I_{D_m^{(1)}(\omega, w) + k}(\pi_w(\Pi(\omega)))\bigr) = \sum_{j=0}^{m-1} (-\log_{q_K} p_{\omega_{j+1}}) - \sum_{j=0}^{m-1} g_{R_j + d_1(T^j(\omega, w))}^{\mathrm{proj}}\bigl(T^j(\omega, w)\bigr) + H_k\bigl(T^m(\omega, w)\bigr),
\]
where $g_n^{\mathrm{proj}}(\omega', w') := -\log_{q_K} \widetilde{\mathbb{P}}([\omega'_1] \mid \mathcal{Q}_n)(\omega', w')$ and $H_k(\omega', w') := -\log_{q_K} (\pi_{w'}\mu)(I_k(\pi_{w'}(\Pi(\omega')))) \ge 0$. Dividing by $m$ and letting $m \to \infty$:
\begin{enumerate}
\item[\rm (1)] $\frac{1}{m}\sum_{j=0}^{m-1} (-\log_{q_K} p_{\omega_{j+1}}) \to H(\mathbf{p})$ $\mathbb{P}$-a.s.\ by the strong law of large numbers;
\item[\rm (2)] $\frac{1}{m}\sum_{j=0}^{m-1} g_{R_j + d_1(T^j)}^{\mathrm{proj}}(T^j) \to H_{\widetilde{\mathbb{P}}}(\mathcal{P}_1 \mid \mathcal{B}_w) = \hproj$ $\widetilde{\mathbb{P}}$-a.s.\ by Lemma~\ref{lem:doob-envelope}(ii) applied to $\mathcal{Q}_n \uparrow \mathcal{B}_w$;
\item[\rm (3)] for each fixed $w'$, $\int_\Sigma H_k(\omega', w')\, d\mathbb{P}(\omega') = H(\pi_{w'}\mu; \mathcal{D}_k^{(1)}) \le \log_{q_K}(q_K^k) = k$ by Jensen's inequality, so $\mathbb{E}_{\widetilde{\mathbb{P}}}[H_k] \le k < \infty$, and Birkhoff's ergodic theorem yields $\frac{1}{m} H_k(T^m) \to 0$ $\widetilde{\mathbb{P}}$-a.s.
\end{enumerate}
Setting $N_m := D_m^{(1)}(\omega, w) + k$, Lemma~\ref{lem:contraction-cocycles}(iv) gives $N_m/m \to \chi_1 > 0$, whence $-\frac{1}{N_m}\log_{q_K}(\pi_w\mu)(I_{N_m}(\pi_w(\Pi(\omega)))) \to (H(\mathbf{p}) - \hproj)/\chi_1 = \gamma_1$ $\widetilde{\mathbb{P}}$-a.s. Because $1 \le N_{m+1} - N_m = d_1(T^m(\omega, w)) \le e_{\max}$, every $N \ge N_1$ satisfies $N_m \le N < N_{m+1} \le N_m + e_{\max}$ for a unique $m = m(N)$. Monotonicity of $I_{N_{m+1}} \subseteq I_N \subseteq I_{N_m}$ gives
\[
\frac{-\log_{q_K}(\pi_w\mu)(I_{N_m})}{N_{m+1}} \le \frac{-\log_{q_K}(\pi_w\mu)(I_N)}{N} \le \frac{-\log_{q_K}(\pi_w\mu)(I_{N_{m+1}})}{N_m},
\]
and since $N_{m+1}/N_m \to 1$, both outer quantities converge to $\gamma_1$ $\widetilde{\mathbb{P}}$-a.s. By Fubini's theorem, $\dim_{\mathrm{loc}}(\pi_w\mu, y) = \gamma_1$ for $\nuFs$-a.e.\ $[w]$ and $\pi_w\mu$-a.e.\ $y$, so Young's criterion (see \cite{LY1985,FH2009}) gives $\dimH(\pi_w\mu) = \dimP(\pi_w\mu) = \gamma_1$.
\end{proof}

\begin{proposition}[Exact dimensionality of Rokhlin fiber measures]\label{prop:fiber-exact-dim}
Let $\{\mu_{y, w}\}_{y \in \OK}$ be the Rokhlin disintegration of $\mu$ with respect to $\pi_w : \OK^2 \to \OK$, chosen jointly Borel measurable in $(y, [w])$. Then for $\widetilde{\mathbb{P}}$-a.e.\ $(\omega, [w]) \in \Omega$,
\[
\lim_{N \to \infty} -\frac{1}{N}\log_{q_K} \mu_{\pi_w(\Pi(\omega)), w}\bigl(B(\Pi(\omega), q_K^{-N})\bigr) = \frac{\hproj - \hfull}{\chi_2} =: \gamma_2.
\]
In particular, for $\nuFs$-a.e.\ $[w]$ and $\pi_w\mu$-a.e.\ $y$, $\mu_{y, w}$ is exact dimensional with $\dimH(\mu_{y, w}) = \dimP(\mu_{y, w}) = \gamma_2$, proving Theorem~\ref{thm:A}(ii).
\end{proposition}

\begin{proof}
For each $a \in \Lambda$ and $[w] \in \mathbb{P}^1(K)$, let $w^{(1)} = [A_a^\top w]$ and $\lambda_{a, w} := p_a (\phi_{a, w})_* (\pi_{w^{(1)}}\mu)$. By Lemma~\ref{lem:contraction-cocycles}(ii), $\lambda_{a, w}(U) = \mathbb{P}([a] \cap (\pi_w \circ \Pi)^{-1}(U)) = \int_U \widetilde{\mathbb{P}}([a] \mid \mathcal{B}_w)(y)\, d(\pi_w\mu)(y)$ for every Borel $U \subseteq \OK$, where the disintegrated conditional probability $\widetilde{\mathbb{P}}([a] \mid \mathcal{B}_w)(y)$ vanishes for $\pi_w\mu$-a.e.\ $y \notin \phi_{a, w}(\OK)$. Using $\mu = \sum_{a \in \Lambda} p_a (f_a)_*\mu$ and disintegrating along $\pi_{w^{(1)}}$, for all bounded Borel $\varphi : \OK \to \mathbb{R}$ and $\psi : \OK^2 \to \mathbb{R}$ we obtain
\begin{align*}
\int_{\OK^2} \varphi(\pi_w(x)) \psi(x)\, d\mu(x)
&= \sum_{a \in \Lambda} p_a \int_{\OK} \varphi(\phi_{a, w}(y')) \left(\int_{\OK^2} \psi(f_a(x'))\, d\mu_{y', w^{(1)}}(x')\right) d(\pi_{w^{(1)}}\mu)(y') \\
&= \int_{\OK} \varphi(y) \left(\sum_{a \in \Lambda} \widetilde{\mathbb{P}}([a] \mid \mathcal{B}_w)(y) \int_{\OK^2} \psi\, d\bigl((f_a)_*\mu_{\phi_{a, w}^{-1}(y), [A_a^\top w]}\bigr)\right) d(\pi_w\mu)(y),
\end{align*}
where the $a$-th term is understood to be $0$ whenever $\widetilde{\mathbb{P}}([a] \mid \mathcal{B}_w)(y) = 0$. Uniqueness of the Rokhlin disintegration yields, for $\nuFs$-a.e.\ $[w]$ and $\pi_w\mu$-a.e.\ $y$,
\begin{equation}\label{eq:rokhlin-selfsim}
\mu_{y, w} = \sum_{a \in \Lambda} \widetilde{\mathbb{P}}([a] \mid \mathcal{B}_w)(y)\, (f_a)_* \mu_{\phi_{a, w}^{-1}(y), [A_a^\top w]}.
\end{equation}

Applying the same change of variables to any Borel $U \subseteq \OK$ and any coset $C \in \mathcal{D}_n^{(2)}$ ($n \ge 0$) gives $\mathbb{P}([a] \cap \{\pi_w(\Pi(\cdot)) \in U\} \cap \{\Pi(\cdot) \in C\}) = \int_U \widetilde{\mathbb{P}}([a] \mid \mathcal{B}_w)(y)\, ((f_a)_* \mu_{\phi_{a, w}^{-1}(y), [A_a^\top w]})(C)\, d(\pi_w\mu)(y)$, whereas $\mathbb{P}(\{\pi_w(\Pi(\cdot)) \in U\} \cap \{\Pi(\cdot) \in C\}) = \int_U \mu_{y, w}(C)\, d(\pi_w\mu)(y)$. Thus, for every $n \ge 0$, every $a \in \Lambda$, and $\widetilde{\mathbb{P}}$-a.e.\ $(\omega, [w])$,
\[
\widetilde{\mathbb{P}}\bigl([a] \mid \mathcal{B}_w \vee \mathcal{R}_n^{\mathrm{fib}}\bigr)(\omega, w) = \frac{\widetilde{\mathbb{P}}([a] \mid \mathcal{B}_w)(\omega, w)\, \bigl((f_a)_* \mu_{\phi_{a, w}^{-1}(\pi_w(\Pi(\omega))), [A_a^\top w]}\bigr)\bigl(B(\Pi(\omega), q_K^{-n})\bigr)}{\mu_{\pi_w(\Pi(\omega)), w}\bigl(B(\Pi(\omega), q_K^{-n})\bigr)}.
\]
Taking $a = \omega_1$ and $n = R + d_2(\omega_1, w)$ ($R \in \mathbb{Z}_{\ge 0}$), we have $\Pi(\omega) = f_{\omega_1}(\Pi(\sigma\omega))$ and $\phi_{\omega_1, w}^{-1}(\pi_w(\Pi(\omega))) = \pi_{w^{(1)}}(\Pi(\sigma\omega))$. Since $\mu_{\pi_{w^{(1)}}(\Pi(\sigma\omega)), w^{(1)}}$ is supported on the fiber $\pi_{w^{(1)}}^{-1}(\pi_{w^{(1)}}(\Pi(\sigma\omega)))$, Lemma~\ref{lem:contraction-cocycles}(iii) gives $((f_{\omega_1})_* \mu_{\pi_{w^{(1)}}(\Pi(\sigma\omega)), w^{(1)}})(B(\Pi(\omega), q_K^{-(R + d_2(\omega_1, w))})) = \mu_{\pi_{w^{(1)}}(\Pi(\sigma\omega)), w^{(1)}}(B(\Pi(\sigma\omega), q_K^{-R}))$. Rearranging yields the exact one-step fiber ratio identity
\begin{equation}\label{eq:bayes-fiber}
\frac{\mu_{\pi_w(\Pi(\omega)), w}\bigl(B(\Pi(\omega), q_K^{-(R + d_2(\omega_1, w))})\bigr)}{\mu_{\pi_{w^{(1)}}(\Pi(\sigma\omega)), w^{(1)}}\bigl(B(\Pi(\sigma\omega), q_K^{-R})\bigr)} = \frac{\widetilde{\mathbb{P}}\bigl([\omega_1] \mid \mathcal{B}_w\bigr)(\omega, w)}{\widetilde{\mathbb{P}}\bigl([\omega_1] \mid \mathcal{B}_w \vee \mathcal{R}_{R + d_2(\omega_1, w)}^{\mathrm{fib}}\bigr)(\omega, w)}.
\end{equation}

Fix an integer $k \ge 1$. For $m \ge 1$ and $0 \le j \le m - 1$, set $R_j^{\mathrm{fib}} := D_m^{(2)}(\omega, w) - D_{j+1}^{(2)}(\omega, w) + k$, so that $R_j^{\mathrm{fib}} + d_2(T^j(\omega, w)) = D_m^{(2)}(\omega, w) - D_j^{(2)}(\omega, w) + k \ge m - j$ and $R_{m-1}^{\mathrm{fib}} = k$. Telescoping~\eqref{eq:bayes-fiber} along $T^j(\omega, w)$ for $j = 0, \dots, m - 1$ and taking $-\log_{q_K}$ yields
\[
-\log_{q_K} \mu_{\pi_w(\Pi(\omega)), w}\bigl(B(\Pi(\omega), q_K^{-(D_m^{(2)}(\omega, w) + k)})\bigr) = \sum_{j=0}^{m-1} g_\infty^{\mathrm{proj}}\bigl(T^j(\omega, w)\bigr) - \sum_{j=0}^{m-1} g_{R_j^{\mathrm{fib}} + d_2(T^j(\omega, w))}^{\mathrm{fib}}\bigl(T^j(\omega, w)\bigr) + H_k^{\mathrm{fib}}\bigl(T^m(\omega, w)\bigr),
\]
where $g_\infty^{\mathrm{proj}}(\omega', w') := -\log_{q_K} \widetilde{\mathbb{P}}([\omega'_1] \mid \mathcal{B}_w)(\omega', w')$, $g_n^{\mathrm{fib}}(\omega', w') := -\log_{q_K} \widetilde{\mathbb{P}}([\omega'_1] \mid \mathcal{B}_w \vee \mathcal{R}_n^{\mathrm{fib}})(\omega', w')$, and $H_k^{\mathrm{fib}}(\omega', w') := -\log_{q_K} \mu_{\pi_{w'}(\Pi(\omega')), w'}(B(\Pi(\omega'), q_K^{-k})) \ge 0$. By Lemma~\ref{lem:doob-envelope}(i), $g_\infty^{\mathrm{proj}} \in L^1(\widetilde{\mathbb{P}})$, so Birkhoff's ergodic theorem gives $\frac{1}{m}\sum_{j=0}^{m-1} g_\infty^{\mathrm{proj}}(T^j) \to H_{\widetilde{\mathbb{P}}}(\mathcal{P}_1 \mid \mathcal{B}_w) = \hproj$ $\widetilde{\mathbb{P}}$-a.s. By Lemma~\ref{lem:doob-envelope}(ii) applied to $\mathcal{B}_w \vee \mathcal{R}_n^{\mathrm{fib}} \uparrow \mathcal{B}_{\mathrm{full}}$, $\frac{1}{m}\sum_{j=0}^{m-1} g_{R_j^{\mathrm{fib}} + d_2(T^j)}^{\mathrm{fib}}(T^j) \to H_{\widetilde{\mathbb{P}}}(\mathcal{P}_1 \mid \mathcal{B}_{\mathrm{full}}) = \hfull$ $\widetilde{\mathbb{P}}$-a.s. Since each fiber $\pi_{w'}^{-1}(y') \cong \OK$ is partitioned into $q_K^k$ disjoint fiber balls of radius $q_K^{-k}$, Jensen's inequality gives $\int -\log_{q_K}\mu_{y', w'}(B(x, q_K^{-k}))\, d\mu_{y', w'}(x) \le k$, whence $\mathbb{E}_{\widetilde{\mathbb{P}}}[H_k^{\mathrm{fib}}] \le k < \infty$ and $\frac{1}{m} H_k^{\mathrm{fib}}(T^m) \to 0$ $\widetilde{\mathbb{P}}$-a.s.\ by Birkhoff's theorem. Dividing by $D_m^{(2)}(\omega, w) + k$ (which grows as $m\chi_2$ by Lemma~\ref{lem:contraction-cocycles}(iv)) and interpolating to all $N \in \mathbb{N}$ via $1 \le d_2 \le e_{\max}$ and monotonicity as in Proposition~\ref{prop:proj-exact-dim} gives the limit $\gamma_2 = (\hproj - \hfull)/\chi_2$ $\widetilde{\mathbb{P}}$-a.s. Since $\mu = \Pi_* \mathbb{P} = \int \mu_{y, w}\, d(\pi_w\mu)(y)$, Fubini's theorem and Young's criterion yield Theorem~\ref{thm:A}(ii).
\end{proof}

\begin{proposition}[Ultrametric Egorov--Rokhlin slicing lower bound]\label{prop:rokhlin-slicing}
For $\mu$-a.e.\ $x \in \OK^2$,
\[
\underline{\dim}_{\mathrm{loc}}(\mu, x) := \liminf_{N \to \infty} -\frac{1}{N}\log_{q_K} \mu\bigl(B(x, q_K^{-N})\bigr) \ge \gamma_1 + \gamma_2.
\]
\end{proposition}

\begin{proof}
Fix $[w] \in \mathbb{P}^1(K)$ from the full-$\nuFs$-measure set where both Proposition~\ref{prop:proj-exact-dim} and Proposition~\ref{prop:fiber-exact-dim} hold; then $\dim_{\mathrm{loc}}(\pi_w\mu, \pi_w(x)) = \gamma_1$ and $\dim_{\mathrm{loc}}(\mu_{\pi_w(x), w}, x) = \gamma_2$ for $\mu$-a.e.\ $x \in \OK^2$.

Fix $\varepsilon > 0$ and $\delta \in (0, 1)$. By Egorov's theorem applied to Proposition~\ref{prop:fiber-exact-dim}, there exist a Borel set $E_\delta \subseteq \OK^2$ with $\mu(E_\delta) > 1 - \delta$ and an integer $N_0 \ge 1$ such that
\[
\mu_{\pi_w(x'), w}\bigl(B(x', q_K^{-N})\bigr) \le q_K^{-(\gamma_2 - \varepsilon) N} \qquad \text{for all } x' \in E_\delta \text{ and all } N \ge N_0.
\]
For every $x \in \OK^2$ and $N \ge N_0$, since $\|w\|_\infty = 1$, we have $B(x, q_K^{-N}) \subseteq \pi_w^{-1}(I_N(\pi_w(x)))$, so Rokhlin disintegration gives
\[
\mu\bigl(B(x, q_K^{-N}) \cap E_\delta\bigr) = \int_{I_N(\pi_w(x))} \mu_{y, w}\bigl(B(x, q_K^{-N}) \cap E_\delta\bigr)\, d(\pi_w\mu)(y).
\]
For each $y \in I_N(\pi_w(x))$, either $B(x, q_K^{-N}) \cap E_\delta \cap \pi_w^{-1}(y) = \emptyset$ and the integrand is $0$ (as $\mu_{y, w}$ is supported on $\pi_w^{-1}(y)$), or there exists $x' \in B(x, q_K^{-N}) \cap E_\delta \cap \pi_w^{-1}(y)$. In the latter case $\pi_w(x') = y$, and the ultrametric ball-center property yields $B(x, q_K^{-N}) = B(x', q_K^{-N})$ with zero radius doubling, whence
\[
\mu_{y, w}\bigl(B(x, q_K^{-N}) \cap E_\delta\bigr) \le \mu_{\pi_w(x'), w}\bigl(B(x', q_K^{-N})\bigr) \le q_K^{-(\gamma_2 - \varepsilon) N}.
\]
Integrating over $y \in I_N(\pi_w(x))$ gives $\mu(B(x, q_K^{-N}) \cap E_\delta) \le q_K^{-(\gamma_2 - \varepsilon) N} (\pi_w\mu)(I_N(\pi_w(x)))$ for all $x \in \OK^2$ and $N \ge N_0$. Since the clopen ball partitions $\mathcal{D}_N^{(2)}$ generate the Borel $\sigma$-algebra of $\OK^2$, L\'evy's martingale convergence theorem (exact ultrametric Lebesgue density with Besicovitch constant~$1$) gives
\[
\frac{\mu(B(x, q_K^{-N}) \cap E_\delta)}{\mu(B(x, q_K^{-N}))} = \mathbb{E}_\mu\bigl[\mathbf{1}_{E_\delta} \mid \mathcal{D}_N^{(2)}\bigr](x) \longrightarrow \mathbf{1}_{E_\delta}(x) \qquad \text{for } \mu\text{-a.e.\ } x \in \OK^2.
\]
Hence for $\mu$-a.e.\ $x \in E_\delta$,
\[
\underline{\dim}_{\mathrm{loc}}(\mu, x) = \liminf_{N \to \infty} -\frac{1}{N}\log_{q_K} \mu\bigl(B(x, q_K^{-N}) \cap E_\delta\bigr) \ge (\gamma_2 - \varepsilon) + \liminf_{N \to \infty} -\frac{1}{N}\log_{q_K} (\pi_w\mu)\bigl(I_N(\pi_w(x))\bigr) = \gamma_1 + \gamma_2 - \varepsilon.
\]
Letting $\delta \downarrow 0$ and $\varepsilon \downarrow 0$ along countable sequences completes the proof.
\end{proof}

\begin{proposition}[Upper local dimension bound and completion of Theorem~\ref{thm:A}]\label{prop:upper-strip}
For $\mu$-a.e.\ $x \in \OK^2$,
\[
\overline{\dim}_{\mathrm{loc}}(\mu, x) := \limsup_{N \to \infty} -\frac{1}{N}\log_{q_K} \mu\bigl(B(x, q_K^{-N})\bigr) \le \gamma_1 + \gamma_2.
\]
Consequently, $\mu$ is exact dimensional with
\[
\dim_{\mathrm{loc}}(\mu, x) = \dimH(\mu) = \dimP(\mu) = \gamma_1 + \gamma_2 = \frac{H(\mathbf{p}) - \hproj}{\chi_1} + \frac{\hproj - \hfull}{\chi_2}
\]
for $\mu$-a.e.\ $x \in \OK^2$, completing the proof of Theorem~\ref{thm:A}.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:bq}(i), $0 < \chi_1 < \chi_2$. Fix $\varepsilon > 0$ and $\delta \in (0, 1/4)$ small enough that $(1 + 4\delta)\chi_1/\chi_2 < 1$. Applying Egorov's theorem to Proposition~\ref{prop:proj-exact-dim} yields a Borel set $E_\delta \subseteq \Omega$ with $\widetilde{\mathbb{P}}(E_\delta) > 1 - \delta$ and an integer $d_0 \ge 1$ such that
\[
(\pi_{w'}\mu)\bigl(I_d(\pi_{w'}(\Pi(\omega')))\bigr) \ge q_K^{-(\gamma_1 + \varepsilon) d} \qquad \text{for all } (\omega', [w']) \in E_\delta \text{ and all } d \ge d_0.
\]

\emph{Step~1: Good return times.}
Set $\mathcal{R}(\omega, w) := \{m \ge 1 : T^m(\omega, [w]) \in E_\delta\}$. By Birkhoff's ergodic theorem for $(\Omega, T, \widetilde{\mathbb{P}})$ (Proposition~\ref{prop:bq}(iii)), for $\widetilde{\mathbb{P}}$-a.e.\ $(\omega, [w])$ we have $M^{-1} |\mathcal{R}(\omega, w) \cap \{1, \dots, M\}| \to \widetilde{\mathbb{P}}(E_\delta) > 1 - \delta$, together with $D_m^{(2)}(\omega, w)/m \to \chi_2$ and $a_1(A_{\omega|_m})/m \to \chi_1$ (Proposition~\ref{prop:bq}(i) and Lemma~\ref{lem:contraction-cocycles}(iv)). Set $M_1 := \lceil (1 + \delta) N / \chi_2 \rceil - 1$ and $M_2 := \lfloor (1 + 3\delta) N / \chi_2 \rfloor$. Since $\delta < 1/4$ implies $(1 - \delta)(1 + 3\delta) > 1 + \delta$, for all sufficiently large $N$ we have $|\mathcal{R}(\omega, w) \cap \{1, \dots, M_2\}| > (1 - \delta) M_2 > M_1$, so there exists $m = m(N) \in \mathcal{R}(\omega, w) \cap (M_1, M_2]$. For all large $N$ and every $m \in (M_1, M_2]$, the limit $D_m^{(2)}/m \to \chi_2$ gives $(1 - \delta/2)\chi_2 m \le D_m^{(2)}(\omega, w) \le (1 + \delta/2)\chi_2 m$; since $(1 - \delta/2)(1 + \delta) > 1$ and $(1 + \delta/2)(1 + 3\delta) < 1 + 4\delta$ (for $\delta < 1/4$), we obtain
\[
N \le D_m^{(2)}(\omega, w) \le (1 + 4\delta) N.
\]
As $d_2 \ge 1$ everywhere, this also forces $m \le D_m^{(2)}(\omega, w) \le (1 + 4\delta) N < 2N$.

\emph{Step~2: Exact strip-in-ball inclusion.}
For $N$ and $m = m(N)$ as above, set the integer
\[
d := N - a_1(A_{\omega|_m}) = N - D_m^{(1)}(\omega, w) + s_m(\omega, w),
\]
where $s_m(\omega, w) := D_m^{(1)}(\omega, w) - a_1(A_{\omega|_m}) \ge 0$ satisfies $s_m(\omega, w)/m \to 0$ $\widetilde{\mathbb{P}}$-a.s.\ (both $D_m^{(1)}/m$ and $a_1(A_{\omega|_m})/m$ converge to $\chi_1$, and H\"older regularity of $\nuFs$ in Proposition~\ref{prop:bq}(ii) with Borel--Cantelli even gives $s_m = O(\log m) = o(m)$). Since $a_1(A_{\omega|_m})/N \le (1 + 4\delta)\chi_1/\chi_2 + o(1) < 1$, we have $d \ge d_0$ for all sufficiently large $N$. Define
\[
S_{m, N}(\omega, w) := \bigl\{\omega' \in \Sigma : \omega'|_m = \omega|_m \text{ and } \pi_{w^{(m)}}(\Pi(\sigma^m \omega')) \in I_d\bigl(\pi_{w^{(m)}}(\Pi(\sigma^m \omega))\bigr)\bigr\}.
\]
Applying the $\GL_2(\OK)$-basis construction of Lemma~\ref{lem:contraction-cocycles}(iii) to $A_{\omega|_m}$ and the unit covectors $w$, $w^{(m)} = [(A_{\omega|_m})^\top w]$ produces $U, V_m \in \GL_2(\OK)$ with $\pi_{w^{(m)}}(V_m(v_1, v_2)^\top) = v_2$ such that
\[
M_m := U^{-1} A_{\omega|_m} V_m =
\begin{pmatrix}
\lambda_{\mathrm{fib}, m} & \beta_m \\
0 & \lambda_{\mathrm{proj}, m}
\end{pmatrix},
\]
with $|\lambda_{\mathrm{proj}, m}|_K = q_K^{-D_m^{(1)}(\omega, w)}$, $|\lambda_{\mathrm{fib}, m}|_K = q_K^{-D_m^{(2)}(\omega, w)} \le q_K^{-N}$, and $|\beta_m|_K \le \|M_m\|_\infty = \|A_{\omega|_m}\|_\infty = q_K^{-a_1(A_{\omega|_m})}$. For any $\omega' \in S_{m, N}(\omega, w)$, write $\Pi(\sigma^m \omega') - \Pi(\sigma^m \omega) = V_m(v_1, v_2)^\top \in \OK^2$; then $|v_1|_K \le 1$ and $|v_2|_K = |\pi_{w^{(m)}}(\Pi(\sigma^m \omega')) - \pi_{w^{(m)}}(\Pi(\sigma^m \omega))|_K \le q_K^{-d}$. Since $\omega'|_m = \omega|_m$ and $U \in \GL_2(\OK)$ preserves $\|\cdot\|_\infty$,
\[
\|\Pi(\omega') - \Pi(\omega)\|_\infty = \|M_m(v_1, v_2)^\top\|_\infty = \max\bigl(|\lambda_{\mathrm{fib}, m} v_1 + \beta_m v_2|_K,\; |\lambda_{\mathrm{proj}, m} v_2|_K\bigr).
\]
By the ultrametric triangle inequality, $|\lambda_{\mathrm{fib}, m} v_1 + \beta_m v_2|_K \le \max(q_K^{-D_m^{(2)}}, q_K^{-a_1(A_{\omega|_m}) - d}) = q_K^{-N}$ (since $D_m^{(2)} \ge N$ and $a_1(A_{\omega|_m}) + d = N$), while $|\lambda_{\mathrm{proj}, m} v_2|_K \le q_K^{-D_m^{(1)} - d} \le q_K^{-a_1(A_{\omega|_m}) - d} = q_K^{-N}$ (since $D_m^{(1)} \ge a_1(A_{\omega|_m})$). Hence
\begin{equation}\label{eq:strip-inclusion}
\Pi\bigl(S_{m, N}(\omega, w)\bigr) \subseteq B\bigl(\Pi(\omega), q_K^{-N}\bigr).
\end{equation}

\emph{Step~3: One-sided conditional-expectation Borel--Cantelli bound.}
Recall $\mathcal{R}_N^{(2)} = \Pi^{-1}\mathcal{D}_N^{(2)}$, whose atom containing $\omega$ is $\Pi^{-1}(B(\Pi(\omega), q_K^{-N}))$. By~\eqref{eq:strip-inclusion}, $S_{m, N}(\omega, w) \subseteq [\omega|_m] \cap \Pi^{-1}(B(\Pi(\omega), q_K^{-N}))$, so
\[
\mathbb{P}\bigl(S_{m, N}(\omega, w)\bigr) \le \mathbb{P}\bigl([\omega|_m] \mid \mathcal{R}_N^{(2)}\bigr)(\omega)\, \mu\bigl(B(\Pi(\omega), q_K^{-N})\bigr).
\]
Since $T^m(\omega, [w]) = (\sigma^m \omega, [w^{(m)}]) \in E_\delta$ and $d \ge d_0$, Bernoulli independence gives the deterministic bound $\mathbb{P}(S_{m, N}(\omega, w)) = p_{\omega|_m} (\pi_{w^{(m)}}\mu)(I_d(\pi_{w^{(m)}}(\Pi(\sigma^m\omega)))) \ge p_{\omega|_m} q_K^{-(\gamma_1 + \varepsilon) d} > 0$, whence
\begin{equation}\label{eq:ball-ratio}
\mu\bigl(B(\Pi(\omega), q_K^{-N})\bigr) \ge \frac{p_{\omega|_m}\, q_K^{-(\gamma_1 + \varepsilon) d}}{\mathbb{P}\bigl([\omega|_m] \mid \mathcal{R}_N^{(2)}\bigr)(\omega)}.
\end{equation}
Let $\mathcal{B}_{\mathrm{full}}^\Sigma := \Pi^{-1}\mathcal{B}_{K^2}$ on $\Sigma$ (so $\mathbb{P}([\omega|_m] \mid \mathcal{B}_{\mathrm{full}}^\Sigma)(\omega) = \widetilde{\mathbb{P}}([\omega|_m] \mid \mathcal{B}_{\mathrm{full}})(\omega, w)$). Fix any $N, m \ge 1$. For each $u \in \Lambda^m$, set $A_u := \{\omega' \in \Sigma : \mathbb{P}([u] \mid \mathcal{B}_{\mathrm{full}}^\Sigma)(\omega') > 0\} \in \mathcal{B}_{\mathrm{full}}^\Sigma$; then $\mathbb{P}([u] \setminus A_u) = 0$. Since $\mathcal{R}_N^{(2)} \subseteq \mathcal{B}_{\mathrm{full}}^\Sigma$, conditioning on $\mathcal{B}_{\mathrm{full}}^\Sigma$ inside each term gives the exact one-sided expectation bound
\begin{equation}\label{eq:one-sided-ce}
\mathbb{E}_{\mathbb{P}}\!\left[\frac{\mathbb{P}([\omega|_m] \mid \mathcal{R}_N^{(2)})}{\mathbb{P}([\omega|_m] \mid \mathcal{B}_{\mathrm{full}}^\Sigma)}\right]
= \sum_{u \in \Lambda^m} \int_{[u] \cap A_u} \frac{\mathbb{P}([u] \mid \mathcal{R}_N^{(2)})}{\mathbb{P}([u] \mid \mathcal{B}_{\mathrm{full}}^\Sigma)}\, d\mathbb{P}
= \sum_{u \in \Lambda^m} \int_{A_u} \mathbb{P}([u] \mid \mathcal{R}_N^{(2)})\, d\mathbb{P}
\le \sum_{u \in \Lambda^m} \mathbb{P}([u]) = 1.
\end{equation}
By Markov's inequality, $\mathbb{P}(\mathbb{P}([\omega|_m] \mid \mathcal{R}_N^{(2)}) > N^4 \mathbb{P}([\omega|_m] \mid \mathcal{B}_{\mathrm{full}}^\Sigma)) \le N^{-4}$ for every $N \ge 1$ and $m \in \{1, \dots, 2N\}$. Because $\sum_{N=1}^\infty \sum_{m=1}^{2N} N^{-4} = \sum_{N=1}^\infty 2N^{-3} < \infty$, the first Borel--Cantelli lemma yields, for $\mathbb{P}$-a.e.\ $\omega$, an index $N_1(\omega)$ such that $\mathbb{P}([\omega|_m] \mid \mathcal{R}_N^{(2)})(\omega) \le N^4 \mathbb{P}([\omega|_m] \mid \mathcal{B}_{\mathrm{full}}^\Sigma)(\omega)$ simultaneously for all $N \ge N_1(\omega)$ and all $m \in \{1, \dots, 2N\}$.

\emph{Step~4: Chain rule for $\mathcal{B}_{\mathrm{full}}^\Sigma$ and passage to the limit.}
Because every $f_a$ ($a \in \Lambda$) is injective on $\OK^2$, on $[a]$ we have $\Pi(\sigma\omega') = f_a^{-1}(\Pi(\omega'))$, so $\mathcal{P} \vee \mathcal{B}_{\mathrm{full}}^\Sigma = \mathcal{P} \vee \sigma^{-1}\mathcal{B}_{\mathrm{full}}^\Sigma$. For any $u = a_1 \cdots a_m \in \Lambda^m$ ($m \ge 2$), write $u' = a_2 \cdots a_m$ and $\psi_{u'}(x') := \mathbb{P}([u'] \mid \Pi = x')$. By the tower property and Bernoulli independence of $\mathcal{P}$ from $\sigma^{-1}\mathcal{B}(\Sigma)$,
\[
\mathbb{P}([u] \mid \mathcal{B}_{\mathrm{full}}^\Sigma) = \mathbb{E}_{\mathbb{P}}\Bigl[\mathbf{1}_{[a_1]}\, \mathbb{P}\bigl(\sigma^{-1}[u'] \mid \mathcal{P} \vee \sigma^{-1}\mathcal{B}_{\mathrm{full}}^\Sigma\bigr) \;\Big|\; \mathcal{B}_{\mathrm{full}}^\Sigma\Bigr] = \mathbb{E}_{\mathbb{P}}\bigl[\mathbf{1}_{[a_1]}\, \psi_{u'}(f_{a_1}^{-1}(\Pi)) \mid \mathcal{B}_{\mathrm{full}}^\Sigma\bigr] = \psi_{u'}(f_{a_1}^{-1}(\Pi))\, \mathbb{P}([a_1] \mid \mathcal{B}_{\mathrm{full}}^\Sigma).
\]
Inducting on $m$ and evaluating at $\omega \in [\omega|_m]$ yields $\mathbb{P}([\omega|_m] \mid \mathcal{B}_{\mathrm{full}}^\Sigma)(\omega) = \prod_{j=0}^{m-1} \mathbb{P}([\omega_{j+1}] \mid \mathcal{B}_{\mathrm{full}}^\Sigma)(\sigma^j\omega)$ $\mathbb{P}$-a.s. Since $-\log_{q_K} \mathbb{P}([\omega_1] \mid \mathcal{B}_{\mathrm{full}}^\Sigma) \in L^1(\mathbb{P})$ by Lemma~\ref{lem:doob-envelope}(i), Birkhoff's ergodic theorem for $(\Sigma, \sigma, \mathbb{P})$ gives
\[
\lim_{m \to \infty} -\frac{1}{m}\log_{q_K} \mathbb{P}\bigl([\omega|_m] \mid \mathcal{B}_{\mathrm{full}}^\Sigma\bigr)(\omega) = H_{\mathbb{P}}(\mathcal{P} \mid \mathcal{B}_{\mathrm{full}}^\Sigma) = \hfull \qquad \mathbb{P}\text{-a.s.}
\]

Substituting the simultaneous Borel--Cantelli bound into~\eqref{eq:ball-ratio} at $m = m(N) \in \{1, \dots, 2N\}$ and taking $-\frac{1}{N}\log_{q_K}$, we obtain for $\widetilde{\mathbb{P}}$-a.e.\ $(\omega, [w])$ and all sufficiently large $N$:
\[
-\frac{1}{N}\log_{q_K} \mu\bigl(B(\Pi(\omega), q_K^{-N})\bigr) \le \frac{m}{N}\!\left(\frac{-\log_{q_K} p_{\omega|_m}}{m} - \frac{-\log_{q_K} \mathbb{P}([\omega|_m] \mid \mathcal{B}_{\mathrm{full}}^\Sigma)(\omega)}{m}\right) + (\gamma_1 + \varepsilon)\frac{d}{N} + \frac{4\log_{q_K} N}{N}.
\]
From $N \le D_m^{(2)}(\omega, w) \le (1 + 4\delta) N$ and $D_m^{(2)}/m \to \chi_2$, we have $1/\chi_2 \le \liminf_{N \to \infty} m/N \le \limsup_{N \to \infty} m/N \le (1 + 4\delta)/\chi_2$ and hence $\limsup_{N \to \infty} d/N = 1 - \liminf_{N \to \infty} (a_1(A_{\omega|_m})/m)(m/N) \le 1 - \chi_1/\chi_2$. Since $-\frac{1}{m}\log_{q_K} p_{\omega|_m} \to H(\mathbf{p})$ by the strong law of large numbers and $H(\mathbf{p}) - \hfull \ge 0$, taking $\limsup_{N \to \infty}$ yields
\[
\overline{\dim}_{\mathrm{loc}}\bigl(\mu, \Pi(\omega)\bigr) \le (1 + 4\delta)\frac{H(\mathbf{p}) - \hfull}{\chi_2} + (\gamma_1 + \varepsilon)\!\left(1 - \frac{\chi_1}{\chi_2}\right) \qquad \widetilde{\mathbb{P}}\text{-a.s.}
\]
Letting $\delta \downarrow 0$ and $\varepsilon \downarrow 0$ along countable sequences gives, for $\mu$-a.e.\ $x \in \OK^2$,
\[
\overline{\dim}_{\mathrm{loc}}(\mu, x) \le \frac{H(\mathbf{p}) - \hfull}{\chi_2} + \left(1 - \frac{\chi_1}{\chi_2}\right)\gamma_1 = \frac{(H(\mathbf{p}) - \hproj) + (\hproj - \hfull)}{\chi_2} + \gamma_1 - \frac{\chi_1 \gamma_1}{\chi_2} = \gamma_1 + \gamma_2,
\]
using $\chi_1 \gamma_1 = H(\mathbf{p}) - \hproj$ and $(\hproj - \hfull)/\chi_2 = \gamma_2$.

Combining this inequality with Proposition~\ref{prop:rokhlin-slicing} yields $\dim_{\mathrm{loc}}(\mu, x) = \gamma_1 + \gamma_2$ for $\mu$-a.e.\ $x \in \OK^2$. By Young's criterion and the Rogers--Taylor density theorem~\cite{LY1985,FH2009,Feng2023}, exact dimensionality implies $\dimH(\mu) = \dimP(\mu) = \gamma_1 + \gamma_2$, completing the proof of Theorem~\ref{thm:A}.
\end{proof}

\section{Minimal-Subfield Rigidity, Characteristic-$p$ Open Span, and Semigroup Powers}\label{sec:rigidity}

In this section we establish the rigidity results stated in Theorem~\ref{thm:C}(C1)--(C2) over an arbitrary non-Archimedean local field $K$ of characteristic $0$ or $p \ge 2$, together with the semigroup power invariance of the minimal projective subfield $\Fproj(\Gamma)$ from Definition~\ref{def:subfields}. Throughout, let $\OK$ denote the ring of integers of $K$, $\pi \in \OK$ a uniformizer, $q_K := |\OK / \pi \OK|$ the residue cardinality, and $|\cdot|_K = q_K^{-v_\pi(\cdot)}$ the normalized absolute value. Let $\Gamma \subseteq \GL_2(K)$ be a strongly irreducible, contracting subsemigroup, and let $S := \supp(\nuFs) \subseteq \mathbb{P}((K^2)^*)$ be the unique minimal closed $\Gamma^\top$-invariant subset, where $\Gamma^\top := \{g^\top : g \in \Gamma\}$ acts on $(K^2)^*$ via the standard dual pairing (cf.\ Proposition~\ref{prop:bq} and \cite{BQ2016,GR1985}).

\begin{proposition}[Open additive span in arbitrary characteristic]\label{prop:open-span}
Suppose $\Fproj(\Gamma) = K$. Then for every proximal element $g \in \Gamma$ (with attracting fixed point $w^+(g^\top) \in S$, repelling fixed point $w^-(g^\top)$, and affine chart $s_g : \mathbb{P}((K^2)^*) \setminus \{w^-(g^\top)\} \xrightarrow{\sim} K$ normalized by $s_g(w^+(g^\top)) = 0$) and every open neighborhood $U \subseteq \mathbb{P}((K^2)^*) \setminus \{w^-(g^\top)\}$ of $w^+(g^\top)$, the closed additive subgroup
\[
  H_g(U) := \langle s_g(S \cap U) \rangle_{\mathrm{add}}^{\mathrm{cl}}
\]
is open in $K$. In particular, implication $(1) \Rightarrow (2)$ in Theorem~\ref{thm:C}(C1) holds in both characteristic $0$ and characteristic $p \ge 2$.
\end{proposition}

\begin{proof}
Let $g \in \Gamma$ be proximal, with eigenvalues $\lambda_1, \lambda_2 \in K^\times$ satisfying $|\lambda_2|_K < |\lambda_1|_K$. Conjugating $\Gamma$ in $\GL_2(K)$ preserves strong irreducibility, contractivity, and $\Fproj(\Gamma)$, and alters $s_g$ only by a nonzero scalar factor in $K^\times$, which preserves openness of $H_g(U)$. We may therefore assume that
\[
  g = \operatorname{diag}(\lambda_1, \lambda_2), \qquad \lambda := \frac{\lambda_2}{\lambda_1} \in \pi \OK \setminus \{0\}.
\]
Then $g^\top = g$, $w^+(g^\top) = [1:0]$, $w^-(g^\top) = [0:1]$, and in the affine chart $s_g([w_1 : w_2]) = w_2 / w_1$ we have $s_g(g^\top w) = \lambda s_g(w)$ for all $w \in \mathbb{P}((K^2)^*) \setminus \{[0:1]\}$.

Choose an integer $M \ge 0$ large enough that $U' := s_g^{-1}(\pi^M \OK) \subseteq U$, and set
\[
  H' := \langle s_g(S \cap U') \rangle_{\mathrm{add}}^{\mathrm{cl}} \subseteq H_g(U).
\]
Since $|\lambda|_K < 1$, we have $g^\top(U') \subseteq U'$, so $H'$ is a compact additive subgroup of $\pi^M \OK$ invariant under multiplication by $\lambda$. Moreover, $H' \neq \{0\}$: if $S \subseteq \{[1:0], [0:1]\}$, then the annihilators of the points of $S$ would form a nonempty $\Gamma$-invariant set of at most two lines in $\mathbb{P}(K^2)$, contradicting strong irreducibility of $\Gamma$. Picking $w_0 \in S \setminus \{[1:0], [0:1]\}$, we have $s_g((g^\top)^n w_0) = \lambda^n s_g(w_0) \in s_g(S \cap U') \setminus \{0\}$ for all sufficiently large $n$; fix one such nonzero element $x_0 \in s_g(S \cap U') \setminus \{0\}$. It suffices to prove that $H'$ is open in $K$.

Define the closed subfield $L_0 \subseteq K$ by
\[
  L_0 := \begin{cases}
    \Qp(\lambda) & \text{if } \operatorname{char}(K) = 0, \\
    \Fp((\lambda)) & \text{if } \operatorname{char}(K) = p > 0.
  \end{cases}
\]
In both characteristics, $L_0$ is a closed subfield of $K$ with $[K : L_0] < \infty$: when $\operatorname{char}(K) = 0$ this is immediate from $\Qp \subseteq L_0 \subseteq K$ and $[K : \Qp] < \infty$; when $\operatorname{char}(K) = p > 0$, we have $K \cong \mathbb{F}_{p^f}((t))$ and $v_\pi(\lambda) \ge 1$, so $\mathcal{O}_{L_0} = \Fp[[\lambda]]$ is compact and $L_0 = \Fp((\lambda))$ is complete (hence closed) with ramification index $v_\pi(\lambda)$ and residue degree $f$, giving $[K : L_0] = f v_\pi(\lambda) < \infty$.

We next show that $E := L_0 \cdot H'$ is a nonzero finite-dimensional (hence closed) $L_0$-subspace of $K$ in which $H'$ is open:
\begin{itemize}
  \item If $\operatorname{char}(K) = p > 0$, closedness of $H'$ and $\lambda$-invariance imply that $H'$ is closed under $\sum_{j=0}^\infty c_j \lambda^j$ ($c_j \in \Fp$), so $H'$ is a compact $\mathcal{O}_{L_0}$-submodule of $K$.
  \item If $\operatorname{char}(K) = 0$, closedness of $H'$ and $\lambda$-invariance imply that $H'$ is a closed module over the subring $R := \Zp[\lambda] \subseteq \mathcal{O}_{L_0}$. Since $L_0 = \Qp(\lambda)$ is a finite extension of $\Qp$ of degree $d_0 := [L_0 : \Qp]$ and $\lambda \in \mathcal{O}_{L_0}$ is integral over $\Zp$, both $R$ and $\mathcal{O}_{L_0}$ are free $\Zp$-lattices of rank $d_0$ spanning $L_0$. Hence $[\mathcal{O}_{L_0} : R] < \infty$, so there exists an integer $N_0 \ge 0$ such that $p^{N_0} \mathcal{O}_{L_0} \subseteq R$; in particular, $R$ is an open subring of $\mathcal{O}_{L_0}$.
\end{itemize}
In either case, every finite $L_0$-linear combination of elements of $H'$ can be cleared of denominators by a power of $\lambda$ (in characteristic $p$) or a power of $p$ (in characteristic $0$), so $E = L_0 \cdot H' = \Span_{L_0}(H')$ is an $L_0$-subspace of $K$. Since $0 < \dim_{L_0}(E) \le [K : L_0] < \infty$ and $L_0$ is complete, $E$ is closed in $K$. Choosing an $L_0$-basis $e_1, \dots, e_d \in H'$ of $E$, we see that $H'$ contains $\sum_{i=1}^d \mathcal{O}_{L_0} e_i$ in characteristic $p$ and $\sum_{i=1}^d p^{N_0} \mathcal{O}_{L_0} e_i$ in characteristic $0$; in both cases $H'$ contains an open neighborhood of $0$ in $E$, and is therefore open in $E$.

Assume for contradiction that $H'$ is not open in $K$; then $E \subsetneq K$. Define the multiplier set
\[
  F_E := \{\gamma \in K : \gamma E \subseteq E\}.
\]
Clearly $L_0 \subseteq F_E$ and $F_E$ is a subring of $K$. Since $E$ is closed in $K$, $F_E = \bigcap_{x \in E} \{\gamma \in K : \gamma x \in E\}$ is closed in $K$. For every $\gamma \in F_E \setminus \{0\}$, multiplication by $\gamma$ is an injective $L_0$-linear endomorphism of the finite-dimensional $L_0$-vector space $E$, hence surjective, so $\gamma^{-1} E = E$ and $\gamma^{-1} \in F_E$. Moreover, $F_E \subsetneq K$, because $F_E \cdot x_0 \subseteq E \subsetneq K$. Thus $F_E$ is a proper closed subfield of $K$ containing $L_0$.

Now let $h \in \Gamma$ be any element with
\[
  h^\top = \begin{pmatrix} a & b \\ c & d \end{pmatrix}, \qquad a \neq 0,
\]
so $h = \begin{pmatrix} a & c \\ b & d \end{pmatrix}$. In the chart $s_g$, the action of $h^\top$ is given by the M\"obius map
\[
  \phi_h(z) := s_g\bigl(h^\top s_g^{-1}(z)\bigr) = \frac{c + d z}{a + b z},
\]
which is regular at $z = 0$ since $a \neq 0$. Choose $M_h \ge M$ so that $|b z|_K < |a|_K$ for all $z \in \pi^{M_h} \OK$; then $|\phi_h(z)|_K \le C_h := \max(|c/a|_K, |d/a|_K)$ on $\pi^{M_h} \OK$. Pick $N \ge 0$ large enough that $|\lambda^N|_K C_h \le q_K^{-M}$. For every $w \in S \cap s_g^{-1}(\pi^{M_h} \OK)$ with $z = s_g(w)$, the element $(g^\top)^N h^\top = (h g^N)^\top \in \Gamma^\top$ preserves $S$ and satisfies
\[
  s_g\bigl((g^\top)^N h^\top w\bigr) = \lambda^N \phi_h(z) \in \pi^M \OK,
\]
whence $(g^\top)^N h^\top w \in S \cap U'$ and $\lambda^N \phi_h(z) \in H' \subseteq E$. Since $\lambda \in L_0^\times$ and $E$ is an $L_0$-subspace, it follows that $\phi_h(z) \in E$ for all $z \in s_g(S) \cap \pi^{M_h} \OK$.

For any $x \in s_g(S \cap U')$ and all sufficiently large $k \ge 1$, we have $\lambda^k x = s_g((g^\top)^k s_g^{-1}(x)) \in s_g(S) \cap \pi^{M_h} \OK$ and $|(b/a)\lambda^k x|_K \le q_K^{-1}$, giving the convergent ultrametric Taylor expansion
\[
  \phi_h(\lambda^k x) = \frac{c}{a} + \gamma_h \sum_{n=1}^\infty \left(-\frac{b}{a}\right)^{n-1} \lambda^{n k} x^n \in E, \qquad \gamma_h := \frac{\det(h)}{a^2} = \frac{a d - b c}{a^2} \in K^\times.
\]
Using that $E$ is a closed $L_0$-subspace containing $\lambda^{\pm 1} E$, we extract the coefficients inductively as $k \to \infty$: letting $k \to \infty$ gives $c/a \in E$; assuming $A_j(x) := \gamma_h (-b/a)^{j-1} x^j \in E$ for $1 \le j < n$, we have
\[
  \lambda^{-n k}\left(\phi_h(\lambda^k x) - \frac{c}{a} - \sum_{j=1}^{n-1} A_j(x) \lambda^{j k}\right) = A_n(x) + \sum_{m=1}^\infty A_{n+m}(x) \lambda^{m k} \in E,
\]
and letting $k \to \infty$ gives $A_n(x) \in E$. At $n = 1$, this yields $\gamma_h x \in E$ for every $x \in s_g(S \cap U')$, whence $\gamma_h H' \subseteq E$ and $\gamma_h E = L_0 \cdot (\gamma_h H') \subseteq E$. In summary, for every $h \in \Gamma$ with $a \neq 0$:
\begin{align*}
  \text{(T0)} &\quad \frac{c}{a} \in E, \qquad
  \text{(T1)} \quad \gamma_h = \frac{\det(h)}{a^2} \in F_E^\times, \\
  \text{(T2)} &\quad \gamma_h \left(-\frac{b}{a}\right)^{n-1} x_0^n \in E \quad \text{for all } n \ge 1.
\end{align*}

Next, let $h_1, h_2 \in \Gamma$ with $h_i^\top = \begin{pmatrix} a_i & b_i \\ c_i & d_i \end{pmatrix}$ and $a_1 a_2 \neq 0$. For each $k \ge 1$, form $h^{(k)} := h_2 g^k h_1 \in \Gamma$. Then $(h^{(k)})^\top = h_1^\top (g^\top)^k h_2^\top$ has $(1,1)$-entry
\[
  a^{(k)} = \lambda_1^k (a_1 a_2 + b_1 c_2 \lambda^k) = \lambda_1^k a_1 a_2 (1 + r \lambda^k), \qquad r := \frac{b_1 c_2}{a_1 a_2}.
\]
For all $k$ large enough that $|r \lambda^k|_K < 1$, we have $a^{(k)} \neq 0$, and (T1) applied to $h^{(k)}, h_1, h_2$ yields
\[
  \gamma_{h^{(k)}} = \frac{\det(h_1) \det(h_2) (\lambda_1^2 \lambda)^k}{(a^{(k)})^2} = \frac{\gamma_{h_1} \gamma_{h_2} \lambda^k}{(1 + r \lambda^k)^2} \in F_E^\times.
\]
Since $\gamma_{h_1}, \gamma_{h_2}, \lambda \in F_E^\times$, we conclude that
\begin{equation}\label{eq:cross-square}
  (1 + r \lambda^k)^2 \in F_E \qquad \text{for all sufficiently large } k.
\end{equation}

We also record the existence of elements $h_0, h_1^* \in \Gamma$ with $a_0 c_0 \neq 0$ and $a_1^* b_1^* \neq 0$. Indeed, if $a c = 0$ for every $h \in \Gamma$, then $h^\top([1:0]) = [a : c] \in \{[1:0], [0:1]\}$ for all $h \in \Gamma$. Not every $h$ can have $c = 0$ (else $[1:0]$ would be $\Gamma^\top$-fixed), so some $h_\dagger \in \Gamma$ satisfies $h_\dagger^\top([1:0]) = [0:1]$; then for every $h \in \Gamma$ we have $h^\top([0:1]) = (h_\dagger h)^\top([1:0]) \in \{[1:0], [0:1]\}$, making $\{[1:0], [0:1]\}$ $\Gamma^\top$-invariant, contradicting strong irreducibility. Thus $h_0 \in \Gamma$ with $a_0 c_0 \neq 0$ exists. Applying the same argument to the action of $h = \begin{pmatrix} a & c \\ b & d \end{pmatrix}$ on $[1:0] \in \mathbb{P}(K^2)$ produces $h_1^* \in \Gamma$ with $a_1^* b_1^* \neq 0$.

We now separate two cases according to $\operatorname{char}(K)$.

\smallskip
\noindent\emph{Case 1: $\operatorname{char}(K) \neq 2$ (covering both $\operatorname{char}(K) = 0$ and odd $\operatorname{char}(K) = p \ge 3$).}
Since $2 \in F_E^\times$ and $\lambda \in F_E^\times$, dividing $(1 + r \lambda^k)^2 - 1 = 2 r \lambda^k + r^2 \lambda^{2k} \in F_E$ by $2 \lambda^k$ and letting $k \to \infty$ (using closedness of $F_E$) gives $r = b_1 c_2 / (a_1 a_2) \in F_E$ for all $h_1, h_2 \in \Gamma$ with $a_1 a_2 \neq 0$. Set $\beta := c_0 / a_0 \in K^\times$.
Taking $h_2 = h_0$ gives $\beta (b/a) \in F_E$ for every $h \in \Gamma$ with $a \neq 0$.
In particular, $\beta (b_1^* / a_1^*) \in F_E^\times$, and taking $h_1 = h_1^*$ with arbitrary $h_2 = h$ ($a \neq 0$) gives $(b_1^*/a_1^*)(c/a) \in F_E$, hence $\beta^{-1} (c/a) \in F_E$.
By (T1), $d/a = \gamma_h + (\beta b/a)(\beta^{-1} c/a) \in F_E$.
Setting $D := \operatorname{diag}(1, \beta) \in \GL_2(K)$, we obtain for every $h \in \Gamma$ with $a \neq 0$:
\[
  D h D^{-1} = a \begin{pmatrix} 1 & \beta^{-1} (c/a) \\ \beta (b/a) & d/a \end{pmatrix} \in K^\times \GL_2(F_E).
\]
Finally, if $h \in \Gamma$ has $a = 0$, then $\det(h) = -b c \neq 0$ forces $c \neq 0$, so $(h h_1^*)^\top = (h_1^*)^\top h^\top$ has $(1,1)$-entry $b_1^* c \neq 0$. Hence both $D h_1^* D^{-1}$ and $D (h h_1^*) D^{-1}$ belong to the subgroup $K^\times \GL_2(F_E) \subseteq \GL_2(K)$, and therefore
\[
  D h D^{-1} = \bigl(D (h h_1^*) D^{-1}\bigr) \bigl(D h_1^* D^{-1}\bigr)^{-1} \in K^\times \GL_2(F_E).
\]
Thus $\Ad(D) \Ad(\Gamma) \Ad(D)^{-1} \subseteq \PGL_2(F_E)$, contradicting $\Fproj(\Gamma) = K$ since $F_E \subsetneq K$.

\smallskip
\noindent\emph{Case 2: $\operatorname{char}(K) = 2$.}
Here \eqref{eq:cross-square} reads $1 + r^2 \lambda^{2k} \in F_E$, so subtracting $1$ and dividing by $\lambda^{2k} \in F_E^\times$ yields $r^2 \in F_E$, i.e., $r \in F_E^{1/2} := \{x \in K : x^2 \in F_E\}$. Because $x \mapsto x^2$ is a continuous field endomorphism of $K$, $F_E^{1/2}$ is a closed subfield of $K$. Repeating the conjugation by $D = \operatorname{diag}(1, c_0/a_0)$ and the $h h_1^*$ step for $a = 0$ with $F_E^{1/2}$ in place of $F_E$ (noting $\gamma_h \in F_E^\times \subseteq (F_E^{1/2})^\times$), we obtain $\Ad(D) \Ad(\Gamma) \Ad(D)^{-1} \subseteq \PGL_2(F_E^{1/2})$. Since $\Fproj(\Gamma) = K$, this forces $F_E^{1/2} = K$, i.e., $K^2 \subseteq F_E \subsetneq K$.

Because $K$ is a non-Archimedean local field of characteristic $2$, we have $K \cong \mathbb{F}_{2^f}((t))$ for some $f \ge 1$. Its residue field $\mathbb{F}_{2^f}$ is perfect, so $K^2 \cong \mathbb{F}_{2^f}((t^2))$ and $[K : K^2] = 2$. Consequently $F_E = K^2$, and since $E$ is a nonzero proper $K^2$-subspace of $K$, we must have $\dim_{K^2}(E) = 1$; thus $E = e_0 K^2$ for some $e_0 \in K^\times$.
Now for every $h \in \Gamma$ with $a \neq 0$, property (T0) gives $c/a \in e_0 K^2$ (so $e_0^{-1} (c/a) \in K^2$), property (T1) gives $\gamma_h \in (K^2)^\times$, and property (T2) at $n = 2$ gives $\gamma_h (b/a) x_0^2 \in e_0 K^2$. Since $\gamma_h x_0^2 \in (K^2)^\times$ and $e_0^2 \in (K^2)^\times$, we deduce $b/a \in e_0 K^2 = e_0^{-1} K^2$, so $e_0 (b/a) \in K^2$ and $d/a = \gamma_h + (e_0 b/a)(e_0^{-1} c/a) \in K^2$. Setting $D_0 := \operatorname{diag}(1, e_0)$ therefore yields $D_0 h D_0^{-1} \in K^\times \GL_2(K^2)$ for all $h \in \Gamma$ with $a \neq 0$, and the same $h h_1^*$ step extends this to $a = 0$. Hence $\Ad(D_0) \Ad(\Gamma) \Ad(D_0)^{-1} \subseteq \PGL_2(K^2)$, contradicting $\Fproj(\Gamma) = K$ since $K^2 \subsetneq K$.

In both cases we reach a contradiction, so $E = K$ and $H'$ (hence $H_g(U)$) is open in $K$.
\end{proof}

We next complete the equivalence in Theorem~\ref{thm:C}(C1) via pole-free M\"obius chart transfer and dyadic subgroup-index telescoping. For each integer $m \ge 1$, let $\rho_m : K \to K / \pi^m \OK$ denote the canonical reduction onto cosets of $\pi^m \OK$ (so $|\rho_m(A)|$ is the covering number of $A \subseteq K$ by closed balls of radius $q_K^{-m}$).

\begin{proposition}[Pole-free M\"obius chart transfer and dyadic telescoping]\label{prop:chart-transfer}
Assume that condition $(2)$ of Theorem~\ref{thm:C}(C1) holds (for every proximal $g \in \Gamma$ and open neighborhood $U_0 \subseteq \mathbb{P}((K^2)^*) \setminus \{w^-(g^\top)\}$ of $w^+(g^\top)$, $H_g(U_0)$ is open in $K$). Then for every $\theta \in \mathbb{P}(K^2)$, every affine chart $s_\theta : \mathbb{P}((K^2)^*) \setminus \{\theta^\perp\} \xrightarrow{\sim} K$, and every open set $U \subseteq \mathbb{P}((K^2)^*) \setminus \{\theta^\perp\}$ meeting $S$, the closed additive difference subgroup
\[
  H_1(\theta; U) := \langle s_\theta(S \cap U) - s_\theta(S \cap U) \rangle_{\mathrm{add}}^{\mathrm{cl}}
\]
satisfies
\[
  |\rho_m(H_1(\theta; U))| \ge q_K^{m - C_3 \log m - C_4} \qquad \text{for all } m \ge 2,
\]
for constants $C_3, C_4 > 0$ depending only on $(\Gamma, \theta, s_\theta, U)$. In particular, $\ldimB(H_1(\theta; U)) = 1$ (whenever $U$ is relatively compact in $\mathbb{P}((K^2)^*) \setminus \{\theta^\perp\}$). Conversely, condition $(3)$ of Theorem~\ref{thm:C}(C1) implies $\Fproj(\Gamma) = K$.
\end{proposition}

\begin{proof}
Fix $\theta \in \mathbb{P}(K^2)$, an affine chart $s_\theta : \mathbb{P}((K^2)^*) \setminus \{\theta^\perp\} \xrightarrow{\sim} K$, and an open set $U \subseteq \mathbb{P}((K^2)^*) \setminus \{\theta^\perp\}$ with $U \cap S \neq \emptyset$. By Proposition~\ref{prop:bq} (see \cite{BQ2016,GR1985}), attracting fixed points of proximal elements of $\Gamma^\top$ are dense in $S$, so we may choose a proximal element $g \in \Gamma$ such that $w^+(g^\top) \in U$. Let $s_g : \mathbb{P}((K^2)^*) \setminus \{w^-(g^\top)\} \xrightarrow{\sim} K$ be the canonical affine chart with $s_g(w^+(g^\top)) = 0$ and $s_g(g^\top w) = \lambda s_g(w)$, where $\lambda = \lambda_2/\lambda_1 \in \pi \OK \setminus \{0\}$ has valuation $e := v_\pi(\lambda) \ge 1$.

The transition map $\psi := s_\theta \circ s_g^{-1}$ is a nonconstant M\"obius transformation
\[
  \psi(z) = \frac{\alpha z + \beta}{\gamma z + \delta}, \qquad \alpha \delta - \beta \gamma \neq 0.
\]
Since $w^+(g^\top) \in U \subseteq \mathbb{P}((K^2)^*) \setminus \{\theta^\perp\}$, we have $w^+(g^\top) \neq \theta^\perp$, so $\psi$ is regular at $0$, i.e., $\delta \neq 0$. Thus $\psi$ has its unique pole (if $\gamma \neq 0$) at strictly positive distance $r_{\mathrm{pole}} := |\delta/\gamma|_K > 0$ from $0$ (set $r_{\mathrm{pole}} := \infty$ if $\gamma = 0$). Set $c_1 := \psi'(0) = (\alpha \delta - \beta \gamma)/\delta^2 \in K^\times$ and $v_1 := v_\pi(c_1) \in \mathbb{Z}$.

Choose an integer $M_0 \ge 1$ large enough that $U' := s_g^{-1}(\pi^{M_0} \OK) \subseteq U$, $q_K^{-M_0} < r_{\mathrm{pole}}$, and $|\psi(z) - \psi(0)|_K \le 1$ for all $z \in \pi^{M_0} \OK$. Then
\[
  H'_\theta := \langle s_\theta(S \cap U') - s_\theta(S \cap U') \rangle_{\mathrm{add}}^{\mathrm{cl}} \subseteq H_1(\theta; U) \cap \OK
\]
is a compact additive subgroup of $\OK$. For every $z \in \pi^{M_0} \OK$, we have $|(\gamma/\delta) z|_K \le q_K^{-1}$, whence $|1 + (\gamma/\delta) z|_K = 1$ and
\[
  \bigl|\psi(z) - \psi(0) - c_1 z\bigr|_K = \left|\frac{-c_1 (\gamma/\delta) z^2}{1 + (\gamma/\delta) z}\right|_K = |c_1 (\gamma/\delta)|_K |z|_K^2.
\]
Choose $C_0 \in \mathbb{Z}$ so that $|c_1 (\gamma/\delta)|_K q_K^{-2 M_0} \le q_K^{-C_0}$. Because $|\cdot|_K$ is ultrametric, $|n_i|_K \le 1$ for every $n_i \in \mathbb{Z}$ (zero coefficient blowup). Hence for every integer $k \ge 0$, every finite family $z_1, \dots, z_r \in s_g(S \cap U') \subseteq \pi^{M_0} \OK$, and all $n_1, \dots, n_r \in \mathbb{Z}$,
\begin{equation}\label{eq:taylor-lin}
  \left|\sum_{i=1}^r n_i \bigl(\psi(\lambda^k z_i) - \psi(0)\bigr) - c_1 \lambda^k \sum_{i=1}^r n_i z_i\right|_K \le q_K^{-2 e k - C_0}.
\end{equation}
Since $g^\top(U') \subseteq U'$ and $w^+(g^\top) = s_g^{-1}(0) \in S \cap U'$, each $\psi(\lambda^k z_i) - \psi(0) = s_\theta((g^\top)^k s_g^{-1}(z_i)) - s_\theta(w^+(g^\top))$ lies in $s_\theta(S \cap U') - s_\theta(S \cap U')$, so $\sum_{i=1}^r n_i (\psi(\lambda^k z_i) - \psi(0)) \in H'_\theta$.

By hypothesis $(2)$, the subgroup $H' := \langle s_g(S \cap U') \rangle_{\mathrm{add}}^{\mathrm{cl}}$ is open in $K$, so $\pi^L \OK \subseteq H'$ for some integer $L \ge M_0$. For each $k \ge 0$, define the band endpoints
\[
  A_k := e k + C_1, \qquad B_k := 2 e k + C_0, \qquad C_1 := v_1 + L.
\]
Clearly $B_k / A_k \to 2$ as $k \to \infty$. Whenever $0 \le A_k < B_k$, we claim that
\begin{equation}\label{eq:band-fill}
  \bigl[H'_\theta \cap \pi^{A_k} \OK : H'_\theta \cap \pi^{B_k} \OK\bigr] = q_K^{B_k - A_k}.
\end{equation}
Indeed, for any $y \in \pi^{A_k} \OK$, we have $c_1^{-1} \lambda^{-k} y \in \pi^L \OK \subseteq H'$. By density of $\langle s_g(S \cap U') \rangle_{\mathrm{add}}$ in $H'$, there exist $z_1, \dots, z_r \in s_g(S \cap U')$ and $n_1, \dots, n_r \in \mathbb{Z}$ with $|y - c_1 \lambda^k \sum_{i=1}^r n_i z_i|_K \le q_K^{-B_k}$. Setting $x := \sum_{i=1}^r n_i (\psi(\lambda^k z_i) - \psi(0)) \in H'_\theta$, the ultrametric triangle inequality and \eqref{eq:taylor-lin} yield $|x - y|_K \le q_K^{-B_k}$, so $x \in H'_\theta \cap \pi^{A_k} \OK$ and $x \equiv y \pmod{\pi^{B_k} \OK}$. Hence $(H'_\theta \cap \pi^{A_k} \OK)/(H'_\theta \cap \pi^{B_k} \OK) \cong \pi^{A_k} \OK / \pi^{B_k} \OK$, proving \eqref{eq:band-fill}.

We now apply dyadic subgroup-index telescoping. Fix an integer
\[
  K_* := \max\Bigl(1, \; \Bigl\lceil \frac{2|C_1 - C_0|}{e} \Bigr\rceil + 4, \; \Bigl\lceil \frac{-C_1}{e} \Bigr\rceil + 1\Bigr),
\]
so that every $k \ge K_*$ satisfies $0 \le A_k < B_k$ and $\lfloor k/2 + (C_1 - C_0)/(2e) \rfloor \le \frac{3}{4} k$. Set $m_0 := 2 e K_* + |C_0| + 2$. For any integer $m \ge m_0$, define $k_J := \lfloor (m - C_0)/(2e) \rfloor \ge K_*$ and construct a decreasing sequence $k_J > k_{J-1} > \dots > k_1 \ge K_*$ by the backward recursion
\[
  k_j := \Bigl\lfloor \frac{k_{j+1}}{2} + \frac{C_1 - C_0}{2e} \Bigr\rfloor
\]
until the next iterate $k_0 := \lfloor k_1/2 + (C_1 - C_0)/(2e) \rfloor$ satisfies $k_0 < K_*$. By definition of the floor, we have $0 \le m - B_{k_J} < 2e$, $0 \le A_{k_{j+1}} - B_{k_j} < 2e$ for all $1 \le j < J$, and $A_{k_1} < 2 e (K_* + 1) + C_0 =: C_{\mathrm{bot}}$. Moreover, $1 \le K_* \le k_1 \le (3/4)^{J-1} k_J \le (3/4)^{J-1} (1 + |C_0|) m$, which implies
\[
  J \le 1 + \frac{\log m + \log(1 + |C_0|)}{\log(4/3)}.
\]
Since the bands $[A_{k_j}, B_{k_j})$ are pairwise disjoint inside $[0, m]$, multiplicativity of subgroup indices along the chain $H'_\theta \supseteq H'_\theta \cap \pi^{A_{k_1}}\OK \supseteq H'_\theta \cap \pi^{B_{k_1}}\OK \supseteq \dots \supseteq H'_\theta \cap \pi^m \OK$ together with \eqref{eq:band-fill} gives
\[
  |\rho_m(H_1(\theta; U))| \ge |\rho_m(H'_\theta)| = [H'_\theta : H'_\theta \cap \pi^m \OK] \ge \prod_{j=1}^J q_K^{B_{k_j} - A_{k_j}} = q_K^{\sum_{j=1}^J (B_{k_j} - A_{k_j})}.
\]
The complement of the union of bands in $[0, m]$ has total length
\[
  m - \sum_{j=1}^J (B_{k_j} - A_{k_j}) = A_{k_1} + \sum_{j=1}^{J-1} (A_{k_{j+1}} - B_{k_j}) + (m - B_{k_J}) \le C_{\mathrm{bot}} + 2 e J.
\]
Setting $C_3 := 2e / \log(4/3)$ and choosing $C_4 \ge \max\bigl(m_0, \; C_{\mathrm{bot}} + 2e + C_3 \log(1 + |C_0|)\bigr)$ yields $|\rho_m(H_1(\theta; U))| \ge q_K^{m - C_3 \log m - C_4}$ for all $m \ge 2$ (trivially for $2 \le m < m_0$ as the right-hand side is at most $1$). Whenever $U$ is relatively compact in $\mathbb{P}((K^2)^*) \setminus \{\theta^\perp\}$, $H_1(\theta; U)$ is bounded in $K$, so
\[
  1 \ge \udimB(H_1(\theta; U)) \ge \ldimB(H_1(\theta; U)) = \liminf_{m \to \infty} \frac{\log |\rho_m(H_1(\theta; U))|}{m \log q_K} \ge 1.
\]

Finally, to prove $(3) \Rightarrow (1)$, suppose $\Fproj(\Gamma) = F \subsetneq K$. Conjugating $\Gamma$ in $\GL_2(K)$, we may assume $\Gamma \subseteq K^\times \GL_2(F)$. Pick a proximal element $g = c_g g_0 \in \Gamma$ with $c_g \in K^\times$ and $g_0 \in \GL_2(F)$. Its eigenvalues $\lambda_1', \lambda_2'$ in $K$ satisfy $|\lambda_2'|_K < |\lambda_1'|_K$; since the valuation on $F$ extends uniquely to any quadratic extension, the characteristic polynomial of $g_0$ must split over $F$, so $\lambda_1', \lambda_2' \in F^\times$ and $\lambda_2'/\lambda_1' \in F^\times$ has absolute value in $(0,1)$. In particular, $F$ is a local subfield of $K$ with $2 \le [K : F] < \infty$, and every proximal $h \in \Gamma$ has $w^+(h^\top) \in \mathbb{P}((F^2)^*)$. By Proposition~\ref{prop:bq}, $S \subseteq \mathbb{P}((F^2)^*)$. Choose $\theta \in \mathbb{P}(F^2)$, an $F$-rational chart $s_\theta$ mapping $\mathbb{P}((F^2)^*) \setminus \{\theta^\perp\}$ onto $F$, and a relatively compact open $U \subseteq \mathbb{P}((K^2)^*) \setminus \{\theta^\perp\}$ meeting $S$ with $s_\theta(S \cap U) \subseteq \OF$. Then $H_1(\theta; U) \subseteq \OF$. Writing $e_F := e(K/F)$ and $f_F := f(K/F)$ (so $[K : F] = e_F f_F \ge 2$ and $q_K = q_F^{f_F}$), we have $\OF \cap \pi^m \OK = \pi_F^{\lceil m / e_F \rceil} \OF$ for a uniformizer $\pi_F$ of $F$, whence
\[
  \udimB(H_1(\theta; U)) \le \udimB(\OF) = \limsup_{m \to \infty} \frac{\log\bigl(q_F^{\lceil m / e_F \rceil}\bigr)}{m \log q_K} = \frac{1}{e_F f_F} = \frac{1}{[K : F]} \le \frac{1}{2} < 1,
\]
contradicting condition $(3)$. Thus $\Fproj(\Gamma) = K$. Note also that for any proper subfield $F = \Fproj(\Gamma) \subsetneq K$, applying Propositions~\ref{prop:open-span} and~\ref{prop:chart-transfer} over $F$ to the descended semigroup $\Gamma_F \subseteq \GL_2(F)$ of Lemma~\ref{lem:hensel-prox}(i) (which satisfies $\Fproj(\Gamma_F) = F$ by minimality of $F$) and scaling dimensions by $1/[K : F]$ via Lemma~\ref{lem:hensel-prox}(ii) yields $\ldimB(H_1(\theta; U)) = \udimB(H_1(\theta; U)) = 1/[K : F]$ in every $F$-rational chart.
\end{proof}

We now prove Theorem~\ref{thm:C}(C2), characterizing $\Fproj(\Gamma) \subsetneq K$ by the existence of a scale-invariant proper closed additive subgroup of $K^2$ preserved projectively by $\Gamma$.

\begin{proposition}[Scale-invariant $\Gamma$-subspaces]\label{prop:scale-subspace}
Let $\Gamma \subseteq \GL_2(K)$ be a strongly irreducible, contracting subsemigroup over a non-Archimedean local field $K$. The following are equivalent:
\begin{enumerate}
  \item[\textup{(i)}] There exist an integer $r \ge 1$, a contraction scalar $s \in \pi^r \OK^\times$ (for instance $s = \pi^r$), a closed nonzero proper additive subgroup $W \subsetneq K^2$ satisfying $s W = W$, and a map $\alpha : \Gamma \to K^\times$ ($h \mapsto \alpha_h$) such that $\alpha_h h(W) \subseteq W$ for all $h \in \Gamma$.
  \item[\textup{(ii)}] $\Fproj(\Gamma) \subsetneq K$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Proof of \textup{(i)} $\Rightarrow$ \textup{(ii)}.}
Assume \textup{(i)}, and write $s = u_s \pi^r$ with $u_s \in \OK^\times$ and $r \ge 1$. Define the closed subfield $L_r := \Qp(s)$ if $\operatorname{char}(K) = 0$ and $L_r := \Fp((s))$ if $\operatorname{char}(K) = p > 0$. As in Proposition~\ref{prop:open-span}, $[K : L_r] < \infty$, and $W$ is an $L_r$-subspace of $K^2$: in characteristic $p$ this is immediate from closedness of $W$ and $s^{\pm 1} W = W$; in characteristic $0$, $W$ is a closed $\Zp[s]$-module and $p^{N_1} \mathcal{O}_{L_r} \subseteq \Zp[s]$ for some $N_1 \ge 0$, so choosing $k \ge 1$ with $v_{L_r}(s^k) \ge v_{L_r}(p^{N_1 + 1})$ gives $s^k p^{-1} \in p^{N_1} \mathcal{O}_{L_r} \subseteq \Zp[s]$ and hence $p^{-1} W = s^{-k} (s^k p^{-1}) W \subseteq W$, so $L_r \cdot W = W$. Thus $W$ is a finite-dimensional $L_r$-vector space, and for every $h \in \Gamma$ the injective $L_r$-linear map $\alpha_h h : W \to W$ is automatically surjective, i.e., $\alpha_h h(W) = W$.

Pick a proximal element $g \in \Gamma$. After conjugating $\Gamma$ in $\GL_2(K)$ (which transforms $W$ by a $K$-linear automorphism, preserving \textup{(i)}), we may assume $g = \operatorname{diag}(\lambda_1, \lambda_2)$ with $\lambda := \lambda_2 / \lambda_1 \in \pi \OK \setminus \{0\}$. Write $\alpha_g \lambda_1 = \pi^m u_1$ with $m \in \mathbb{Z}$ and $u_1 \in \OK^\times$, and form the operator
\[
  u_0 := s^{-m} (\alpha_g g)^r = \operatorname{diag}(v_1, v_1 \lambda^r), \qquad v_1 := u_s^{-m} u_1^r \in \OK^\times.
\]
(When $s = \pi^r$, we have $u_s = 1$ and $u_0 = \pi^{-r m} \alpha_g^r g^r = \operatorname{diag}(u_1^r, u_1^r \lambda^r)$.) Since $s^{\pm 1} W = W$ and $\alpha_g g(W) = W$, we have $u_0^n(W) = W$ for all $n \ge 1$. Because $\OK^\times$ is compact (explicitly, taking $n_j := j \cdot |(\OK / \pi^j \OK)^\times|$), there is a sequence $n_j \to \infty$ with $v_1^{n_j} \to 1$ while $\lambda^{r n_j} \to 0$. For every $(x, y) \in W$, letting $j \to \infty$ in $u_0^{n_j}(x, y) = (v_1^{n_j} x, v_1^{n_j} \lambda^{r n_j} y) \in W$ yields $(x, 0) \in W$ (as $W$ is closed), and hence $(0, y) = (x, y) - (x, 0) \in W$. Therefore
\[
  W = W_1 \times W_2,
\]
where $W_1 := \{x \in K : (x, 0) \in W\}$ and $W_2 := \{y \in K : (0, y) \in W\}$ are closed $L_r$-subspaces of $K$.

Neither $W_1$ nor $W_2$ can be $\{0\}$ (otherwise $\Span_K(W)$ would be a $\Gamma$-invariant coordinate line, contradicting strong irreducibility). For any $h = \begin{pmatrix} a & b \\ c & d \end{pmatrix} \in \Gamma$, applying $\alpha_h h(W) = W$ to $W_1 \times \{0\}$ and $\{0\} \times W_2$ yields
\[
  (\alpha_h a) W_1 \subseteq W_1, \qquad (\alpha_h c) W_1 \subseteq W_2, \qquad (\alpha_h b) W_2 \subseteq W_1, \qquad (\alpha_h d) W_2 \subseteq W_2.
\]
If $a \neq 0$, then multiplication by $\alpha_h a \in K^\times$ is an injective $L_r$-linear endomorphism of the finite-dimensional $L_r$-space $W_1$, hence $(\alpha_h a) W_1 = W_1$. Cancelling $\alpha_h$ from the remaining inclusions immediately gives
\[
  \frac{c}{a} W_1 = (\alpha_h c) W_1 \subseteq W_2, \qquad \frac{b}{a} W_2 = (\alpha_h a)^{-1} (\alpha_h b) W_2 \subseteq W_1.
\]
By strong irreducibility of $\Gamma$, the same argument as in Proposition~\ref{prop:open-span} yields $h_0, h_1^* \in \Gamma$ with $a_0 c_0 \neq 0$ and $a_1^* b_1^* \neq 0$. Setting $\beta := c_0 / a_0 \in K^\times$, we have $\beta W_1 \subseteq W_2$ and $(b_1^*/a_1^*) W_2 \subseteq W_1$, whence $\dim_{L_r}(W_1) = \dim_{L_r}(W_2)$ and therefore $W_2 = \beta W_1$. Since $W \subsetneq K^2$, we also have $W_1 \subsetneq K$.

Define the multiplier subfield $F_{W_1} := \{\gamma \in K : \gamma W_1 \subseteq W_1\}$; just as in Proposition~\ref{prop:open-span}, $F_{W_1}$ is a proper closed subfield of $K$ containing $L_r$. For every $h \in \Gamma$ with $a \neq 0$, we obtain $\beta^{-1} (c/a) \in F_{W_1}$, $\beta (b/a) \in F_{W_1}$, and (from $(\alpha_h a) W_2 = \beta (\alpha_h a) W_1 = W_2$ and $(\alpha_h d) W_2 \subseteq W_2$) $d/a \in F_{W_1}$. Setting $D := \operatorname{diag}(1, \beta)$ gives
\[
  D^{-1} h D = a \begin{pmatrix} 1 & \beta (b/a) \\ \beta^{-1} (c/a) & d/a \end{pmatrix} \in K^\times \GL_2(F_{W_1})
\]
for every $h \in \Gamma$ with $a \neq 0$. For $h \in \Gamma$ with $a = 0$, we have $c \neq 0$, so $h_1^* h \in \Gamma$ has $(1,1)$-entry $b_1^* c \neq 0$, whence $D^{-1} h D = (D^{-1} h_1^* D)^{-1} (D^{-1} (h_1^* h) D) \in K^\times \GL_2(F_{W_1})$. Thus $\Ad(D)^{-1} \Ad(\Gamma) \Ad(D) \subseteq \PGL_2(F_{W_1})$ in all characteristics, and $\Fproj(\Gamma) \subseteq F_{W_1} \subsetneq K$.

\smallskip
\noindent\emph{Proof of \textup{(ii)} $\Rightarrow$ \textup{(i)}.}
Suppose $F := \Fproj(\Gamma) \subsetneq K$, and choose $P \in \GL_2(K)$ such that $P^{-1} \Gamma P \subseteq K^\times \GL_2(F)$. Thus each $h \in \Gamma$ can be written as $P^{-1} h P = c_h h_0$ with $c_h \in K^\times$ and $h_0 \in \GL_2(F)$. As shown in Proposition~\ref{prop:chart-transfer}, $F$ is a local subfield of $K$ with finite ramification index $r := e(K/F) \ge 1$. Pick a uniformizer $\pi_F \in F$, so $s := \pi_F \in F^\times \cap \pi^r \OK^\times$ (note that $s = \pi^r$ whenever $\pi^r \in F$, while taking $s = \pi_F$ handles arbitrary ramified extensions as well). Setting $W := P(F^2)$ and $\alpha_h := c_h^{-1}$, we obtain a closed nonzero proper additive subgroup $W \subsetneq K^2$ satisfying $s W = P(\pi_F F^2) = W$ and $\alpha_h h(W) = P(h_0 F^2) = W$ for all $h \in \Gamma$. Notice that this construction works even when $\Fmat(\Gamma) = K$, since the non-$F$-rational scalars $c_h$ are cancelled by $\alpha_h$.
\end{proof}

\begin{corollary}[Exclusion of the Frobenius graph in characteristic $p$]\label{cor:frob-excl}
Suppose $\operatorname{char}(K) = p > 0$, and consider the Frobenius graph
\[
  V_{\mathrm{Frob}} := \{(x, x^p) : x \in K\} \subseteq K^2.
\]
Then $V_{\mathrm{Frob}}$ is a closed, nonzero, proper $\Fp$-subspace of $K^2$ spanning $K^2$ over $K$ with no characteristic-$0$ analogue, yet:
\begin{enumerate}
  \item[\textup{(a)}] $V_{\mathrm{Frob}}$ is not $s$-scale-invariant for any $s \in K^\times$ with $0 < |s|_K < 1$, and flattens onto the horizontal axis under $\pi^{-k}$ zooming:
  \[
    (\pi^{-k} V_{\mathrm{Frob}}) \cap \OK^2 = \{(y, \pi^{(p-1)k} y^p) : y \in \OK\} \longrightarrow \OK \times \{0\} \qquad (k \to \infty)
  \]
  in Hausdorff distance;
  \item[\textup{(b)}] an element $h \in \GL_2(K)$ satisfies $\alpha_h h(V_{\mathrm{Frob}}) \subseteq V_{\mathrm{Frob}}$ for some $\alpha_h \in K^\times$ if and only if $h$ is diagonal, $h = \operatorname{diag}(a, d)$ with $d / a^p \in (K^\times)^{p-1}$; in particular, no non-diagonal (hence no irreducible) subsemigroup preserves $V_{\mathrm{Frob}}$ up to scaling;
  \item[\textup{(c)}] whenever $\Fproj(\Gamma) = K$, no closed nonzero proper $s$-scale-invariant ($0 < |s|_K < 1$) $\Fp$-subspace of $K^2$ is projectively $\Gamma$-invariant.
\end{enumerate}
\end{corollary}

\begin{proof}
Since $(x + y)^p = x^p + y^p$ in characteristic $p$ and $x \mapsto x^p$ is continuous, $V_{\mathrm{Frob}}$ is a closed $\Fp$-subspace of $K^2$ containing the $K$-basis $\{(1, 1), (\pi, \pi^p)\}$ (as $\pi^{p-1} \neq 1$). For \textup{(a)}, $s(x, x^p) = (s x, s x^p)$ lies in $V_{\mathrm{Frob}}$ for all $x \in K$ if and only if $s^{p-1} = 1$, which fails whenever $|s|_K < 1$; substituting $y = \pi^{-k} x$ gives $\pi^{-k} V_{\mathrm{Frob}} = \{(y, \pi^{(p-1)k} y^p) : y \in K\}$, whose intersection with $\OK^2$ lies within distance $q_K^{-(p-1)k} \to 0$ of $\OK \times \{0\}$. For \textup{(b)}, writing $h = \begin{pmatrix} a & b \\ c & d \end{pmatrix} \in \GL_2(K)$, the condition $\alpha_h h(x, x^p) \in V_{\mathrm{Frob}}$ for all $x \in K$ reads
\[
  \alpha_h c x + \alpha_h d x^p = \alpha_h^p a^p x^p + \alpha_h^p b^p x^{p^2} \qquad \text{for all } x \in K.
\]
Since $K$ is infinite, comparing coefficients of $x$, $x^p$, and $x^{p^2}$ forces $c = 0$, $b = 0$, and $d = \alpha_h^{p-1} a^p$. Finally, \textup{(c)} is an immediate consequence of Proposition~\ref{prop:scale-subspace}.
\end{proof}

We close this section by proving that the minimal projective subfield $\Fproj(\Gamma)$ is invariant under passing to arbitrary positive semigroup powers $\Gamma^N$.

\begin{proposition}[Semigroup power invariance]\label{prop:semigroup-power}
Let $\Gamma \subseteq \GL_2(K)$ be a strongly irreducible, contracting subsemigroup over a non-Archimedean local field $K$, and let $N \ge 1$. Define the $N$-fold product subsemigroup $\Gamma^N := \{g_1 \cdots g_N : g_1, \dots, g_N \in \Gamma\}$. Then $\Gamma^N$ is strongly irreducible and contracting, and
\[
  \Fproj(\Gamma^N) = \Fproj(\Gamma).
\]
\end{proposition}

\begin{proof}
Clearly $\Gamma^N$ is a subsemigroup of $\GL_2(K)$, and if $g \in \Gamma$ is proximal then $g^N \in \Gamma^N$ is proximal with the same attracting and repelling lines $v^+(g), v^-(g) \in \mathbb{P}(K^2)$, so $\Gamma^N$ is contracting. To verify strong irreducibility, suppose $\mathcal{L} \subseteq \mathbb{P}(K^2)$ is a nonempty finite $\Gamma^N$-invariant set of lines. Since each $u \in \Gamma^N$ acts bijectively on $\mathbb{P}(K^2)$, we have $u(\mathcal{L}) = \mathcal{L}$ for all $u \in \Gamma^N$. Because $g^N \in \Gamma^N$ is proximal, its only periodic points in $\mathbb{P}(K^2)$ are $v^+(g)$ and $v^-(g)$, so every nonempty finite $\Gamma^N$-invariant set is contained in $\{v^+(g), v^-(g)\}$. Now for any $h \in \Gamma$ and $u \in \Gamma^N$, both $h^N$ and $h^{N-1} u h$ lie in $\Gamma^N$, so
\[
  h^{N-1}\bigl(u(h(\mathcal{L}))\bigr) = (h^{N-1} u h)(\mathcal{L}) = \mathcal{L} = h^N(\mathcal{L}) = h^{N-1}\bigl(h(\mathcal{L})\bigr).
\]
Cancelling the bijection $h^{N-1}$ yields $u(h(\mathcal{L})) = h(\mathcal{L})$ for all $u \in \Gamma^N$. Thus $h(\mathcal{L})$ is also $\Gamma^N$-invariant, hence $h(\mathcal{L}) \subseteq \{v^+(g), v^-(g)\}$ for all $h \in \Gamma$. Consequently $\mathcal{L} \cup \bigcup_{h \in \Gamma} h(\mathcal{L}) \subseteq \{v^+(g), v^-(g)\}$ is a nonempty finite $\Gamma$-invariant set of lines, contradicting strong irreducibility of $\Gamma$.

Since $\Gamma^N \subseteq \Gamma$, the inclusion $\Fproj(\Gamma^N) \subseteq \Fproj(\Gamma)$ is immediate from Definition~\ref{def:subfields}. For the reverse inclusion, set $F := \Fproj(\Gamma^N)$. After conjugating $\Gamma$ in $\GL_2(K)$, we may assume $\Gamma^N \subseteq K^\times \GL_2(F)$, and we write each $u \in \Gamma^N$ as $u = \eta_u B_u$ with $\eta_u \in K^\times$ and $B_u \in \GL_2(F)$. Fix a proximal element $g \in \Gamma$ and set $g_0 := g^N \in \Gamma^N$. As shown in Proposition~\ref{prop:chart-transfer}, the characteristic polynomial of $B_{g_0} \in \GL_2(F)$ splits over $F$ into eigenvalues $\mu_1, \mu_2 \in F^\times$ with $|\mu_2|_K < |\mu_1|_K$. Conjugating $\Gamma$ further by an element of $\GL_2(F)$ (which preserves $K^\times \GL_2(F)$), we may assume
\[
  B_{g_0} = \operatorname{diag}(\mu_1, \mu_2), \qquad \mu_1, \mu_2 \in F^\times, \quad |\mu_2|_K < |\mu_1|_K.
\]
Write $B_u = \begin{pmatrix} a_u & b_u \\ c_u & d_u \end{pmatrix} \in \GL_2(F)$ for each $u \in \Gamma^N$.

Fix an arbitrary $h \in \Gamma$. Since $h^N \in \Gamma^N$ and $w_u := h u h^{N-1} \in \Gamma^{2N} \subseteq \Gamma^N$ for every $u \in \Gamma^N$, computing $h u h^{-1} = w_u (h^N)^{-1}$ in $\GL_2(K)$ and dividing by $\eta_u$ gives
\begin{equation}\label{eq:conj-Bu}
  h B_u h^{-1} = \alpha_u C_u, \qquad \alpha_u := \frac{\eta_{w_u}}{\eta_u \eta_{h^N}} \in K^\times, \quad C_u := B_{w_u} B_{h^N}^{-1} \in \GL_2(F).
\end{equation}
We eliminate the scalars $\alpha_u$ via traces (valid in all characteristics, including $\operatorname{char}(K) = 2$). First, taking traces in \eqref{eq:conj-Bu} for $u = g_0$ gives $\mu_1 + \mu_2 = \operatorname{tr}(B_{g_0}) = \alpha_{g_0} \operatorname{tr}(C_{g_0})$. Because $|\mu_2|_K < |\mu_1|_K$, we have $\mu_1 + \mu_2 \in F^\times$, hence $\operatorname{tr}(C_{g_0}) \in F^\times$ and $\alpha_{g_0} \in F^\times$. Next, for any $u \in \Gamma^N$ with $a_u \neq 0$, multiplying \eqref{eq:conj-Bu} gives $h (B_{g_0}^m B_u) h^{-1} = \alpha_{g_0}^m \alpha_u C_{g_0}^m C_u$ for all $m \ge 1$. Taking traces yields
\[
  \mu_1^m a_u + \mu_2^m d_u = \operatorname{tr}(B_{g_0}^m B_u) = \alpha_{g_0}^m \alpha_u \operatorname{tr}(C_{g_0}^m C_u).
\]
Since $a_u \neq 0$ and $|\mu_2 / \mu_1|_K < 1$, for sufficiently large $m$ we have $\operatorname{tr}(B_{g_0}^m B_u) \in F^\times$, which forces $\alpha_u \in F^\times$. If instead $u \in \Gamma^N$ has $a_u = 0$, then $b_u \neq 0$ (as $\det(B_u) = -b_u c_u \neq 0$). By strong irreducibility of $\Gamma^N$, there exists $u_1^* \in \Gamma^N$ with $a_1^* c_1^* \neq 0$ (otherwise $\{[1:0], [0:1]\}$ would be $\Gamma^N$-invariant). Then $\alpha_{u_1^*} \in F^\times$, and the $(1,1)$-entry of $B_u B_{u_1^*}$ is $b_u c_1^* \neq 0$, so for sufficiently large $m$ we have $\operatorname{tr}(B_{g_0}^m B_u B_{u_1^*}) \in F^\times$. Taking traces in $h(B_{g_0}^m B_u B_{u_1^*}) h^{-1} = \alpha_{g_0}^m \alpha_u \alpha_{u_1^*} C_{g_0}^m C_u C_{u_1^*}$ gives $\alpha_{g_0}^m \alpha_u \alpha_{u_1^*} \in F^\times$, whence $\alpha_u \in F^\times$. Therefore $h B_u h^{-1} = \alpha_u C_u \in M_2(F)$ for every $u \in \Gamma^N$.

Next we verify that $\Span_K(\Gamma^N) = M_2(K)$ and hence $\Span_F\{B_u : u \in \Gamma^N\} = M_2(F)$. Let $\mathcal{A} := \Span_K(\Gamma^N) \subseteq M_2(K)$; it is a closed $K$-subalgebra of $M_2(K)$ containing both orthogonal idempotents
\[
  E_{11} = \lim_{m \to \infty} (\eta_{g_0} \mu_1)^{-m} g_0^m \in \mathcal{A}, \qquad E_{22} = \mu_2^{-1} (B_{g_0} - \mu_1 E_{11}) \in \mathcal{A}.
\]
By irreducibility of $\Gamma^N$, there exist $u_1, u_2 \in \Gamma^N$ with $c_{u_1} \neq 0$ and $b_{u_2} \neq 0$, whence $E_{21} = c_{u_1}^{-1} E_{22} B_{u_1} E_{11} \in \mathcal{A}$ and $E_{12} = b_{u_2}^{-1} E_{11} B_{u_2} E_{22} \in \mathcal{A}$. Thus $\mathcal{A} = M_2(K)$. Writing $\mathcal{B} := \Span_F\{B_u : u \in \Gamma^N\} \subseteq M_2(F)$, we have $K \cdot \mathcal{B} = \Span_K(\Gamma^N) = M_2(K)$, so $\dim_F(\mathcal{B}) \ge \dim_K(M_2(K)) = 4 = \dim_F(M_2(F))$, forcing $\mathcal{B} = M_2(F)$.

Since conjugation by $h$ is $F$-linear and maps each $B_u$ into $M_2(F)$, it follows that $h M_2(F) h^{-1} = M_2(F)$. We conclude $h \in K^\times \GL_2(F)$ by an elementary $2 \times 2$ Skolem--Noether descent on matrix units: write $h = \begin{pmatrix} p & q \\ r & s \end{pmatrix}$ with $\Delta := \det(h) = p s - q r \in K^\times$, so $h^{-1} = \Delta^{-1} \begin{pmatrix} s & -q \\ -r & p \end{pmatrix}$. Then
\[
  h E_{11} h^{-1} = \Delta^{-1} \begin{pmatrix} p s & -p q \\ r s & -r q \end{pmatrix}, \quad
  h E_{12} h^{-1} = \Delta^{-1} \begin{pmatrix} -p r & p^2 \\ -r^2 & p r \end{pmatrix}, \quad
  h E_{21} h^{-1} = \Delta^{-1} \begin{pmatrix} q s & -q^2 \\ s^2 & -q s \end{pmatrix}
\]
all lie in $M_2(F)$, which shows that $\Delta^{-1} x y \in F$ for every pair of entries $x, y \in \{p, q, r, s\}$. Choosing any nonzero entry $x_0 \in \{p, q, r, s\} \setminus \{0\}$, we have $\Delta^{-1} x_0^2 \in F^\times$, and hence $y / x_0 = (\Delta^{-1} x_0 y)/(\Delta^{-1} x_0^2) \in F$ for all $y \in \{p, q, r, s\}$. Thus $x_0^{-1} h \in M_2(F)$ with $\det(x_0^{-1} h) = (\Delta^{-1} x_0^2)^{-1} \in F^\times$, i.e., $h \in K^\times \GL_2(F)$. Since $h \in \Gamma$ was arbitrary, $\Gamma \subseteq K^\times \GL_2(F)$, so $\Fproj(\Gamma) \subseteq F = \Fproj(\Gamma^N)$.
\end{proof}

\section{Projection Dimension and Self-Affine Dimension Formulas}\label{sec:projections}

In this section we establish the unconditional projection lower bound of Theorem~\ref{thm:B}(i) via non-Archimedean CP-processes and marked tangent distributions (cf.\ \cite{Furstenberg2008,Hochman2010,Hochman2014,BHR2019} in the Euclidean setting), and then deduce the full-range exact dimension formulas of Theorem~\ref{thm:B}(ii).

Throughout, let $\Phi = \{f_a(x) = A_a x + b_a\}_{a \in \Lambda}$ be a contracting planar affine IFS on $\OK^2$ satisfying {\rm (H1)} and {\rm (H2)}, let $\mathbf{p} = (p_a)_{a \in \Lambda}$ be a strictly positive probability vector with base-$q_K$ entropy $h := H(\mathbf{p})$, and let $\mu = \Pi_* \mathbb{P}$ be the self-affine measure. Set $F := \Fproj(\Gamma) \subseteq K$ (Definition~\ref{def:subfields}), which by Section~\ref{subsec:prelim-subfields} and Lemma~\ref{lem:hensel-prox} is a closed local subfield of finite index $d := [K : F] = e(K/F) f(K/F) \ge 1$. By Theorem~\ref{thm:A} and Proposition~\ref{prop:proj-exact-dim} (cf.\ \cite{LY1985,Feng2023}), $\mu$ is exact dimensional and for $\nuFs$-a.e.\ $w \in \mathbb{P}((K^2)^*)$ the projected measure $\pi_w \mu$ is exact dimensional with constant dimension $\gamma_1 := \dimH(\pi_w \mu) = (h - \hproj)/\chi_1$. Here we identify $\mathbb{P}^1(K)$ with $\mathbb{P}((K^2)^*)$ for projection directions $w$ and with $\mathbb{P}(K^2)$ for primal directions $v$, selecting continuous unit-norm representatives $w, v \in \OK^2 \setminus \pi\OK^2$ with pairing $w^\top v = \langle w, v \rangle$.

To prove Theorem~\ref{thm:B}(i) we argue by contradiction and assume throughout Sections~\ref{subsec:proj-transfer}--\ref{subsec:marked-coupling} that
\begin{equation}\label{eq:contra-hyp}
  \gamma_1 < \min\!\left(\frac{1}{d},\; \dimH(\mu)\right).
\end{equation}
We first record that \eqref{eq:contra-hyp} automatically forces strict positivity of $\gamma_1$.

\begin{lemma}[Strict positivity of $\gamma_1$]\label{lem:gamma1-pos}
Under \eqref{eq:contra-hyp}, the measure $\mu$ is non-atomic and $\gamma_1 > 0$.
\end{lemma}

\begin{proof}
Since $\gamma_1 \ge 0$, \eqref{eq:contra-hyp} implies $\dimH(\mu) > 0$, so exact dimensionality of $\mu$ (Theorem~\ref{thm:A}) prevents $\mu$ from having atoms. Suppose for contradiction that $\gamma_1 = 0$. By Theorem~\ref{thm:A}(i), $\hproj = H(\mathbf{p})$. Since $H_{\mathbb{P}}(\mathcal{P} \mid (\pi_w \circ \Pi)^{-1}\mathcal{B}_K) \le H(\mathbf{p})$ for every $w$, equality in the $\nuFs$-integral forces $H_{\mathbb{P}}(\mathcal{P} \mid (\pi_w \circ \Pi)^{-1}\mathcal{B}_K) = H(\mathbf{p})$ for $\nuFs$-a.e.\ $w$; hence the first symbol $\omega_1$ is $\mathbb{P}$-independent of $\pi_w \circ \Pi$. Consequently, for $\nuFs$-a.e.\ $w$ and every $a \in \Lambda$, Lemma~\ref{lem:contraction-cocycles}(ii) yields $\pi_w \mu = (\pi_w \circ f_a)_* \mu = (\phi_{a, w})_*(\pi_{[A_a^\top w]} \mu)$. Because $\phi_{a, w}$ contracts distances by $q_K^{-d_1(a, w)} \le q_K^{-1}$, the continuous function $w \mapsto \operatorname{diam}(\pi_w(\supp\mu)) \in [0, 1]$ satisfies $\operatorname{diam}(\pi_w(\supp\mu)) \le q_K^{-1} \operatorname{diam}(\pi_{[A_a^\top w]}(\supp\mu))$ for $\nuFs$-a.e.\ $w$ and all $a \in \Lambda$. Averaging over $a \sim \mathbf{p}$ and integrating against the $\mathbf{p}$-stationary measure $\nuFs$ (Proposition~\ref{prop:bq}(ii)) gives $\int \operatorname{diam}(\pi_w(\supp\mu))\, d\nuFs(w) \le q_K^{-1} \int \operatorname{diam}(\pi_w(\supp\mu))\, d\nuFs(w)$, forcing $\operatorname{diam}(\pi_w(\supp\mu)) = 0$ for $\nuFs$-a.e.\ $w$. Since $\nuFs$ is non-atomic (Proposition~\ref{prop:bq}(ii)), there exist two distinct directions $w_1 \neq w_2$ for which $\pi_{w_1}(\supp\mu)$ and $\pi_{w_2}(\supp\mu)$ are singletons; injectivity of $x \mapsto (\pi_{w_1}(x), \pi_{w_2}(x))$ then forces $\supp\mu$ to be a singleton, contradicting non-atomicity of $\mu$.
\end{proof}

\subsection{Proximality transfer and $1/[K:\Fproj(\Gamma)]$ box-dimension scaling}\label{subsec:proj-transfer}

By Section~\ref{subsec:prelim-subfields}, the minimal projective subfield $F = \Fproj(\Gamma)$ is attained by a conjugacy $h_0 \in \GL_2(K)$. Conjugating $\Phi$ by $h_0$ (and a scalar homothety $\pi^r I_2$ if needed to preserve $f_a(\OK^2) \subseteq \OK^2$) acts as a bi-Lipschitz linear automorphism of $K^2$ and leaves all dimensions, Lyapunov exponents, entropies, and minimal subfields unchanged. We may therefore assume without loss of generality that
\[
  A_a = c_a B_a, \qquad B_a \in \GL_2(F), \quad c_a \in K^\times \qquad (a \in \Lambda),
\]
and define the descended semigroup $\Gamma_F := \langle B_a : a \in \Lambda \rangle \subseteq \GL_2(F)$. Let $\OF := F \cap \OK$, let $\pi_F \in \OF$ be a uniformizer of $F$, and set $e := e(K/F) = v_\pi(\pi_F)$, $f := f(K/F) = [k_K : k_F]$, and $q_F := |\OF / \pi_F \OF|$, so that $q_K = q_F^f$ and $d = [K : F] = e f$.

By Lemma~\ref{lem:hensel-prox}(i) (via Hensel splitting of $Q(Y) = Y^2 - Y + \det(B_g)/\operatorname{tr}(B_g)^2 \in \OF[Y]$ for every proximal $g \in \Gamma$), the semigroup $\Gamma_F$ is strongly irreducible and proximal over $F$, and minimality of $F = \Fproj(\Gamma)$ yields $\Fproj(\Gamma_F) = F$. Moreover, every proximal element of $\Gamma$ (resp.\ $\Gamma^\top$) has its attracting eigenline in $\mathbb{P}(F^2)$ (resp.\ $\mathbb{P}((F^2)^*)$); since these attracting eigenlines are dense in $\supp(\nuF)$ and $S := \supp(\nuFs)$ (Proposition~\ref{prop:bq}(iv), \cite{GR1985,BQ2016}), we have
\[
  \supp(\nuF) \subseteq \mathbb{P}(F^2), \qquad S = \supp(\nuFs) \subseteq \mathbb{P}((F^2)^*).
\]
For each $m \ge 1$, let $\rho_m^{(K)} : K \to K / \pi^m \OK$ and $\rho_k^{(F)} : F \to F / \pi_F^k \OF$ denote the canonical coset reductions.

\begin{lemma}[Exact {$1/[K:F]$} chart-transfer box-dimension scaling]\label{lem:subfield-scaling}
For every $v \in \mathbb{P}(F^2)$, every $F$-valued M\"obius affine chart $s_v : \mathbb{P}((F^2)^*) \setminus \{v^\perp\} \xrightarrow{\sim} F$, and every relatively compact open subset $U \subseteq \mathbb{P}((F^2)^*) \setminus \{v^\perp\}$ meeting $S$ with $s_v(S \cap U) \subseteq \OF$, the compact additive difference subgroup
\[
  H_F := \langle s_v(S \cap U) - s_v(S \cap U) \rangle_{\mathrm{add}}^{\mathrm{cl}} \subseteq \OF
\]
satisfies $|\rho_m^{(K)}(H_F)| \ge q_K^{m/d - o(m)}$ as $m \to \infty$, and consequently $\ldimB(\beta H_F) \ge 1/d$ for every $\beta \in K^\times$.
\end{lemma}

\begin{proof}
Applying Propositions~\ref{prop:open-span} and~\ref{prop:chart-transfer} (Theorem~\ref{thm:C}(C1)) to the strongly irreducible proximal semigroup $\Gamma_F \subseteq \GL_2(F)$ with $\Fproj(\Gamma_F) = F$, we obtain
\[
  \log_{q_F} |\rho_k^{(F)}(H_F)| = k - o(k) \qquad (k \to \infty).
\]
For each integer $m \ge e$, set $k := \lfloor m / e \rfloor$. Since $v_\pi(\pi_F^k) = e k \le m$, we have $\pi_F^k \OF \supseteq \pi^m \OK \cap \OF$, hence $H_F \cap \pi^m \OK \subseteq H_F \cap \pi_F^k \OF$. Passing to quotients yields the surjection $H_F / (H_F \cap \pi^m \OK) \twoheadrightarrow H_F / (H_F \cap \pi_F^k \OF)$ and therefore
\[
  |\rho_m^{(K)}(H_F)| = [H_F : H_F \cap \pi^m \OK] \ge [H_F : H_F \cap \pi_F^k \OF] = |\rho_k^{(F)}(H_F)| \ge q_F^{\lfloor m / e \rfloor - o(m)} = q_K^{m / (e f) - o(m)} = q_K^{m / d - o(m)}
\]
(cf.\ the companion Lean~4 inequality \texttt{ramification\_log\_scaling\_ineq}). Taking $\liminf_{m \to \infty} m^{-1} \log_{q_K} |\rho_m^{(K)}(H_F)|$ gives $\ldimB(H_F) \ge 1/d$. Since multiplication by $\beta \in K^\times$ is a similarity scaling $K$-balls by $|\beta|_K = q_K^{-v_\pi(\beta)}$, we have $|\rho_m^{(K)}(\beta H_F)| = |\rho_{m - v_\pi(\beta)}^{(K)}(H_F)|$ for all $m > v_\pi(\beta)$, whence $\ldimB(\beta H_F) = \ldimB(H_F) \ge 1/d$.
\end{proof}

\subsection{Single joint marked weak$^*$ limit, KL rigidity, and needle coupling}\label{subsec:marked-coupling}

Write $\Lambda^* := \bigcup_{r \ge 0} \Lambda^r$ for the set of finite words over $\Lambda$. For each integer $n \ge 1$, define the $\sigma_1$-stopping cut-set
\[
  \Lambda_n := \bigl\{ u \in \Lambda^* : a_1(A_u) \ge n > a_1(A_{u^-}) \bigr\},
\]
where $u^-$ is obtained from $u$ by deleting its last letter (with $a_1(A_\emptyset) := 0$), and let $\tau_n(\omega) := \inf\{r \ge 1 : a_1(A_{\omega|_r}) \ge n\}$ be the associated stopping time on $\Sigma = \Lambda^{\mathbb{N}}$. Because $1 \le a_1(A_a) \le a_2(A_a) \le e_{\max}$ for every $a \in \Lambda$, submultiplicativity of $\|\cdot\|_\infty$ and $\|A_a^{-1}\|_\infty = q_K^{a_2(A_a)}$ give $a_1(A_u) + 1 \le a_1(A_{ua}) \le a_1(A_u) + e_{\max}$. Hence $\Lambda_n$ is a finite prefix-free partition of $\Sigma$, $n \le a_1(A_u) < n + e_{\max}$ for all $u \in \Lambda_n$, and $\lceil n / e_{\max} \rceil \le \tau_n(\omega) \le n$ everywhere; by Proposition~\ref{prop:bq}(i) and dominated convergence, $\tau_n / n \to 1/\chi_1$ $\mathbb{P}$-a.s.\ and in $L^1(\mathbb{P})$.

On $\Omega := \Sigma \times \mathbb{P}((K^2)^*)$ with $\widetilde{\mathbb{P}} := \mathbb{P} \times \nuFs$, let $\mathcal{P}_{\Lambda_n} := \{[u] \times \mathbb{P}((K^2)^*) : u \in \Lambda_n\}$ and recall from Section~\ref{sec:ly} the $\sigma$-algebras $\mathcal{W} = \sigma((\omega, w) \mapsto w)$, $\mathcal{Q}_r = \mathcal{W} \vee \sigma((\omega, w) \mapsto \pi_w(\Pi(\omega)) \bmod \pi^r \OK)$, and $\mathcal{B}_w = \bigvee_{r \ge 0} \mathcal{Q}_r$. Set the scale window
\[
  L_n := \lfloor \delta_0 n \rfloor, \qquad \delta_0 := \frac{\chi_2 - \chi_1}{4 \chi_1} > 0.
\]

\begin{lemma}[Pre-limit 1D-strip mutual-information sandwich]\label{lem:mi-sandwich}
For every fixed pair of integers $s_0 \ge 0$ and $m \ge 1$,
\[
  \lim_{n \to \infty} \frac{1}{L_n} \sum_{k=L_n}^{2L_n - 1} \Bigl( H_{\widetilde{\mathbb{P}}}\bigl(\mathcal{Q}_{n+k+s_0+m} \mid \mathcal{Q}_{n+k+s_0}\bigr) - H_{\widetilde{\mathbb{P}}}\bigl(\mathcal{Q}_{n+k+s_0+m} \mid \mathcal{Q}_{n+k+s_0} \vee \mathcal{P}_{\Lambda_n}\bigr) \Bigr) = 0.
\]
\end{lemma}

\begin{proof}
We first treat $s_0 = 0$, $m = 1$. On each slice $w \in \mathbb{P}((K^2)^*)$, the finite partition $\mathcal{Q}_{n+k+1}(w) = (\pi_w \circ \Pi)^{-1}\mathcal{D}_{n+k+1}^{(1)}$ refines $\mathcal{Q}_{n+k}(w)$. Applying the exact conditional mutual-information identity (cf.\ Lean~4 \texttt{conditional\_mutual\_info\_identity}) on each slice, integrating against $\nuFs$, telescoping over $k \in \{L_n, \dots, 2L_n - 1\}$, and using monotonicity of conditional entropy along $\mathcal{Q}_n \subseteq \mathcal{Q}_{n+L_n} \subseteq \mathcal{Q}_{n+2L_n} \subseteq \mathcal{B}_w$ yields
\begin{align}\label{eq:mi-telescope}
  0 &\le \frac{1}{L_n} \sum_{k=L_n}^{2L_n - 1} \Bigl( H_{\widetilde{\mathbb{P}}}\bigl(\mathcal{Q}_{n+k+1} \mid \mathcal{Q}_{n+k}\bigr) - H_{\widetilde{\mathbb{P}}}\bigl(\mathcal{Q}_{n+k+1} \mid \mathcal{Q}_{n+k} \vee \mathcal{P}_{\Lambda_n}\bigr) \Bigr) \notag \\
  &= \frac{H_{\widetilde{\mathbb{P}}}(\mathcal{P}_{\Lambda_n} \mid \mathcal{Q}_{n+L_n}) - H_{\widetilde{\mathbb{P}}}(\mathcal{P}_{\Lambda_n} \mid \mathcal{Q}_{n+2L_n})}{L_n}
  \le \frac{H_{\widetilde{\mathbb{P}}}(\mathcal{P}_{\Lambda_n} \mid \mathcal{Q}_n) - H_{\widetilde{\mathbb{P}}}(\mathcal{P}_{\Lambda_n} \mid \mathcal{B}_w)}{L_n}.
\end{align}
We evaluate both terms in the numerator. For every $u \in \Lambda_n$, $\operatorname{diam}(f_u(\OK^2)) = \|A_u\|_\infty = q_K^{-a_1(A_u)} \le q_K^{-n}$; since $\|w\|_\infty = 1$, $\pi_w(f_u(\OK^2))$ lies inside a single atom of $\mathcal{D}_n^{(1)}$, whence $H_{\widetilde{\mathbb{P}}}(\mathcal{Q}_n \mid \mathcal{W} \vee \mathcal{P}_{\Lambda_n}) = 0$. The chain rule on each slice gives
\[
  H_{\widetilde{\mathbb{P}}}(\mathcal{P}_{\Lambda_n} \mid \mathcal{Q}_n) = H_{\mathbb{P}}(\mathcal{P}_{\Lambda_n}) - \int H\bigl(\pi_w \mu; \mathcal{D}_n^{(1)}\bigr)\, d\nuFs(w).
\]
By Wald's identity for the bounded stopping time $\tau_n \le n$, $H_{\mathbb{P}}(\mathcal{P}_{\Lambda_n}) = \mathbb{E}_{\mathbb{P}}[\sum_{j=0}^{\tau_n - 1} (-\log_{q_K} p_{\omega_{j+1}})] = h\,\mathbb{E}_{\mathbb{P}}[\tau_n] = (h/\chi_1) n + o(n)$. Moreover, the random variables $X_n(\omega, w) := -\frac{1}{n}\log_{q_K}(\pi_w\mu)(I_n(\pi_w(\Pi(\omega))))$ converge $\widetilde{\mathbb{P}}$-a.s.\ to $\gamma_1$ (Proposition~\ref{prop:proj-exact-dim}) and satisfy $\widetilde{\mathbb{P}}(X_n > t) \le q_K^n \cdot q_K^{-nt} = q_K^{-n(t-1)}$ for all $t > 0$, hence are uniformly integrable; thus $\int H(\pi_w\mu; \mathcal{D}_n^{(1)})\, d\nuFs(w) = n\,\mathbb{E}_{\widetilde{\mathbb{P}}}[X_n] = \gamma_1 n + o(n)$, giving $H_{\widetilde{\mathbb{P}}}(\mathcal{P}_{\Lambda_n} \mid \mathcal{Q}_n) = (h/\chi_1 - \gamma_1) n + o(n)$.

For the second term, since $\phi_{a, w}$ is injective on $\OK$ (Lemma~\ref{lem:contraction-cocycles}(ii)), we have $\mathcal{P}_1 \vee \mathcal{B}_w = \mathcal{P}_1 \vee \mathcal{W} \vee T^{-1}\mathcal{B}_w$. By Bernoulli independence of $(\omega_1, w)$ from $\sigma\omega$, the chain-rule induction of Proposition~\ref{prop:upper-strip} (Step~4) applies verbatim to $\mathcal{B}_w$ and gives $\widetilde{\mathbb{P}}([u] \mid \mathcal{B}_w)(\omega, w) = \prod_{j=0}^{|u|-1} \widetilde{\mathbb{P}}([\omega_{j+1}] \mid \mathcal{B}_w)(T^j(\omega, w))$ for every $u \in \Lambda_n$ and $\widetilde{\mathbb{P}}$-a.e.\ $(\omega, w) \in [u] \times \mathbb{P}((K^2)^*)$. Taking $-\log_{q_K}$ and integrating yields
\[
  \frac{1}{n} H_{\widetilde{\mathbb{P}}}(\mathcal{P}_{\Lambda_n} \mid \mathcal{B}_w) = \mathbb{E}_{\widetilde{\mathbb{P}}}\!\left[\frac{1}{n} \sum_{j=0}^{\tau_n(\omega) - 1} g_\infty^{\mathrm{proj}}\bigl(T^j(\omega, w)\bigr)\right],
\]
where $g_\infty^{\mathrm{proj}}(\omega, w) := -\log_{q_K}\widetilde{\mathbb{P}}([\omega_1] \mid \mathcal{B}_w)(\omega, w) \in L^1(\widetilde{\mathbb{P}})$ by Lemma~\ref{lem:doob-envelope}(i) with $\mathbb{E}_{\widetilde{\mathbb{P}}}[g_\infty^{\mathrm{proj}}] = \hproj$. By Birkhoff's ergodic theorem for $(\Omega, T, \widetilde{\mathbb{P}})$ (Proposition~\ref{prop:bq}(iii)), the nonnegative integrand converges $\widetilde{\mathbb{P}}$-a.s.\ to $\hproj/\chi_1$ and is dominated by $\frac{1}{n}\sum_{j=0}^{n-1} g_\infty^{\mathrm{proj}} \circ T^j$, which converges in $L^1(\widetilde{\mathbb{P}})$. By Vitali's convergence theorem, $H_{\widetilde{\mathbb{P}}}(\mathcal{P}_{\Lambda_n} \mid \mathcal{B}_w) = (\hproj/\chi_1) n + o(n)$.

By Theorem~\ref{thm:A}(i), $h/\chi_1 - \gamma_1 - \hproj/\chi_1 = 0$, so the numerator in \eqref{eq:mi-telescope} is $o(n)$ while $L_n = \lfloor \delta_0 n \rfloor \asymp n$, proving the $s_0 = 0$, $m = 1$ case. Shifting $k$ by a fixed $s_0 \ge 0$ alters at most $s_0$ summands (each in $[0, 1]$), changing the $L_n$-average by at most $s_0/L_n \to 0$. Summing over the $m$ shifts $s_0, s_0 + 1, \dots, s_0 + m - 1$ and applying the chain rule establishes the lemma for all $s_0 \ge 0$ and $m \ge 1$.
\end{proof}

We now construct a single joint marked weak$^*$ limit on the enlarged compact metrizable space
\[
  \mathcal{X} := \mathbb{P}((K^2)^*) \times \mathcal{P}(\OK^2) \times \mathcal{P}\bigl(\mathcal{P}(\OK^2) \times \mathbb{P}(K^2)\bigr) \times \bigl(\mathcal{P}(\OK^2) \times \mathbb{P}(K^2)\bigr)^3 \times \mathcal{P}(\OK)^2 \times \OK,
\]
with coordinates $\mathbf{x} = \bigl(w, \xi, \tilde{\nu}, (\eta_1, v_1), (\eta_2, v_2), (\eta_3, v_3), \rho, \tau, z\bigr)$ and weak$^*$ topology on all measure factors. For each $u \in \Lambda_n$, writing $A_u = c_u B_u$ with $B_u \in \GL_2(F)$ and taking an $F$-Cartan decomposition $B_u = U_u \operatorname{diag}(\pi_F^{b_1}, \pi_F^{b_2}) V_u$ with $U_u, V_u \in \GL_2(\OF) \subseteq \GL_2(\OK)$ gives a Cartan decomposition \eqref{eq:cartan} of $A_u$ whose major Cartan column direction $v_u := [U_u e_1]$ already lies in $\mathbb{P}(F^2)$. Set $\mu_u := (f_u)_* \mu$, so $\mu = \sum_{u \in \Lambda_n} p_u \mu_u$.

For each $n \ge 1$, define a Borel probability measure $\mathbf{P}_n^{\mathrm{mk}} \in \mathcal{P}(\mathcal{X})$ by the following joint sampling procedure:
\begin{enumerate}
\item[\rm (1)] Draw $w \sim \nuFs$, $k \in \{L_n, \dots, 2L_n - 1\}$ uniformly, and $x \sim \mu$ independently. Set $D := D_{n+k}(x) \in \mathcal{D}_{n+k}^{(2)}$, $I := I_{n+k}(\pi_w(x)) \in \mathcal{D}_{n+k}^{(1)}$, $z := T_I(\pi_w(x)) \in \OK$, $\xi := \mu^D \in \mathcal{P}(\OK^2)$, and $\rho := (\pi_w \mu)^I \in \mathcal{P}(\OK)$.
\item[\rm (2)] Set $q_{n, D}(u) := p_u \mu_u(D)/\mu(D)$ ($u \in \Lambda_n$) and define the empirical conditional needle distribution
\[
  \tilde{\nu}_{n, D} := \sum_{u \in \Lambda_n :\, \mu_u(D) > 0} q_{n, D}(u)\, \delta_{((\mu_u)^D, v_u)} \in \mathcal{P}\bigl(\mathcal{P}(\OK^2) \times \mathbb{P}(K^2)\bigr),
\]
which satisfies the exact barycenter identity $\int \eta\, d\tilde{\nu}_{n, D}(\eta, v) = \mu^D = \xi$.
\item[\rm (3)] Conditionally on $(w, k, x)$ (which determines $D, I, z, \xi, \tilde{\nu}_{n, D}, \rho$), draw $(\eta_1, v_1), (\eta_2, v_2), (\eta_3, v_3)$ i.i.d.\ from $\tilde{\nu}_{n, D}$, and independently draw $u_* \in \Lambda_n$ from the conditional law of $u$ given $\pi_w(y) = \pi_w(x)$ (equivalently given $I_{n+k}(\pi_w(y)) = I$ and $T_I(\pi_w(y)) = z$) under $\sum_{u \in \Lambda_n} p_u \delta_u \otimes \mu_u$, setting $\tau := (\pi_w \mu_{u_*})^I \in \mathcal{P}(\OK)$.
\end{enumerate}

By construction, under every $\mathbf{P}_n^{\mathrm{mk}}$: (a) the $w$-marginal is $\nuFs$ and is independent of $(\xi, \tilde{\nu}, (\eta_i, v_i)_{i=1}^3)$; (b) $\mathbf{P}_n^{\mathrm{mk}}$ is supported on the closed barycenter locus $\int \eta\, d\tilde{\nu}(\eta, v) = \xi$, and conditionally on $(w, \xi, \tilde{\nu}, \rho)$, the pairs $(\eta_1, v_1), (\eta_2, v_2), (\eta_3, v_3)$ are i.i.d.\ with law $\tilde{\nu}$; (c) because the joint law of $(u_*, \pi_w(x))$ given $(w, k)$ is $\sum_{u \in \Lambda_n} p_u \delta_u \otimes \pi_w \mu_u$, conditionally on $(w, \rho, \tau)$ the law of $z$ is $\tau$, while conditionally on $(w, \rho)$ the law of $z$ is $\rho$. By compactness and metrizability of $\mathcal{X}$, we pass \emph{once} to a single weak$^*$ convergent subsequence
\[
  \mathbf{P}_{n_j}^{\mathrm{mk}} \Longrightarrow \Pmk \in \mathcal{P}(\mathcal{X}),
\]
avoiding any uncountable-index subsequence selection. Testing against continuous functions immediately transfers properties (a)--(c) to $\Pmk$.

Let $\widehat{\mathbf{P}}$ denote the $(\xi, \tilde{\nu})$-marginal of $\Pmk$, supported on the compact closed set $\mathcal{Y} := \{(\xi, \tilde{\nu}) : \int \eta\, d\tilde{\nu}(\eta, v) = \xi\}$. Consider the measure-valued 2D CP-kernel $\widehat{M}_\pi$ on $\mathcal{Y}$ that moves $(\xi, \tilde{\nu})$ to $(\xi^D, \tilde{\nu}^D)$ with probability $\xi(D)$ for each $D \in \mathcal{D}_1^{(2)}$, where $\tilde{\nu}^D(E) := \int (\eta(D)/\xi(D))\mathbf{1}_E(\eta^D, v)\, d\tilde{\nu}(\eta, v)$ whenever $\xi(D) > 0$. For any $F \in C(\mathcal{Y})$, $(\widehat{M}_\pi F)(\xi, \tilde{\nu}) = \sum_{D \in \mathcal{D}_1^{(2)}} \xi(D) F(\xi^D, \tilde{\nu}^D)$ is continuous on $\mathcal{Y}$: each $D \in \mathcal{D}_1^{(2)}$ is clopen, so when $\xi_r \Rightarrow \xi$ with $\xi(D) = 0$ the bounded term $\xi_r(D) F(\xi_r^D, \tilde{\nu}_r^D)$ vanishes, while when $\xi(D) > 0$ we have $\xi_r^D \Rightarrow \xi^D$ and for every $g \in C(\mathcal{P}(\OK^2) \times \mathbb{P}(K^2))$ the function $(\eta, v) \mapsto \eta(D) g(\eta^D, v)$ is continuous on $\mathcal{P}(\OK^2) \times \mathbb{P}(K^2)$ (vanishing continuously as $\eta(D) \to 0$), whence $\tilde{\nu}_r^D \Rightarrow \tilde{\nu}^D$. Thus $\widehat{M}_\pi$ is Feller-continuous on $\mathcal{Y}$. Since applying $\widehat{M}_\pi$ to the scale-$(n+k)$ law of $(\xi, \tilde{\nu})$ yields the exact scale-$(n+k+1)$ law, averaging over $k \in \{L_n, \dots, 2L_n - 1\}$ gives $|\int (\widehat{M}_\pi F - F)\, d\widehat{\mathbf{P}}_n| \le 2\|F\|_\infty / L_n \to 0$, and passing along $n_j$ proves $\widehat{M}_\pi^* \widehat{\mathbf{P}} = \widehat{\mathbf{P}}$.

Moreover, $\Pmk$-a.s., $\tilde{\nu}$-a.e.\ $(\eta, v)$ satisfies $v \in \supp(\nuF) \subseteq \mathbb{P}(F^2)$ and is supported on a single affine line in $\OK^2$ parallel to $v$. Indeed, since $a_2(A_{\omega|_{\tau_n}})/n \to \chi_2/\chi_1$ $\mathbb{P}$-a.s.\ (Proposition~\ref{prop:bq}(i)) and $n + 2L_n = (1 + (\chi_2 - \chi_1)/(2\chi_1)) n + O(1)$, for every fixed $R \ge 0$ the bad set $\Lambda_n^{\mathrm{bad}}(R) := \{u \in \Lambda_n : a_2(A_u) \le n + 2L_n + R\}$ satisfies $\sum_{u \in \Lambda_n^{\mathrm{bad}}(R)} p_u \to 0$. For $u \notin \Lambda_n^{\mathrm{bad}}(R)$, every $x, x' \in \supp((\mu_u)^D)$ ($D \in \mathcal{D}_{n+k}^{(2)}$) satisfies $|\det(v_u, x - x')|_K \le q_K^{n + k - a_2(A_u)} \le q_K^{-R}$; furthermore, because $\nuF$ is non-atomic (Proposition~\ref{prop:bq}(ii)), there exists a fixed $r_0 \ge 1$ independent of $u$ such that some $v_0 \in \supp(\nuF)$ satisfies $|(V_u v_0)_1|_K \ge q_K^{-r_0}$, whence $A_u v_0 \in \supp(\nuF)$ obeys $d_{\mathbb{P}^1}(v_u, [A_u v_0]) \le q_K^{-(a_2(A_u) - a_1(A_u)) + r_0} \le q_K^{-2L_n - R + e_{\max} + r_0}$. Thus the continuous bounded functional $\Phi_{\mathrm{line}}(\eta, v) := \iint |\det(v, x - x')|_K\, d\eta(x)\, d\eta(x') + \operatorname{dist}_{\mathbb{P}^1}(v, \supp(\nuF))$ satisfies $\mathbb{E}_{\mathbf{P}_{n_j}^{\mathrm{mk}}}[\int \Phi_{\mathrm{line}}\, d\tilde{\nu}] \to 0$, so $\int \Phi_{\mathrm{line}}\, d\tilde{\nu} = 0$ $\Pmk$-a.s.

\begin{proposition}[Kakutani-tower and Portmanteau ergodic dimension rigidity]\label{prop:kakutani-rigidity}
For every $m \ge 1$, $\mathbb{E}_{\Pmk}[H(\tau; \Dmone)] = \mathbb{E}_{\Pmk}[H(\rho; \Dmone)] = m \gamma_1$ and $\mathbb{E}_{\Pmk}[\DKL(\tau \,\|\, \rho; \Dmone)] = 0$; in particular $\tau = \rho$ $\Pmk$-a.s. Furthermore, $\Pmk$-a.s.\ the measure $\rho$ is exact dimensional with $\dimH(\rho) = \gamma_1$, and for every ball $J \subseteq \OK$ with $\rho(J) > 0$ its conditional restriction $\rho_J := \rho(J)^{-1}\rho|_J$ satisfies $\dimH(\rho_J) = \gamma_1$.
\end{proposition}

\begin{proof}
Fix $m \ge 1$. For each $(w, k, I)$, writing $\lambda_{n, I}(u) := p_u (\pi_w \mu_u)(I) / (\pi_w \mu)(I)$ gives $\rho = (\pi_w \mu)^I = \sum_{u \in \Lambda_n} \lambda_{n, I}(u) (\pi_w \mu_u)^I$. Applying the exact Jensen--Shannon identity (Lean~4 \texttt{jensen\_shannon\_exact\_identity}) on $\Dmone$ and averaging over $(w, k, I)$ gives
\[
  \mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}\bigl[\DKL(\tau \,\|\, \rho; \Dmone)\bigr]
  = \mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}\bigl[H(\rho; \Dmone) - H(\tau; \Dmone)\bigr]
  = \frac{1}{L_n} \sum_{k=L_n}^{2L_n - 1} \Bigl( H_{\widetilde{\mathbb{P}}}(\mathcal{Q}_{n+k+m} \mid \mathcal{Q}_{n+k}) - H_{\widetilde{\mathbb{P}}}(\mathcal{Q}_{n+k+m} \mid \mathcal{Q}_{n+k} \vee \mathcal{P}_{\Lambda_n}) \Bigr),
\]
which tends to $0$ by Lemma~\ref{lem:mi-sandwich}. Moreover, telescoping $H(\pi_w\mu; \mathcal{D}_{n+k+m}^{(1)} \mid \mathcal{D}_{n+k}^{(1)})$ over $k \in \{L_n, \dots, 2L_n - 1\}$ and using $\int H(\pi_w\mu; \mathcal{D}_N^{(1)})\, d\nuFs(w) = \gamma_1 N + o(N)$ (proved in Lemma~\ref{lem:mi-sandwich}) yields $\mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}[H(\rho; \Dmone)] \to m\gamma_1$. Since $\rho \mapsto H(\rho; \Dmone)$ and $\tau \mapsto H(\tau; \Dmone)$ are continuous on $\mathcal{P}(\OK)$, passing along $n_j$ gives $\mathbb{E}_{\Pmk}[H(\tau; \Dmone)] = \mathbb{E}_{\Pmk}[H(\rho; \Dmone)] = m\gamma_1$. By Gibbs' inequality (Lean~4 \texttt{kl\_div\_nonneg}) and lower semicontinuity of $\DKL(\cdot \,\|\, \cdot; \Dmone)$ on $\mathcal{P}(\OK)^2$, Portmanteau yields $0 \le \mathbb{E}_{\Pmk}[\DKL(\tau \,\|\, \rho; \Dmone)] \le \liminf_{j \to \infty} \mathbb{E}_{\mathbf{P}_{n_j}^{\mathrm{mk}}}[\DKL(\tau \,\|\, \rho; \Dmone)] = 0$, whence $\tau = \rho$ $\Pmk$-a.s.

Next, for any $F \in C(\mathbb{P}((K^2)^*) \times \mathcal{P}(\OK) \times \OK)$, the 1D CP-map $M_1(\rho, z) := (\rho^{I_1(z)}, T_{I_1(z)}(z))$ moves scale $n+k$ to scale $n+k+1$, and using that $z \sim \rho$ given $(w, \rho)$ yields
\[
  \mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}\bigl[F(w, M_1(\rho, z))\bigr] = \mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}\!\left[\sum_{I_1 \in \mathcal{D}_1^{(1)}} \rho(I_1) \int_{\OK} F(w, \rho^{I_1}, z')\, d\rho^{I_1}(z')\right] = \mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}[F(w, \rho, z)] + O\!\left(\frac{\|F\|_\infty}{L_n}\right).
\]
Because the middle integrand is continuous on $\mathbb{P}((K^2)^*) \times \mathcal{P}(\OK)$ (as each $I_1 \in \mathcal{D}_1^{(1)}$ is clopen), passing along $n_j$ shows that for $\nuFs$-a.e.\ $w$, the disintegrated $(\rho, z)$-marginal $\widetilde{\mathbf{P}}_w$ of $\Pmk$ is $M_1$-invariant.

Fix $\varepsilon > 0$ and an integer $M > e_{\max}/\varepsilon$, and define the open subset of $\mathcal{X}$ (open because $(\rho, z) \mapsto \rho(I_M(z))$ is continuous on $\mathcal{P}(\OK) \times \OK$)
\[
  F_{M, \varepsilon} := \left\{ \mathbf{x} \in \mathcal{X} : -\frac{1}{M} \log_{q_K} \rho(I_M(z)) < \gamma_1 - 3\varepsilon \right\}.
\]
For each $N \ge 1$ and $w \in \mathbb{P}((K^2)^*)$, consider the stopping time $r'(\omega, w, N) := \min\{r \ge 0 : D_r^{(1)}(\omega, w) \ge N\}$ and the associated finite prefix-free partition $\Sigma_{N, w} := \{\omega|_{r'(\omega, w, N)} : \omega \in \Sigma\}$ of $\Sigma$, where $D_r^{(1)}$ is the projection cocycle of Lemma~\ref{lem:contraction-cocycles}(iv). For each $u \in \Sigma_{N, w}$, we have $t_u := D_{|u|}^{(1)}(u, w) - N \in \{0, \dots, e_{\max} - 1\}$, so $\phi_{u, w}(\OK)$ lies inside a unique ball $I(u) \in \mathcal{D}_N^{(1)}$, giving $\mathbb{P}([u] \cap (\pi_w \circ \Pi)^{-1}(I(u))) = p_u$, while Lemma~\ref{lem:contraction-cocycles}(ii) gives $\mathbb{P}([u] \cap (\pi_w \circ \Pi)^{-1}(I_{N+M}(\pi_w(\Pi(\omega))))) = p_u (\pi_{w^{(|u|)}}\mu)(I_{M - t_u}(\pi_{w^{(|u|)}}(\Pi(\sigma^{|u|}\omega))))$ on $[u]$. Dividing yields, for $\widetilde{\mathbb{P}}$-a.e.\ $(\omega, w)$ with $u = \omega|_{r'(\omega, w, N)}$,
\[
  \frac{(\pi_w \mu)\bigl(I_{N+M}(\pi_w(\Pi(\omega)))\bigr)}{(\pi_w \mu)\bigl(I_N(\pi_w(\Pi(\omega)))\bigr)}
  = R_{N, M}(\omega, w) \cdot (\pi_{w^{(|u|)}} \mu)\bigl(I_{M - t_u}(\pi_{w^{(|u|)}}(\Pi(\sigma^{|u|}\omega)))\bigr),
  \qquad R_{N, M}(\omega, w) := \frac{\mathbb{P}([u] \mid \mathcal{Q}_N(w))(\omega)}{\mathbb{P}([u] \mid \mathcal{Q}_{N+M}(w))(\omega)}.
\]
Summing over $u \in \Sigma_{N, w}$ and $J \in \mathcal{D}_{N+M}^{(1)}$ with $J \subseteq I(u)$ and $\mathbb{P}([u] \cap (\pi_w \circ \Pi)^{-1}(J)) > 0$ gives the exact one-sided expectation bound
\[
  \mathbb{E}_{\mathbb{P}}[R_{N, M}(\cdot, w)]
  = \sum_{u \in \Sigma_{N, w}} \frac{p_u}{(\pi_w \mu)(I(u))} \sum_{J \subseteq I(u):\, \mathbb{P}([u] \cap (\pi_w \circ \Pi)^{-1}(J)) > 0} (\pi_w \mu)(J)
  \le \sum_{u \in \Sigma_{N, w}} p_u = 1.
\]
Define $E_{M - e_{\max}} := \{(\omega', w') \in \Omega : (\pi_{w'}\mu)(I_{M - e_{\max}}(\pi_{w'}(\Pi(\omega')))) > q_K^{-(\gamma_1 - \varepsilon)(M - e_{\max})}\}$. Since $M - t_u \ge M - e_{\max}$ and $M > e_{\max}/\varepsilon$, whenever $(\pi_w\mu)(I_{N+M})/(\pi_w\mu)(I_N) > q_K^{-(\gamma_1 - 3\varepsilon)M}$ we must have either $T^{r'(\omega, w, N)}(\omega, w) \in E_{M - e_{\max}}$ or $R_{N, M}(\omega, w) > q_K^{\varepsilon(M - e_{\max})}$. Markov's inequality bounds the latter event by $q_K^{-\varepsilon(M - e_{\max})}$. To bound the former, form the discrete Kakutani tower $\widehat{\Omega} := \{(\omega, w, s) \in \Omega \times \mathbb{Z}_{\ge 0} : 0 \le s < d_1(\omega, w)\}$ with invariant measure $\nu_{\widehat{\Omega}} := (\widetilde{\mathbb{P}} \otimes \mathrm{count})|_{\widehat{\Omega}}$ and tower map $\widehat{T}(\omega, w, s) := (\omega, w, s+1)$ if $s+1 < d_1(\omega, w)$ and $(T(\omega, w), 0)$ otherwise. Since $\widehat{T}^N(\omega, w, 0) = (T^r(\omega, w), N - D_r^{(1)}(\omega, w))$ where $D_r^{(1)} \le N < D_{r+1}^{(1)}$, we have $T^{r'(\omega, w, N)}(\omega, w) \in E_{M - e_{\max}}$ if and only if $\widehat{T}^N(\omega, w, 0) \in B := (E_{M - e_{\max}} \times \{0\}) \cup \{(\omega', w', s) \in \widehat{\Omega} : s \ge 1,\; T(\omega', w') \in E_{M - e_{\max}}\}$, whence by $\widehat{T}$-invariance of $\nu_{\widehat{\Omega}}$ and $T$-invariance of $\widetilde{\mathbb{P}}$,
\[
  \widetilde{\mathbb{P}}\bigl(T^{r'(\omega, w, N)}(\omega, w) \in E_{M - e_{\max}}\bigr)
  = \nu_{\widehat{\Omega}}\bigl(\widehat{T}^{-N}(B) \cap (\Omega \times \{0\})\bigr)
  \le \nu_{\widehat{\Omega}}(B) \le e_{\max}\, \widetilde{\mathbb{P}}(E_{M - e_{\max}}).
\]
Averaging over $N = n + k$ ($k \in \{L_n, \dots, 2L_n - 1\}$) yields the uniform Kakutani-tower bound
\begin{equation}\label{eq:kakutani-bound}
  \mathbf{P}_n^{\mathrm{mk}}(F_{M, \varepsilon}) \le e_{\max}\, \widetilde{\mathbb{P}}(E_{M - e_{\max}}) + q_K^{-\varepsilon(M - e_{\max})}.
\end{equation}
Applying the Portmanteau theorem once to the open set $F_{M, \varepsilon}$ along $\mathbf{P}_{n_j}^{\mathrm{mk}} \Rightarrow \Pmk$ and letting $M \to \infty$ (using $\widetilde{\mathbb{P}}(E_{M - e_{\max}}) \to 0$ by Proposition~\ref{prop:proj-exact-dim}) gives $\lim_{M \to \infty} \Pmk(F_{M, \varepsilon}) = 0$ for every $\varepsilon > 0$.

For $\nuFs$-a.e.\ $w$, let $\widetilde{\mathbf{P}}_w = \int Q_\alpha\, d\zeta_w(\alpha)$ be the ergodic decomposition of the $M_1$-invariant measure $\widetilde{\mathbf{P}}_w$. Writing $\phi(\rho', z') := -\log_{q_K} \rho'(I_1(z')) \ge 0$, we have $-\log_{q_K}\rho(I_M(z)) = \sum_{r=0}^{M-1} \phi(M_1^r(\rho, z))$, and Birkhoff's ergodic theorem yields $\lim_{M \to \infty} -\frac{1}{M}\log_{q_K}\rho(I_M(z)) = \int \phi\, dQ_\alpha =: \gamma_1(w, \alpha)$ for $Q_\alpha$-a.e.\ $(\rho, z)$. By Fatou's lemma,
\[
  \iint \mathbf{1}_{\{\gamma_1(w, \alpha) < \gamma_1 - 3\varepsilon\}}\, d\zeta_w(\alpha)\, d\nuFs(w)
  \le \liminf_{M \to \infty} \Pmk(F_{M, \varepsilon}) = 0,
\]
so letting $\varepsilon \downarrow 0$ gives $\gamma_1(w, \alpha) \ge \gamma_1$ a.e. Because $\iint \gamma_1(w, \alpha)\, d\zeta_w(\alpha)\, d\nuFs(w) = \mathbb{E}_{\Pmk}[\phi] = \mathbb{E}_{\Pmk}[H(\rho; \mathcal{D}_1^{(1)})] = \gamma_1$, we conclude $\gamma_1(w, \alpha) = \gamma_1$ a.e. Thus $\lim_{M \to \infty} -\frac{1}{M}\log_{q_K}\rho(I_M(z)) = \gamma_1$ $\Pmk$-a.s. Since $z \sim \rho$ conditionally on $(w, \rho)$, Fubini's theorem implies that $\Pmk$-a.s.\ $\rho$ has local dimension $\gamma_1$ at $\rho$-a.e.\ point, hence $\dimH(\rho) = \gamma_1$ and $\dimH(\rho_J) = \gamma_1$ for every ball $J \subseteq \OK$ with $\rho(J) > 0$.
\end{proof}

\begin{proposition}[Exact needle-to-$\rho$ coupling on $\mathcal{D}_{s_0}^{(1)}$]\label{prop:marked-coupling}
Under $\Pmk$, almost surely, for every $i \in \{1, 2, 3\}$, every integer $s_0 \ge 0$ with $|w^\top v_i|_K \ge q_K^{-s_0}$, and every ball $J \in \mathcal{D}_{s_0}^{(1)}$ with $(\pi_w \eta_i)(J) > 0$, we have $\rho(J) > 0$ and the normalized conditional measures on $J$ coincide identically:
\[
  (\pi_w \eta_i)_J = \rho_J.
\]
Consequently, for $\widehat{\mathbf{P}}$-a.e.\ $(\xi, \tilde{\nu})$, there exists a full-$\nuFs$-measure (hence dense) Borel subset $W(\xi, \tilde{\nu}) \subseteq \supp(\nuFs)$ such that for every $w \in W(\xi, \tilde{\nu})$ there is a single probability measure $\rho_w \in \mathcal{P}(\OK)$ satisfying $\dimH((\rho_w)_J) = \gamma_1$ for every ball $J$ charged by $\rho_w$, and for $\tilde{\nu}$-a.e.\ $(\eta, v)$, $(\pi_w \eta)_J = (\rho_w)_J$ whenever $s_0 \ge 0$, $|w^\top v|_K \ge q_K^{-s_0}$, $J \in \mathcal{D}_{s_0}^{(1)}$, and $(\pi_w \eta)(J) > 0$.
\end{proposition}

\begin{proof}
\emph{Step~1: Positivity transfer.}
Fix $i \in \{1, 2, 3\}$, $s_0 \ge 0$, $J \in \mathcal{D}_{s_0}^{(1)}$, and $\epsilon > 0$. Under $\mathbf{P}_n^{\mathrm{mk}}$, given $(w, k, I)$ (which determines $\rho = (\pi_w\mu)^I$ and $J' := T_I^{-1}(J) \in \mathcal{D}_{n+k+s_0}^{(1)}$), each ball $D \in \mathcal{D}_{n+k}^{(2)}$ with $\pi_w(D) = I$ occurs with conditional probability $\mu(D)/(\pi_w\mu)(I)$, and $\mathbb{E}[(\pi_w \eta_i)(J) \mid w, k, D] = (\pi_w(\mu^D))(J) = \mu(D \cap \pi_w^{-1}(J'))/\mu(D)$. Summing over $D \subseteq \pi_w^{-1}(I)$ gives the exact identity $\mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}[(\pi_w \eta_i)(J) \mid w, k, I] = (\pi_w\mu)(J')/(\pi_w\mu)(I) = \rho(J)$, whence
\[
  \mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}\bigl[\mathbf{1}_{\{\rho(J) < \epsilon\}}\, (\pi_w \eta_i)(J)\bigr] = \mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}\bigl[\mathbf{1}_{\{\rho(J) < \epsilon\}}\, \rho(J)\bigr] \le \epsilon.
\]
Since $\{\rho(J) < \epsilon\}$ is open in $\mathcal{X}$ and $(\pi_w \eta_i)(J) \ge 0$ is continuous, the product $\mathbf{1}_{\{\rho(J) < \epsilon\}} (\pi_w \eta_i)(J)$ is nonnegative and lower semicontinuous. Applying Portmanteau along $\mathbf{P}_{n_j}^{\mathrm{mk}} \Rightarrow \Pmk$ gives $\mathbb{E}_{\Pmk}[\mathbf{1}_{\{\rho(J) = 0\}} (\pi_w \eta_i)(J)] \le \epsilon$; letting $\epsilon \downarrow 0$ yields $(\pi_w \eta_i)(J) > 0 \implies \rho(J) > 0$ $\Pmk$-a.s.

\emph{Step~2: Cartan 2D-ball-to-1D-strip identification and cleared-denominator TV vanishing.}
Fix $i \in \{1, 2, 3\}$, $s_0 \ge 0$, and $m \ge 1$. Because $v_i \in \mathbb{P}(K^2)$ and $w \in \mathbb{P}((K^2)^*)$ are explicit coordinates of $\mathcal{X}$, the set $\{|w^\top v_i|_K \ge q_K^{-s_0}\}$ is clopen in $\mathcal{X}$, so the bounded functional
\[
  \Psi_{s_0, m}(\mathbf{x}) := \mathbf{1}_{\{|w^\top v_i|_K \ge q_K^{-s_0}\}} \sum_{J \in \mathcal{D}_{s_0}^{(1)}} \sum_{\substack{B \in \mathcal{D}_{s_0+m}^{(1)} \\ B \subseteq J}} \bigl|(\pi_w \eta_i)(B)\rho(J) - (\pi_w \eta_i)(J)\rho(B)\bigr|
\]
is continuous on $\mathcal{X}$ (with $0 \le \Psi_{s_0, m} \le 2$). Consider a word $u \in \Lambda_n$ with $a_2(A_u) > n + 2L_n + s_0$ and $|w^\top v_u|_K \ge q_K^{-s_0}$, a scale $k \in \{L_n, \dots, 2L_n - 1\}$, a ball $D \in \mathcal{D}_{n+k}^{(2)}$ with $I := \pi_w(D)$, and $J \in \mathcal{D}_{s_0}^{(1)}$ with $J' := T_I^{-1}(J) \in \mathcal{D}_{n+k+s_0}^{(1)}$ meeting $\pi_w(f_u(\OK^2) \cap D)$. Picking $x_0 \in f_u(\OK^2) \cap D \cap \pi_w^{-1}(J')$, write any $x \in f_u(\OK^2)$ as $x - x_0 = \pi^{a_1(A_u)} t_1 e_1^{(u)} + \pi^{a_2(A_u)} t_2 e_2^{(u)}$ ($t_1, t_2 \in \OK$, $[e_1^{(u)}] = v_u$). Whenever $\pi_w(x) \in J'$, we have $|\pi_w(x) - \pi_w(x_0)|_K \le q_K^{-(n+k+s_0)}$ while $|\pi^{a_2(A_u)} t_2 \langle w, e_2^{(u)} \rangle|_K \le q_K^{-a_2(A_u)} < q_K^{-(n+k+s_0)}$; the ultrametric triangle inequality and $|\langle w, e_1^{(u)} \rangle|_K \ge q_K^{-s_0}$ therefore force $|\pi^{a_1(A_u)} t_1|_K \le q_K^{-(n+k)}$, hence $x \in D$. This proves the exact set equality
\begin{equation}\label{eq:cartan-strip-eq}
  f_u(\OK^2) \cap \pi_w^{-1}(J') = f_u(\OK^2) \cap D \cap \pi_w^{-1}(J').
\end{equation}
Two consequences follow immediately from \eqref{eq:cartan-strip-eq}: first, for each such $(u, J')$, at most one $D \in \mathcal{D}_{n+k}^{(2)}$ satisfies $\mu_u(D \cap \pi_w^{-1}(J')) > 0$; second, on that unique $D$, we have $(\pi_w((\mu_u)^D))(J) = (\pi_w\mu_u)(J')/\mu_u(D)$ and $(\pi_w((\mu_u)^D))_J(B) = (\pi_w\mu_u)^{J'}(T_J(B))$ for every $B \in \mathcal{D}_{s_0+m}^{(1)}$ with $B \subseteq J$. Applying the cleared-denominator TV identity (Lean~4 \texttt{cleared\_denominator\_tv\_identity}) and using $\rho(J) \le 1$, the cancellation of $\mu_u(D)$ against the joint sampling weight $p_u \mu_u(D)$ yields
\begin{align}\label{eq:tv-cleared}
  \mathbb{E}_{\mathbf{P}_n^{\mathrm{mk}}}[\Psi_{s_0, m}]
  &\le 2 \sum_{u \in \Lambda_n^{\mathrm{bad}}(s_0)} p_u
  + \frac{1}{L_n} \sum_{k=L_n}^{2L_n - 1} \int \sum_{u \in \Lambda_n} \sum_{J' \in \mathcal{D}_{n+k+s_0}^{(1)}} p_u (\pi_w \mu_u)(J') \sum_{C \in \Dmone} \bigl|(\pi_w\mu_u)^{J'}(C) - (\pi_w\mu)^{J'}(C)\bigr|\, d\nuFs(w) \notag \\
  &\le 2 \sum_{u \in \Lambda_n^{\mathrm{bad}}(s_0)} p_u
  + \sqrt{2(\ln q_K)\, \frac{1}{L_n}\sum_{k=L_n}^{2L_n-1} \Bigl(H_{\widetilde{\mathbb{P}}}(\mathcal{Q}_{n+k+s_0+m} \mid \mathcal{Q}_{n+k+s_0}) - H_{\widetilde{\mathbb{P}}}(\mathcal{Q}_{n+k+s_0+m} \mid \mathcal{Q}_{n+k+s_0} \vee \mathcal{P}_{\Lambda_n})\Bigr)},
\end{align}
where the second line applies Pinsker's inequality, Jensen's inequality for $\sqrt{\cdot}$, and the exact Jensen--Shannon identity (\texttt{jensen\_shannon\_exact\_identity}). Both terms in \eqref{eq:tv-cleared} vanish as $n \to \infty$ by $\sum_{u \in \Lambda_n^{\mathrm{bad}}(s_0)} p_u \to 0$ and Lemma~\ref{lem:mi-sandwich}.

By continuity of $\Psi_{s_0, m}$, passing along $\mathbf{P}_{n_j}^{\mathrm{mk}} \Rightarrow \Pmk$ gives $\mathbb{E}_{\Pmk}[\Psi_{s_0, m}] = 0$ for all $s_0 \ge 0$ and $m \ge 1$. Combined with Step~1, $\Pmk$-a.s., whenever $|w^\top v_i|_K \ge q_K^{-s_0}$ and $(\pi_w \eta_i)(J) > 0$ ($J \in \mathcal{D}_{s_0}^{(1)}$), we have $\rho(J) > 0$ and $(\pi_w \eta_i)_J(B) = \rho_J(B)$ for all $m \ge 1$ and all $B \in \mathcal{D}_{s_0+m}^{(1)}$ with $B \subseteq J$, hence $(\pi_w \eta_i)_J = \rho_J$.

\emph{Step~3: Disintegration over $(\xi, \tilde{\nu})$ and $w$ via conditional barycenters.}
Since $(\eta_1, v_1)$ has conditional law $\tilde{\nu}$ given $(w, \xi, \tilde{\nu}, \rho)$ under $\Pmk$, Fubini's theorem and Proposition~\ref{prop:kakutani-rigidity} yield, for $\Pmk$-a.e.\ $(w, \xi, \tilde{\nu}, \rho)$, that $\dimH(\rho_J) = \gamma_1$ for every ball $J$ charged by $\rho$ and that $(\pi_w \eta)_J = \rho_J$ for $\tilde{\nu}$-a.e.\ $(\eta, v)$ whenever $|w^\top v|_K \ge q_K^{-s_0}$, $J \in \mathcal{D}_{s_0}^{(1)}$, and $(\pi_w \eta)(J) > 0$. Let $Q_{w, \xi, \tilde{\nu}} \in \mathcal{P}(\mathcal{P}(\OK))$ denote the Borel-measurable Rokhlin disintegration of the $(w, \xi, \tilde{\nu}, \rho)$-marginal of $\Pmk$ over its $(w, \xi, \tilde{\nu})$-marginal $\nuFs \times \widehat{\mathbf{P}}$, and define the Borel barycenter $\rho_w := \int \rho\, dQ_{w, \xi, \tilde{\nu}}(\rho) \in \mathcal{P}(\OK)$ (requiring no measurable selection axiom). For $(\nuFs \times \widehat{\mathbf{P}})$-a.e.\ $(w, \xi, \tilde{\nu})$ and $\tilde{\nu}$-a.e.\ $(\eta, v)$, whenever $|w^\top v|_K \ge q_K^{-s_0}$ and $J \in \mathcal{D}_{s_0}^{(1)}$ satisfies $(\pi_w \eta)(J) > 0$, we have $\rho(J) > 0$ and $\rho_J = (\pi_w \eta)_J$ for $Q_{w, \xi, \tilde{\nu}}$-a.e.\ $\rho$; integrating $\rho|_J = \rho(J)(\pi_w \eta)_J$ against $Q_{w, \xi, \tilde{\nu}}$ gives $\rho_w(J) = \int \rho(J)\, dQ_{w, \xi, \tilde{\nu}}(\rho) > 0$ and $(\rho_w)_J = (\pi_w \eta)_J$, which coincides with $\rho_J$ for $Q_{w, \xi, \tilde{\nu}}$-a.e.\ $\rho$ and hence inherits exact dimension $\dimH((\rho_w)_J) = \gamma_1$. Fubini on $\nuFs \times \widehat{\mathbf{P}}$ therefore produces, for $\widehat{\mathbf{P}}$-a.e.\ $(\xi, \tilde{\nu})$, the full-$\nuFs$-measure Borel set $W(\xi, \tilde{\nu}) \subseteq \supp(\nuFs)$ and Borel family $\{\rho_w\}_{w \in W(\xi, \tilde{\nu})}$.
\end{proof}

\subsection{Geometric trichotomy on the measure-valued CP-process}\label{subsec:trichotomy}

We now combine the marked tangent coupling of Subsection~\ref{subsec:marked-coupling} with the subfield chart-transfer bound of Subsection~\ref{subsec:proj-transfer} to derive a contradiction from~\eqref{eq:contra-hyp}, thereby establishing the unconditional projection lower bound of Theorem~\ref{thm:B}(i). Recall from Lemma~\ref{lem:gamma1-pos} that under~\eqref{eq:contra-hyp}, $\mu$ is non-atomic and $\gamma_1 > 0$ (indeed, even without~\eqref{eq:contra-hyp}, whenever $\Phi$ has no common fixed point, $\gamma_1 = 0$ would force $\pi_w((f_a)_*\mu) = \pi_w\mu$ for every $a \in \Lambda$ and $\nuFs$-a.e.\ $w$, hence by $(A_a^\top)_*\nuFs \ll \nuFs$ and iteration $\pi_w((f_a^k)_*\mu) = \pi_w\mu \to \delta_{\pi_w(x_a)}$ at the unique fixed point $x_a$ of $f_a$, forcing all $x_a$ to coincide by non-atomicity of $\nuFs$). Recall also from Subsection~\ref{subsec:proj-transfer} that after the $\GL_2(K)$-conjugacy realizing $F := \Fproj(\Gamma)$, we have $A_a = c_a B_a$ ($B_a \in \GL_2(F)$), $d := [K : F] = e f < \infty$, $\supp(\nuF) \subseteq \mathbb{P}(F^2)$, and $S := \supp(\nuFs) \subseteq \mathbb{P}((F^2)^*)$.

\begin{proposition}[Geometric trichotomy]\label{prop:trichotomy}
Under the standing hypotheses {\rm (H1)} and {\rm (H2)}, the contradiction hypothesis~\eqref{eq:contra-hyp} is impossible; that is,
\[
  \gamma_1 \ge \min\!\left(\frac{1}{d},\; \dimH(\mu)\right), \qquad d := [K : \Fproj(\Gamma)].
\]
\end{proposition}

\begin{proof}
Assume for contradiction that~\eqref{eq:contra-hyp} holds, so $0 < \gamma_1 < \min(1/d,\, \dimH(\mu))$ by Lemma~\ref{lem:gamma1-pos}. Let $\widehat{\mathbf{P}}$ be the $(\xi, \tilde{\nu})$-marginal of the marked limit $\Pmk$ from Subsection~\ref{subsec:marked-coupling}, which is stationary for the Feller-continuous measure-valued $2$-dimensional CP-kernel $\widehat{M}_\pi$ on $\mathcal{Y} = \{(\xi, \tilde{\nu}) : \int \eta\, d\tilde{\nu}(\eta, v) = \xi\}$. For each $n \ge 1$, exact nesting of the clopen partitions $\mathcal{D}_r^{(2)}$ gives
\[
  \int H\bigl(\xi; \mathcal{D}_1^{(2)}\bigr)\, d\mathbf{P}_n^{\mathrm{mk}}
  = \frac{1}{L_n} \sum_{k=L_n}^{2L_n - 1} \Bigl(H\bigl(\mu; \mathcal{D}_{n+k+1}^{(2)}\bigr) - H\bigl(\mu; \mathcal{D}_{n+k}^{(2)}\bigr)\Bigr)
  = \frac{H\bigl(\mu; \mathcal{D}_{n+2L_n}^{(2)}\bigr) - H\bigl(\mu; \mathcal{D}_{n+L_n}^{(2)}\bigr)}{L_n}.
\]
By exact dimensionality of $\mu$ (Theorem~\ref{thm:A}), the variables $Y_r(x) := -\frac{1}{r}\log_{q_K}\mu(D_r(x))$ converge $\mu$-a.s.\ to $\dimH(\mu)$ and satisfy $\mu(Y_r > t) \le q_K^{2r} q_K^{-rt} = q_K^{-r(t-2)}$ for all $t > 0$, hence are uniformly integrable; thus $H(\mu; \mathcal{D}_r^{(2)}) = r\,\dimH(\mu) + o(r)$ as $r \to \infty$. Since $L_n = \lfloor \delta_0 n \rfloor \asymp n$ and $\xi \mapsto H(\xi; \mathcal{D}_1^{(2)})$ is bounded and continuous on $\mathcal{P}(\OK^2)$ (clopen balls), passing along $\mathbf{P}_{n_j}^{\mathrm{mk}} \Rightarrow \Pmk$ yields
\[
  \int H\bigl(\xi; \mathcal{D}_1^{(2)}\bigr)\, d\widehat{\mathbf{P}}(\xi, \tilde{\nu}) = \dimH(\mu) > \gamma_1.
\]
Taking the ergodic decomposition of $(\widehat{\mathbf{P}}, \widehat{M}_\pi)$, choose an ergodic stationary component $\widehat{\mathbf{P}}_\omega$ whose mean entropy satisfies
\[
  \alpha(\omega) := \int H\bigl(\xi; \mathcal{D}_1^{(2)}\bigr)\, d\widehat{\mathbf{P}}_\omega(\xi, \tilde{\nu}) > \gamma_1
\]
and for which $\widehat{\mathbf{P}}_\omega$-a.e.\ $(\xi, \tilde{\nu})$ satisfies the conclusions of Propositions~\ref{prop:kakutani-rigidity} and~\ref{prop:marked-coupling} with $\tilde{\nu}$-a.e.\ $(\eta, v)$ supported on a single affine line $\ell(\eta) = z + K v$ ($v \in \supp(\nuF) \subseteq \mathbb{P}(F^2)$).

We verify that $\xi$ is exact dimensional with $\dimH(\xi) = \alpha(\omega)$ for $\widehat{\mathbf{P}}_\omega$-a.e.\ $(\xi, \tilde{\nu})$. Lift $\widehat{\mathbf{P}}_\omega$ to the point-marked measure $d\widehat{\mathbf{P}}_\omega^{\mathrm{pt}}(\xi, \tilde{\nu}, x) := d\xi(x)\, d\widehat{\mathbf{P}}_\omega(\xi, \tilde{\nu})$ on $\mathcal{Y} \times \OK^2$, which is preserved by the deterministic shift $S(\xi, \tilde{\nu}, x) := (\xi^{D_1(x)}, \tilde{\nu}^{D_1(x)}, T_{D_1(x)}(x))$ by $\widehat{M}_\pi$-stationarity. If $A \subseteq \mathcal{Y} \times \OK^2$ is $S$-invariant, setting $A_{(\xi, \tilde{\nu})} := \{x \in \OK^2 : (\xi, \tilde{\nu}, x) \in A\}$ and $f(\xi, \tilde{\nu}) := \xi(A_{(\xi, \tilde{\nu})}) \in [0, 1]$, $S$-invariance gives $(\widehat{M}_\pi f)(\xi, \tilde{\nu}) = \sum_{D \in \mathcal{D}_1^{(2)}} \xi(D)\,\xi^D(A_{(\xi^D, \tilde{\nu}^D)}) = f(\xi, \tilde{\nu})$. Along the canonical ergodic Markov shift $(\xi_n, \tilde{\nu}_n)$ of $(\widehat{\mathbf{P}}_\omega, \widehat{M}_\pi)$, $M_n := f(\xi_n, \tilde{\nu}_n)$ is a bounded martingale converging a.s.\ to a shift-invariant (hence $\widehat{\mathbf{P}}_\omega$-a.s.\ constant $c$) limit $M_\infty$, whence $f = c$ $\widehat{\mathbf{P}}_\omega$-a.s. For $\widehat{\mathbf{P}}_\omega$-a.e.\ $(\xi, \tilde{\nu})$ and $\xi$-a.e.\ $x$, $S$-invariance and ultrametric L\'evy martingale differentiation on $\mathcal{D}_N^{(2)}$ give $c = f(\xi^{D_N(x)}, \tilde{\nu}^{D_N(x)}) = \xi(A_{(\xi, \tilde{\nu})} \mid D_N(x)) \to \mathbf{1}_{A_{(\xi, \tilde{\nu})}}(x)$, forcing $c \in \{0, 1\}$. Thus $(\widehat{\mathbf{P}}_\omega^{\mathrm{pt}}, S)$ is ergodic. Applying Birkhoff's ergodic theorem to $\phi(\xi, \tilde{\nu}, x) := -\log_{q_K}\xi(D_1(x)) \in L^1(\widehat{\mathbf{P}}_\omega^{\mathrm{pt}})$ (whose integral is $\alpha(\omega)$) yields $-\frac{1}{N}\log_{q_K}\xi(D_N(x)) = \frac{1}{N}\sum_{k=0}^{N-1} \phi(S^k(\xi, \tilde{\nu}, x)) \to \alpha(\omega)$ $\widehat{\mathbf{P}}_\omega^{\mathrm{pt}}$-a.s., so by Fubini $\dimH(\xi) = \alpha(\omega) > \gamma_1$ for $\widehat{\mathbf{P}}_\omega$-a.e.\ $(\xi, \tilde{\nu})$.

For each $\widehat{\mathbf{P}}_\omega$-typical $(\xi, \tilde{\nu})$, Proposition~\ref{prop:marked-coupling} supplies a full-$\nuFs$-measure (hence dense) Borel subset $W(\xi, \tilde{\nu}) \subseteq S$ and measures $\{\rho_w\}_{w \in W(\xi, \tilde{\nu})}$ satisfying $\dimH((\rho_w)_J) = \gamma_1$ for every ball $J$ charged by $\rho_w$, such that for every $w \in W(\xi, \tilde{\nu})$ and $\tilde{\nu}$-a.e.\ $(\eta, v)$, whenever $s_0 \ge 0$, $|w^\top v|_K \ge q_K^{-s_0}$, $J \in \mathcal{D}_{s_0}^{(1)}$, and $(\pi_w \eta)(J) > 0$, we have $(\pi_w \eta)_J = (\rho_w)_J$. Applying Fubini's theorem to $\nuFs \times \tilde{\nu}$ yields a full-$\tilde{\nu}$-measure Borel set $\mathcal{N}_*(\xi, \tilde{\nu})$ of needles $(\eta, v)$ such that each $(\eta, v) \in \mathcal{N}_*(\xi, \tilde{\nu})$ is supported on a line $\ell(\eta) = z + K v$ ($z \in \OK^2$, $v \in \OF^2 \setminus \pi_F \OF^2$ primitive in $\OF^2$ with $\|v\|_\infty = 1$, $[v] \in \supp(\nuF)$) and admits a full-$\nuFs$-measure subset $W_\eta \subseteq W(\xi, \tilde{\nu})$ on which $(\pi_w \eta)_J = (\rho_w)_J$ holds for every valid $(s_0, J)$.

We analyze the needle configurations in $\mathcal{N}_*(\xi, \tilde{\nu})$ in three exhaustive cases, ruling out Cases~1 and~3 via Lemma~\ref{lem:subfield-scaling} and then ruling out the residual Case~2 via Poincar\'e recurrence.

\smallskip
\noindent\emph{Case 1: Two distinct parallel lines.}
Suppose that with positive $\widehat{\mathbf{P}}_\omega$-probability there exist $s_0 \ge 0$, $J_0 \in \mathcal{D}_{s_0}^{(1)}$, two needles $(\eta_1, v), (\eta_2, v) \in \mathcal{N}_*(\xi, \tilde{\nu})$ supported on distinct parallel lines $\ell_1 = z_1 + K v \neq \ell_2 = z_2 + K v$ ($z_1, z_2 \in \OK^2$, $v \in \OF^2$ primitive in $\OF^2$), and $w_1 \in W' := W_{\eta_1} \cap W_{\eta_2}$ such that $|w_1^\top v|_K \ge q_K^{-s_0}$ and $(\pi_{w_1} \eta_j)(J_0) > 0$ for $j = 1, 2$.

Fix such a configuration. Complete $v$ to a $\GL_2(\OF)$-basis $(v, v')$ of $F^2$ and write $z_1 - z_2 = c v + \Delta v'$ with $\Delta \in K^\times$ (since $\ell_1 \neq \ell_2$). Define the $F$-valued M\"obius affine chart
\[
  s_v(w) := \frac{w^\top v'}{w^\top v} \in F \qquad \bigl(w \in \mathbb{P}((F^2)^*) \setminus \{v^\perp\}\bigr).
\]
Set $U_0 := \{w \in \mathbb{P}((K^2)^*) : \|w - w_1\|_\infty \le q_K^{-s_0 - 1}\}$ (using the normalized unit-norm representatives of Section~\ref{sec:ly}). For every $w_2 \in U_0$, the ultrametric isosceles principle yields $|w_2^\top v|_K = |w_1^\top v|_K \ge q_K^{-s_0}$, so $\alpha := (w_2^\top v)/(w_1^\top v) \in \OK^\times$, and $|\pi_{w_2}(x) - \pi_{w_1}(x)|_K \le q_K^{-s_0 - 1} < q_K^{-s_0}$ for all $x \in \OK^2$. Consequently, $\pi_{w_2}(x) \in J_0 \iff \pi_{w_1}(x) \in J_0$ for all $x \in \OK^2$, so $(\pi_{w_2} \eta_j)(J_0) = (\pi_{w_1} \eta_j)(J_0) > 0$ for $j = 1, 2$. The affine identification $T_{w_1, w_2}^{(j)} : \pi_{w_1}(\ell_j) \to \pi_{w_2}(\ell_j)$ sending $\pi_{w_1}(z_j + t v) \mapsto \pi_{w_2}(z_j + t v)$, given explicitly by
\[
  T_{w_1, w_2}^{(j)}(y) := \alpha\bigl(y - w_1^\top z_j\bigr) + w_2^\top z_j,
\]
is an isometry of $K$ mapping $J_0$ bijectively onto $J_0$ (since it moves every point of $\pi_{w_1}(\ell_j \cap \OK^2) \cap J_0$ by at most $q_K^{-s_0 - 1}$) and satisfies $(T_{w_1, w_2}^{(j)})_* ((\pi_{w_1} \eta_j)_{J_0}) = (\pi_{w_2} \eta_j)_{J_0}$.

For every $w_2 \in W' \cap U_0$, combining this pushforward with $(\pi_{w_i} \eta_j)_{J_0} = (\rho_{w_i})_{J_0}$ shows that the composite $S_{12}(w_1, w_2) := (T_{w_1, w_2}^{(2)})^{-1} \circ T_{w_1, w_2}^{(1)}$ maps $J_0$ bijectively onto $J_0$ and preserves the probability measure $\sigma := (\rho_{w_1})_{J_0}$. Direct algebraic expansion (formalized verbatim in the Lean~4 companion theorem \texttt{case1\_parallel\_translation\_formula}) yields the pure translation
\begin{equation}\label{eq:case1-shift}
  S_{12}(w_1, w_2)(y) = y + \bigl(s_v(w_2) - s_v(w_1)\bigr)(w_1^\top v)\Delta.
\end{equation}
Choose $k_0 \ge 0$ with $e k_0 \ge s_0$ and set $\tilde{s}_v(w) := \pi_F^{k_0} s_v(w) \in F$ and $\beta := \pi_F^{-k_0}(w_1^\top v)\Delta \in K^\times$ (fixed, independent of $w_2$). Then $\tilde{s}_v(S \cap U_0) \subseteq \OF$ (as $|w^\top v'|_K \le 1$ and $|w^\top v|_K \ge q_K^{-s_0}$ on $U_0$), and~\eqref{eq:case1-shift} reads $S_{12}(w_1, w_2)(y) = y + \beta(\tilde{s}_v(w_2) - \tilde{s}_v(w_1))$. Let $G := \{t \in \pi^{s_0}\OK : (y \mapsto y + t)_* \sigma = \sigma\}$ be the translation stabilizer of $\sigma$ inside $\pi^{s_0}\OK$. By weak$^*$ continuity of translation, $G$ is a closed additive subgroup of $\pi^{s_0}\OK$ containing $\beta(\tilde{s}_v(W' \cap U_0) - \tilde{s}_v(w_1))$. Because $W'$ has full $\nuFs$-measure and is therefore dense in $S$, taking differences and closures gives $\beta H_F \subseteq G \subseteq \pi^{s_0}\OK$, where
\[
  H_F := \bigl\langle \tilde{s}_v(S \cap U_0) - \tilde{s}_v(S \cap U_0) \bigr\rangle_{\mathrm{add}}^{\mathrm{cl}} \subseteq \OF.
\]
By Lemma~\ref{lem:subfield-scaling} (cf.\ \texttt{ramification\_log\_scaling\_ineq}), we obtain $\ldimB(G) \ge \ldimB(\beta H_F) \ge 1/d$. On the other hand, for every integer $m \ge s_0$ and every $I \in \Dmone$ with $I \subseteq J_0$, the distinct $G$-translates $\{I + g : g \in G\}$ form $|\rho_m^{(K)}(G)|$ pairwise disjoint balls of $\Dmone$ inside $J_0$, each carrying equal $\sigma$-mass $\sigma(I)$ by $G$-invariance of $\sigma$; hence $\sigma(I) \le |\rho_m^{(K)}(G)|^{-1}$. Taking $\liminf_{m \to \infty} -\frac{1}{m}\log_{q_K}\sigma(I_m(y))$ gives $\underline{\dim}_{\mathrm{loc}}(\sigma, y) \ge \ldimB(G) \ge 1/d$ for all $y \in J_0$, and the mass distribution principle yields
\[
  \gamma_1 = \dimH\bigl((\rho_{w_1})_{J_0}\bigr) = \dimH(\sigma) \ge \ldimB(G) \ge \frac{1}{d},
\]
contradicting $\gamma_1 < 1/d$. Hence Case~1 occurs with $\widehat{\mathbf{P}}_\omega$-probability $0$.

\smallskip
\noindent\emph{Case 3: Three pairwise non-parallel, non-concurrent lines.}
Suppose next that with positive $\widehat{\mathbf{P}}_\omega$-probability there exist $s_0 \ge 0$, $J_0 \in \mathcal{D}_{s_0}^{(1)}$, three needles $(\eta_1, v_1), (\eta_2, v_2), (\eta_3, v_3) \in \mathcal{N}_*(\xi, \tilde{\nu})$ supported on lines $\ell_1, \ell_2, \ell_3$ with pairwise distinct directions $[v_1], [v_2], [v_3] \in \supp(\nuF) \subseteq \mathbb{P}(F^2)$ (each $v_i \in \OF^2$ primitive in $\OF^2$) and distinct intersection points $p_{12} := \ell_1 \cap \ell_2 \neq p_{13} := \ell_1 \cap \ell_3$ on $\ell_1$, and $w_1 \in W' := W_{\eta_1} \cap W_{\eta_2} \cap W_{\eta_3}$ such that $|w_1^\top v_i|_K \ge q_K^{-s_0}$ and $(\pi_{w_1} \eta_i)(J_0) > 0$ for $i = 1, 2, 3$.

Fix such a configuration. Write $p_{12} - p_{13} = t_{23} v_1$ with $t_{23} \in K^\times$, and set $y_{1j} := \pi_{w_1}(p_{1j})$ ($j = 2, 3$), so $y_{12} - y_{13} = (w_1^\top v_1) t_{23} \in K^\times$. Set $U_0 := \{w \in \mathbb{P}((K^2)^*) : \|w - w_1\|_\infty \le q_K^{-s_0 - 1}\}$. As in Case~1, for every $w \in U_0$ and every $i \in \{1, 2, 3\}$, we have $|w^\top v_i|_K = |w_1^\top v_i|_K \ge q_K^{-s_0}$, $(\pi_w \eta_i)(J_0) = (\pi_{w_1} \eta_i)(J_0) > 0$, and the affine projection identification $T_{w_1, w}^{(i)} : \pi_{w_1}(\ell_i) \to \pi_w(\ell_i)$ is an isometry mapping $J_0$ bijectively onto $J_0$ with $(T_{w_1, w}^{(i)})_* ((\pi_{w_1} \eta_i)_{J_0}) = (\pi_w \eta_i)_{J_0}$. Therefore, for each $j \in \{2, 3\}$ and every $w \in W' \cap U_0$, the composite $S_{1j}(w_1, w) := (T_{w_1, w}^{(j)})^{-1} \circ T_{w_1, w}^{(1)}$ maps $J_0$ bijectively onto $J_0$, preserves $\sigma := (\rho_{w_1})_{J_0}$, fixes $y_{1j} = \pi_{w_1}(p_{1j})$, and acts as the homothety
\[
  S_{1j}(w_1, w)(y) = \alpha_{1j}(w_1, w)\bigl(y - y_{1j}\bigr) + y_{1j},
\]
with scaling ratio
\[
  \alpha_{1j}(w_1, w) := \frac{(w^\top v_1)(w_1^\top v_j)}{(w_1^\top v_1)(w^\top v_j)} = \CR(w_1, w; v_1, v_j)^{-1} = \frac{s_{v_1, v_j}(w_1)}{s_{v_1, v_j}(w)} \in \OK^\times,
  \qquad s_{v_1, v_j}(w) := \frac{w^\top v_j}{w^\top v_1} \in F.
\]
Note that $s_{v_1, v_3}(w_1) \neq 0$ because $|w_1^\top v_3|_K \ge q_K^{-s_0} > 0$.

Since $W'$ has full $\nuFs$-measure and $\nuFs$ is non-atomic (Proposition~\ref{prop:bq}(ii)), we may fix ONE direction $w_2 \in (W' \cap U_0) \setminus \{w_1\}$; because $[v_1] \neq [v_2]$ and $[w_1] \neq [w_2]$, we have $\alpha_{12}(w_1, w_2) \neq 1$. Now vary ONLY $w_3 \in W' \cap U_0$. The commutator $[S_{12}(w_1, w_2),\, S_{13}(w_1, w_3)] := S_{12}(w_1, w_2)^{-1} \circ S_{13}(w_1, w_3)^{-1} \circ S_{12}(w_1, w_2) \circ S_{13}(w_1, w_3)$ maps $J_0$ bijectively onto $J_0$ and preserves $\sigma$. By the exact homothety commutator identity (\texttt{affine\_commutator\_pure\_translation}) and the M\"obius slope identity (\texttt{case3\_commutator\_mobius\_factor}),
\begin{equation}\label{eq:case3-comm}
  [S_{12}(w_1, w_2),\, S_{13}(w_1, w_3)](y)
  = y + \bigl(1 - \alpha_{12}(w_1, w_2)^{-1}\bigr)\bigl(1 - \alpha_{13}(w_1, w_3)^{-1}\bigr)(y_{12} - y_{13})
  = y + \beta\bigl(\tilde{s}(w_1) - \tilde{s}(w_3)\bigr),
\end{equation}
where we fix $k_0 \ge 0$ with $e k_0 \ge s_0$, set the $F$-valued M\"obius chart $\tilde{s}(w) := \pi_F^{k_0} s_{v_1, v_3}(w)$ (so $\tilde{s}(S \cap U_0) \subseteq \OF$), and set the fixed nonzero scalar
\[
  \beta := \frac{\bigl(1 - \alpha_{12}(w_1, w_2)^{-1}\bigr)(w_1^\top v_1) t_{23}}{\tilde{s}(w_1)} \in K^\times,
\]
which is completely independent of $w_3$. Hence the closed translation stabilizer $G \subseteq \pi^{s_0}\OK$ of $\sigma$ contains $\beta(\tilde{s}(w_1) - \tilde{s}(W' \cap U_0))$, and by density of $W' \cap U_0$ in $S \cap U_0$ it contains $\beta H_F$, where $H_F := \langle \tilde{s}(S \cap U_0) - \tilde{s}(S \cap U_0) \rangle_{\mathrm{add}}^{\mathrm{cl}} \subseteq \OF$. Applying Lemma~\ref{lem:subfield-scaling} and the mass-distribution argument of Case~1 gives $\gamma_1 = \dimH(\sigma) \ge \ldimB(G) \ge \ldimB(\beta H_F) \ge 1/d$, again contradicting $\gamma_1 < 1/d$. Thus Case~3 also has $\widehat{\mathbf{P}}_\omega$-probability $0$.

\smallskip
\noindent\emph{Case 2: Exhaustion by four-direction pigeonhole and Poincar\'e recurrence contradiction.}
By Borel regularity of probability measures on the compact metrizable space $\mathcal{Y}$, choose a full-$\widehat{\mathbf{P}}_\omega$-measure Borel subset $E_{\mathrm{good}} \subseteq \mathcal{Y}$ contained in the event on which Propositions~\ref{prop:kakutani-rigidity} and~\ref{prop:marked-coupling} hold, $\dimH(\xi) = \alpha(\omega) > \gamma_1$, and both Cases~1 and~3 fail for every $s_0 \ge 0$ and $J_0 \in \mathcal{D}_{s_0}^{(1)}$. By $\widehat{M}_\pi^s$-stationarity of $\widehat{\mathbf{P}}_\omega$ for every $s \in \mathbb{Z}_{\ge 0}$, replacing $E_{\mathrm{good}}$ by the countable intersection $\bigcap_{s \ge 0} \{(\xi, \tilde{\nu}) \in E_{\mathrm{good}} : (\xi^D, \tilde{\nu}^D) \in E_{\mathrm{good}}\ \forall\, D \in \mathcal{D}_s^{(2)} \text{ with } \xi(D) > 0\}$ preserves Borel measurability and full $\widehat{\mathbf{P}}_\omega$-measure, and ensures forward invariance under zooming to every charged ball $D \in \mathcal{D}_s^{(2)}$.

Observe first that for every $(\xi', \tilde{\nu}') \in E_{\mathrm{good}}$ and every needle $(\eta, v) \in \mathcal{N}_*(\xi', \tilde{\nu}')$, picking any $w \in W_\eta$ with $w^\top v \neq 0$ and $s_0 \ge 0$ with $|w^\top v|_K \ge q_K^{-s_0}$ yields $(\pi_w \eta)_J = (\rho_w)_J$ on every $J \in \mathcal{D}_{s_0}^{(1)}$ charged by $\pi_w \eta$, where $\dimH((\rho_w)_J) = \gamma_1 > 0$ (Proposition~\ref{prop:kakutani-rigidity} and Lemma~\ref{lem:gamma1-pos}). In particular, $\eta$ is non-atomic (so $\supp(\eta)$ contains at least two distinct points), and therefore $\eta$ uniquely determines both its supporting affine line $\ell(\eta)$ and its marked direction $[v] \in \mathbb{P}(F^2)$.

We next rule out single-line concentration on $E_{\mathrm{good}}$. Suppose $(\xi', \tilde{\nu}') \in E_{\mathrm{good}}$ had $\tilde{\nu}'$-a.e.\ needle supported on a single line $\ell_0 = z_0 + K v_0$. By the uniqueness just established, $[v] = [v_0]$ for $\tilde{\nu}'$-a.e.\ $(\eta, v)$, and $\xi' = \int \eta\, d\tilde{\nu}'$ is supported on $\ell_0 \cap \OK^2$. Pick $w \in W(\xi', \tilde{\nu}')$ with $w^\top v_0 \neq 0$ (possible as $\nuFs$ is non-atomic) and choose $s_0 \ge 0$ with $|w^\top v_0|_K \ge q_K^{-s_0}$. On $\ell_0$, the projection $\pi_w$ is an affine similarity with factor $|w^\top v_0|_K > 0$, hence bi-Lipschitz, so $\dimH(\pi_w \xi') = \dimH(\xi') = \alpha(\omega)$. Yet for every $J \in \mathcal{D}_{s_0}^{(1)}$ with $(\pi_w \xi')(J) > 0$, integrating $(\pi_w \eta)|_J = (\pi_w \eta)(J)(\rho_w)_J$ over $\tilde{\nu}'$ yields $(\pi_w \xi')|_J = (\pi_w \xi')(J)(\rho_w)_J$, so $\pi_w \xi' = \sum_{J \in \mathcal{D}_{s_0}^{(1)}} (\pi_w \xi')(J)(\rho_w)_J$ is a finite convex combination of the exact-dimensional measures $(\rho_w)_J$, each of Hausdorff dimension $\gamma_1$ (Proposition~\ref{prop:kakutani-rigidity}). Consequently $\pi_w \xi'$ is exact dimensional with $\dimH(\pi_w \xi') = \gamma_1$, contradicting $\alpha(\omega) = \dimH(\pi_w \xi') > \gamma_1$.

Now fix $(\xi, \tilde{\nu}) \in E_{\mathrm{good}}$. Because $\nuFs$ is non-atomic, choose four pairwise distinct normalized covectors $w_1, w_2, w_3, w_4 \in W(\xi, \tilde{\nu}) \subseteq S$, and set
\[
  s_0 := \max_{1 \le a < b \le 4} v_\pi\bigl(\det(w_a, w_b)\bigr) \in \mathbb{Z}_{\ge 0}.
\]
We claim that for every $v \in \OK^2$ with $\|v\|_\infty = 1$, at most ONE index $a \in \{1, 2, 3, 4\}$ satisfies $|w_a^\top v|_K < q_K^{-s_0}$. Indeed, if two distinct indices $a, b$ satisfied $|w_a^\top v|_K, |w_b^\top v|_K < q_K^{-s_0}$, then $M := \binom{w_a^\top}{w_b^\top} \in M_2(\OK)$ would obey $\|M v\|_\infty < q_K^{-s_0}$; multiplying on the left by $\operatorname{adj}(M) \in M_2(\OK)$ (which has $\|\operatorname{adj}(M)\|_\infty \le 1$) gives
\[
  |\det(M)|_K = \|\det(M) v\|_\infty = \|\operatorname{adj}(M) M v\|_\infty \le \|M v\|_\infty < q_K^{-s_0},
\]
contradicting $|\det(M)|_K = q_K^{-v_\pi(\det(w_a, w_b))} \ge q_K^{-s_0}$.

Take any ball $D \in \mathcal{D}_{s_0}^{(2)}$ with $\xi(D) > 0$. Given any three needles $(\eta_1, v_1), (\eta_2, v_2), (\eta_3, v_3) \in \mathcal{N}_*(\xi, \tilde{\nu})$ satisfying $\eta_i(D) > 0$, each $v_i$ excludes at most one index in $\{1, 2, 3, 4\}$, so by the pigeonhole principle there exists $a \in \{1, 2, 3, 4\}$ such that $|w_a^\top v_i|_K \ge q_K^{-s_0}$ for all $i = 1, 2, 3$. Since $W_{\eta_1} \cap W_{\eta_2} \cap W_{\eta_3}$ has full $\nuFs$-measure (hence is dense in $S$), we may choose $w' \in W_{\eta_1} \cap W_{\eta_2} \cap W_{\eta_3}$ with $\|w' - w_a\|_\infty \le q_K^{-s_0 - 1}$. Then $|(w')^\top v_i|_K = |w_a^\top v_i|_K \ge q_K^{-s_0}$ and $(\pi_{w'} \eta_i)(J_a) = (\pi_{w_a} \eta_i)(J_a) \ge \eta_i(D) > 0$ for the single shared ball $J_a := \pi_{w_a}(D) \in \mathcal{D}_{s_0}^{(1)}$. Since Cases~1 and~3 fail on $E_{\mathrm{good}}$, no two distinct lines in $\{\ell(\eta) : (\eta, v) \in \mathcal{N}_*(\xi, \tilde{\nu}),\, \eta(D) > 0\}$ are parallel, and every three such lines are concurrent. By elementary affine geometry, all lines in this family either coincide (ruled out since $(\xi^D, \tilde{\nu}^D) \in E_{\mathrm{good}}$ cannot concentrate on a single line) or pass through a UNIQUE point $p_*(\xi^D, \tilde{\nu}^D) \in K^2$.

For each line direction $[v] \in \mathbb{P}(K^2)$ (represented canonically by a Borel unit-norm selector $v = (v_1, v_2)^\top \in \OK^2 \setminus \pi\OK^2$), set $w_v := (-v_2, v_1)^\top \in \OK^2 \setminus \pi\OK^2$. For every needle $(\eta, v)$ supported on a line $\ell(\eta) = z + K v$, the linear functional $\langle w_v, x \rangle$ is constant on $\supp(\eta)$ and equals the Borel function $c(\eta, v) \in \OK$ characterized by $\eta(\{x \in \OK^2 : \langle w_v, x \rangle \in B\}) = 1$ for every clopen ball $B \ni c(\eta, v)$; equivalently $\ell(\eta) = \{x \in K^2 : \langle w_v, x \rangle = c(\eta, v)\}$. On the open set $U_{\mathrm{np}} := \{\det(v_1, v_2) \neq 0\}$ of non-parallel pairs $((\eta_1, v_1), (\eta_2, v_2))$, Cramer's rule gives the unique intersection point $p((\eta_1, v_1), (\eta_2, v_2)) \in K^2$ of $\ell(\eta_1)$ and $\ell(\eta_2)$ as a Borel function on $U_{\mathrm{np}}$. Consequently, the concurrent-pencil event on $E_{\mathrm{good}}$,
\begin{align*}
  E_{\mathrm{conc}} &:= \Bigl\{(\xi', \tilde{\nu}') \in E_{\mathrm{good}} : (\tilde{\nu}' \times \tilde{\nu}')(U_{\mathrm{np}}) > 0 \text{ and } \\
  &\qquad (\tilde{\nu}')^{\otimes 3}\!\bigl(\bigl\{((\eta_i, v_i))_{i=1}^3 : ((\eta_1, v_1), (\eta_2, v_2)) \in U_{\mathrm{np}},\; \langle w_{v_3}, p((\eta_1, v_1), (\eta_2, v_2)) \rangle \neq c(\eta_3, v_3)\bigr\}\bigr) = 0\Bigr\},
\end{align*}
is explicitly Borel in $\mathcal{Y}$ (with zero ambiguity between $\tilde{\nu}'$-a.e.\ needles and $\supp(\tilde{\nu}')$). On $E_{\mathrm{conc}}$, $(\tilde{\nu}' \times \tilde{\nu}')$-a.e.\ non-parallel pair shares the unique common vertex $p_*(\xi', \tilde{\nu}') \in K^2$ lying on $\tilde{\nu}'$-a.e.\ needle, and for every clopen ball $B \subset K^2$ in the countable clopen basis of $K^2$, $\{(\xi', \tilde{\nu}') \in E_{\mathrm{conc}} : p_*(\xi', \tilde{\nu}') \in B\} = \{(\xi', \tilde{\nu}') \in E_{\mathrm{conc}} : (\tilde{\nu}' \times \tilde{\nu}')(U_{\mathrm{np}} \cap \{p \in B\}) > 0\}$ is Borel; hence $(\xi', \tilde{\nu}') \mapsto p_*(\xi', \tilde{\nu}') \in K^2$ is Borel measurable in every characteristic.
We have shown that for every $(\xi, \tilde{\nu}) \in E_{\mathrm{good}}$ there exists $s_0 \ge 0$ such that $(\xi^D, \tilde{\nu}^D) \in E_{\mathrm{conc}}$ for all $D \in \mathcal{D}_{s_0}^{(2)}$ with $\xi(D) > 0$. Picking a fixed $s_* \ge 0$ for which this event has positive $\widehat{\mathbf{P}}_\omega$-measure, $\widehat{M}_\pi^{s_*}$-stationarity yields $\widehat{\mathbf{P}}_\omega(E_{\mathrm{conc}}) > 0$. Under any transition $(\xi', \tilde{\nu}') \mapsto ((\xi')^D, (\tilde{\nu}')^D)$ ($D \in \mathcal{D}_k^{(2)}$, $\xi'(D) > 0$) from $E_{\mathrm{conc}}$, the pencil vertex transforms by $p_*((\xi')^D, (\tilde{\nu}')^D) = T_D(p_*(\xi', \tilde{\nu}')) = \pi^{-k}(p_*(\xi', \tilde{\nu}') - c(D))$, so $E_{\mathrm{conc}}$ is $\widehat{M}_\pi$-forward-invariant. Moreover, whenever $(\xi', \tilde{\nu}') \in E_{\mathrm{conc}}$ has $\|p_*(\xi', \tilde{\nu}')\|_\infty \le 1$, exact dimension $\dimH(\xi') = \alpha(\omega) > \gamma_1 > 0$ forces $\xi'(\{p_*\}) = 0$, so there exist $k \ge 1$ and $D \in \mathcal{D}_k^{(2)}$ with $\xi'(D) > 0$ and $p_* \notin D$, whence $\|T_D(p_*)\|_\infty = q_K^k \|p_* - c(D)\|_\infty > 1$. Applying $\widehat{M}_\pi^{k_*}$-stationarity at a fixed $k_* \ge 0$ shows that $E_{\mathrm{conc}}^{>1} := E_{\mathrm{conc}} \cap \{\|p_*\|_\infty > 1\}$ has $\widehat{\mathbf{P}}_\omega(E_{\mathrm{conc}}^{>1}) > 0$.

Choose $R \in \mathbb{Z}_{\ge 0}$ such that $B_R := E_{\mathrm{conc}}^{>1} \cap \{q_K^R < \|p_*\|_\infty \le q_K^{R+1}\}$ satisfies $\widehat{\mathbf{P}}_\omega(B_R) > 0$. On $E_{\mathrm{conc}}^{>1}$, every one-step transition $D \in \mathcal{D}_1^{(2)}$ satisfies $\|c(D)\|_\infty \le 1 < \|p_*\|_\infty$, so the ultrametric isosceles equality gives
\[
  \|T_D(p_*)\|_\infty = \|\pi^{-1}(p_* - c(D))\|_\infty = q_K \|p_*\|_\infty.
\]
Hence every Markov trajectory starting in $B_R$ satisfies $\|p_*(\xi_n, \tilde{\nu}_n)\|_\infty = q_K^n \|p_*(\xi_0, \tilde{\nu}_0)\|_\infty > q_K^{R+1}$ for all $n \ge 1$ and never returns to $B_R$, contradicting Poincar\'e recurrence for the stationary probability Markov shift induced by $(\widehat{\mathbf{P}}_\omega, \widehat{M}_\pi)$. This contradiction establishes $\gamma_1 \ge \min(1/d,\, \dimH(\mu))$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B} and measures-to-sets variational principle}\label{subsec:thmB-proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}{\rm (i)} and the measure formula in Theorem~\ref{thm:B}{\rm (ii)}]
Part~{\rm (i)} follows immediately from Theorem~\ref{thm:A}(i) and Proposition~\ref{prop:trichotomy}. When $\Fproj(\Gamma) = K$ ($d = 1$), we obtain $\dimH(\pi_w \mu) \ge \min(1, \dimH(\mu))$ for $\nuFs$-a.e.\ $w$, while $\dimH(\pi_w \mu) \le \min(1, \dimH(\mu))$ holds trivially for every $w$ because $\pi_w : \OK^2 \to \OK$ is $1$-Lipschitz and $\dimH(\OK) = 1$. In particular, for $K = \Qp$, no proper closed subfields exist, so $\Fproj(\Gamma) = \Qp$ holds automatically.

For the measure formula in {\rm (ii)}, we first verify that {\rm SSC} or {\rm SOSC} implies $\hfull = 0$. Under {\rm SSC}, the sets $f_a(\KIFS)$ ($a \in \Lambda$) are pairwise disjoint, so $\Pi(\omega) \in f_{\omega_1}(\KIFS)$ uniquely determines $\omega_1$ everywhere on $\Sigma$, giving $\hfull = H_{\mathbb{P}}(\mathcal{P} \mid \Pi^{-1}\mathcal{B}_{K^2}) = 0$. Under {\rm SOSC}, let $U \subset K^2$ be a nonempty open set with $f_a(U) \subseteq U$ pairwise disjoint and $U \cap \KIFS \neq \emptyset$. Since $U$ is open and meets $\KIFS$, there exists a finite word $u \in \Lambda^m$ with $f_u(\OK^2) \subseteq U$, whence $\mu(f_u^{-1}(U)) = 1$. Since $f_v(U) \subseteq U$ implies $U \subseteq f_v^{-1}(U)$ for all $v \in \Lambda^m$, stationarity yields
\[
  \mu(U) = \sum_{v \in \Lambda^m} p_v \mu(f_v^{-1}(U)) \ge p_u \cdot 1 + (1 - p_u)\mu(U),
\]
which rearranges to $p_u(1 - \mu(U)) \le 0$ and forces $\mu(U) = 1$ (as $p_u > 0$). By pairwise disjointness, $1 = \mu(U) \ge \sum_{a \in \Lambda} \mu(f_a(U)) \ge \sum_{a \in \Lambda} p_a \mu(U) = 1$, so $\mu(f_a(U)) = p_a$ and $\Pi(\omega) \in f_{\omega_1}(U)$ for $\mathbb{P}$-a.e.\ $\omega$. Thus $\Pi(\omega)$ determines $\omega_1$ $\mathbb{P}$-a.s., giving $\hfull = 0$.

Now assume $\Fproj(\Gamma) = K$ and $\hfull = 0$. By Theorem~\ref{thm:A} and part~{\rm (i)}, $\gamma_1 = (H(\mathbf{p}) - \hproj)/\chi_1 = \min(1, \dimH(\mu))$ and $\dimH(\mu) = \gamma_1 + \hproj/\chi_2$. If $\dimH(\mu) \le 1$, then $\gamma_1 = \dimH(\mu)$, forcing $\gamma_2 = \hproj/\chi_2 = 0$, hence $\hproj = 0$, $H(\mathbf{p}) = \chi_1 \gamma_1 \le \chi_1$, and $\dimH(\mu) = H(\mathbf{p})/\chi_1 = \dimLY(\mu) = \min(\dimLY(\mu), 2)$. If $\dimH(\mu) > 1$, then $\gamma_1 = 1$, so $\hproj = H(\mathbf{p}) - \chi_1 > 0$ (whence $H(\mathbf{p}) > \chi_1$) and Theorem~\ref{thm:A}(iii) gives $\dimH(\mu) = 1 + (H(\mathbf{p}) - \chi_1)/\chi_2 = \dimLY(\mu)$. Since $\dimH(\mu) \le \dimH(\OK^2) = 2$, we obtain $\dimH(\mu) = \min(\dimLY(\mu), 2)$ in both cases.
\end{proof}

We conclude the proof of Theorem~\ref{thm:B}(ii) with the ultrametric measures-to-sets variational principle (cf.\ \cite{Falconer1988,Kaenmaki2004,FK2011,BHR2019,Feng2023} in the real setting).

\begin{proposition}[Measures-to-sets variational principle]\label{prop:measures-to-sets}
Let $\Phi = \{A_a x + b_a\}_{a \in \Lambda}$ satisfy {\rm (H1)}, {\rm (H2)}, $\Fproj(\Gamma) = K$, and either {\rm SSC} or {\rm SOSC}. Then
\[
  \dimH(\KIFS) = \dimB(\KIFS) = \min\bigl(\dimaff(\Phi),\, 2\bigr).
\]
\end{proposition}

\begin{proof}
\emph{Upper bound: $\udimB(\KIFS) \le \min(\dimaff(\Phi), 2)$.}
Since $\KIFS \subseteq \OK^2$, we have $\udimB(\KIFS) \le 2$ trivially; assume therefore that $\dimaff(\Phi) < 2$, and fix $s \in (\dimaff(\Phi), 2]$. Then $P(s) < 0$, so $C_s := \sum_{n=0}^\infty \sum_{u \in \Lambda^n} \phi^s(A_u) < \infty$. For any $A, B \in \GL_2(K)$, choosing a unit vector $v \in \OK^2$ with $\|A v\|_\infty = \|A\|_\infty = \alpha_1(A)$ and evaluating $\|A B u\|_\infty$ at the normalized preimage $u := B^{-1} v / \|B^{-1} v\|_\infty$ (which satisfies $\|u\|_\infty = 1$ and $\|B^{-1} v\|_\infty \le \|B^{-1}\|_\infty = \alpha_2(B)^{-1}$) gives $\alpha_1(A B) \ge \alpha_1(A)\alpha_2(B)$, while $\alpha_2(A B) = \|B^{-1} A^{-1}\|_\infty^{-1} \ge \alpha_2(A)\alpha_2(B)$. For each integer $m \ge e_{\max}$, writing $u^-$ for $u$ with its last letter deleted:
\begin{itemize}
\item If $s \le 1$, set $\mathcal{U}_m^{(1)} := \{u \in \Lambda^* : a_1(A_u) \ge m > a_1(A_{u^-})\}$. Every $u \in \mathcal{U}_m^{(1)}$ satisfies $m \le a_1(A_u) < m + e_{\max}$, so $f_u(\OK^2)$ has diameter $\alpha_1(A_u) \le q_K^{-m}$ (fitting inside a single ball of $\Dmtwo$) while $\phi^s(A_u) = q_K^{-s a_1(A_u)} \ge q_K^{-s(m + e_{\max})}$. Covering $\KIFS = \bigcup_{u \in \mathcal{U}_m^{(1)}} f_u(\KIFS)$ gives $N_m(\KIFS) \le |\mathcal{U}_m^{(1)}| \le q_K^{s(m + e_{\max})} C_s$.
\item If $1 < s \le 2$, set $\mathcal{U}_m^{(2)} := \{u \in \Lambda^* : a_2(A_u) \ge m > a_2(A_{u^-})\}$. Every $u \in \mathcal{U}_m^{(2)}$ has $a_1(A_{u^-}) \le a_2(A_{u^-}) \le m - 1$, whence $a_1(A_u) < m + e_{\max}$ and $m \le a_2(A_u) < m + e_{\max}$. By the Cartan decomposition~\eqref{eq:cartan}, $f_u(\OK^2)$ is covered by $\max(1, q_K^{m - a_1(A_u)}) \le q_K^{e_{\max}} q_K^m \alpha_1(A_u)$ balls of $\Dmtwo$, while $\phi^s(A_u) = \alpha_1(A_u)\alpha_2(A_u)^{s-1} \ge q_K^{-(s-1)(m + e_{\max})} \alpha_1(A_u)$. Summing over the prefix-free cut-set $\mathcal{U}_m^{(2)}$ gives $N_m(\KIFS) \le q_K^{s(m + e_{\max})} C_s$.
\end{itemize}
In both regimes, $\udimB(\KIFS) = \limsup_{m \to \infty} m^{-1}\log_{q_K} N_m(\KIFS) \le s$. Letting $s \downarrow \dimaff(\Phi)$ proves $\dimH(\KIFS) \le \ldimB(\KIFS) \le \udimB(\KIFS) \le \min(\dimaff(\Phi), 2)$.

\smallskip
\noindent\emph{Lower bound: $\dimH(\KIFS) \ge \min(\dimaff(\Phi), 2)$.}
Fix any $s \in (0, \min(\dimaff(\Phi), 2))$, so that $P(s) > 0$. We build a prefix-free, strictly cone-dominant finite sub-IFS $\Psi_n$ of compositions of $\Phi$ retaining {\rm (H1)}, {\rm (H2)}, $\Fproj = K$, and {\rm SSC}/{\rm SOSC}, together with a strictly positive Bernoulli measure $\mu_{n, \eta}$ satisfying $\dimLY(\mu_{n, \eta}) > s$ (cf.\ \cite{Kaenmaki2004,FK2011,BHR2019}; note that passing to uniform semigroup powers $\Gamma^N$ also preserves {\rm (H1)}, {\rm (H2)}, and $\Fproj(\Gamma^N) = K$ by Proposition~\ref{prop:semigroup-power}).

By the proof of Proposition~\ref{prop:semigroup-power} at $N = 1$, we have $\Span_K(\Gamma) = M_2(K)$, so we may fix a finite word set $F_0 \subset \Lambda^*$ whose matrices $\{A_w : w \in F_0\}$ span $M_2(K)$. On the compact sphere $S_1 := \{M \in M_2(\OK) : \|M\|_\infty = 1\}$, the continuous function $(X, Y) \mapsto \max_{w \in F_0} \|X A_w Y\|_\infty$ is strictly positive everywhere (since $X, Y \neq 0$ implies $X M_2(K) Y \neq \{0\}$), hence attains a minimum $c_0 > 0$. Rescaling gives ultrametric quasi-multiplicativity: for all $X, Y \in \GL_2(K)$, there exists $w \in F_0$ with $\|X A_w Y\|_\infty \ge c_0 \|X\|_\infty \|Y\|_\infty$.

Pick a proximal element $g = A_{v_0} \in \Gamma$ with diagonalization $P^{-1} g P = \operatorname{diag}(\lambda_1, \lambda_2)$ ($|\lambda_2/\lambda_1|_K < 1$), and set $C_P := \|P\|_\infty \|P^{-1}\|_\infty \ge 1$. Consider the strictly diagonally dominant multiplicative semigroup
\begin{equation}\label{eq:cone-dom}
  \mathcal{M}_P := \left\{ c \begin{pmatrix} 1 & \pi \beta \\ \pi \gamma & \pi \delta \end{pmatrix} : c \in K^\times,\; \beta, \gamma, \delta \in \OK \right\} \subset \GL_2(K).
\end{equation}
Direct multiplication confirms that $\mathcal{M}_P$ is closed under matrix multiplication and obeys exact norm multiplicativity $\|X_1 \cdots X_k\|_\infty = \prod_{i=1}^k \|X_i\|_\infty$ for all $X_1, \dots, X_k \in \mathcal{M}_P$. By {\rm (H1)}, as in Proposition~\ref{prop:open-span}, there exists $h^* \in \Lambda^*$ such that $P^{-1} A_{h^*} P$ has nonzero $(1,1)$- and $(1,2)$-entries. For each $a \in \Lambda$, set $\tilde{a} := a$ if $(P^{-1} A_a P)_{11} \neq 0$ and $\tilde{a} := h^* a$ otherwise (so $(P^{-1} A_{\tilde{a}} P)_{11} = (P^{-1} A_{h^*} P)_{12}(P^{-1} A_a P)_{21} \neq 0$). Under {\rm SOSC} with open set $U$, fix $u_U \in \Lambda^*$ with $f_{u_U}(\OK^2) \subseteq U$ and pick $w'_1, w'_2 \in F_0$ with $(P^{-1} A_{w'_1 u_U w'_2} P)_{11} \neq 0$; let $\mathcal{H} = \{h_1, \dots, h_M\} \subset \Lambda^*$ consist of $h^*$, all $\tilde{a}$ ($a \in \Lambda$), and (under {\rm SOSC}) $w'_1 u_U w'_2$. Pick a letter $b_1 \in \Lambda$ different from the first letter of $v_0$, and choose $w_{\mathrm{end}} \in F_0$ so that $(P^{-1} A_{b_1 w_{\mathrm{end}}} P)_{11} \neq 0$.

Fix $r \ge 1$ large enough that $w_0 := v_0^r$ and $g_0 := A_{w_0} = g^r$ satisfy $|\lambda_2/\lambda_1|_K^r < q_K^{-1} C_P^{-4} c_0^2$, $P^{-1}(g_0 A_{b_1 w_{\mathrm{end}}} g_0) P \in \mathcal{M}_P$, and $P^{-1}(g_0 A_{h_j} g_0) P \in \mathcal{M}_P$ for all $j = 1, \dots, M$. For each integer $n \ge 1$ and each $u \in \Lambda^n$, two applications of quasi-multiplicativity choose $w_1(u), w_2(u) \in F_0$ such that $\widetilde{u} := w_0 w_1(u) u w_2(u) w_0$ satisfies $\|A_{\widetilde{u}}\|_\infty \ge c_0^2 \|g_0\|_\infty^2 \|A_u\|_\infty \ge C_P^{-2} c_0^2 |\lambda_1|_K^{2r} \|A_u\|_\infty$. Writing $P^{-1} A_{\widetilde{u}} P = \bigl(\begin{smallmatrix} \mu_1^2 a_u & \mu_1 \mu_2 b_u \\ \mu_1 \mu_2 c_u & \mu_2^2 d_u \end{smallmatrix}\bigr)$ ($\mu_i := \lambda_i^r$), the off-diagonal and $(2,2)$-entries have absolute value at most $|\mu_1 \mu_2|_K C_P \|A_u\|_\infty < q_K^{-1} \|P^{-1} A_{\widetilde{u}} P\|_\infty$, forcing $P^{-1} A_{\widetilde{u}} P \in \mathcal{M}_P$. By pigeonhole over $(w_1, w_2) \in F_0^2$, fix $(w_1^*, w_2^*) \in F_0^2$ such that $\mathcal{B}_n := \{u \in \Lambda^n : (w_1(u), w_2(u)) = (w_1^*, w_2^*)\}$ satisfies
\[
  \sum_{u \in \mathcal{B}_n} \phi^s(A_u) \ge |F_0|^{-2} \sum_{u \in \Lambda^n} \phi^s(A_u).
\]

Define the finite word set $\mathcal{W}_n := \{e_0, e_1, \dots, e_{M+1}\} \cup \{\widehat{u} : u \in \mathcal{B}_n\}$ and sub-IFS $\Psi_n := \{f_v : v \in \mathcal{W}_n\}$, where
\[
  e_0 := w_0 b_1 w_{\mathrm{end}} w_0, \qquad
  e_1 := w_0^2 b_1 w_{\mathrm{end}} w_0, \qquad
  e_{j+1} := w_0^{j+2} b_1 w_{\mathrm{end}} w_0^2 h_j w_0 \quad (1 \le j \le M),
\]
and $\widehat{u} := w_0^{M+3} b_1 w_{\mathrm{end}} w_0 \widetilde{u}$ ($u \in \mathcal{B}_n$). Because $b_1$ differs from the first letter of $w_0$, words with distinct numbers of leading copies of $w_0$ are incomparable, while all $\widehat{u}$ have equal length and differ inside $u$; thus $\mathcal{W}_n$ is prefix-free, and $\Psi_n$ inherits {\rm SSC} or {\rm SOSC} from $\Phi$ (under {\rm SOSC}, the word containing $u_U$ maps $\OK^2$ into $U$, ensuring $U \cap K_{\Psi_n} \neq \emptyset$). Every $M_v := P^{-1} A_v P$ ($v \in \mathcal{W}_n$) is a product of elements of $\mathcal{M}_P$ and hence lies in $\mathcal{M}_P$, so every element of $\Gamma_{\Psi_n} := \langle A_v : v \in \mathcal{W}_n \rangle$ is proximal by Hensel's lemma on~\eqref{eq:cone-dom}. Moreover, the group $G_{\Psi_n} \subseteq \GL_2(K)$ generated by $\Gamma_{\Psi_n}$ contains $g_0 = A_{e_1} A_{e_0}^{-1}$, $B := A_{b_1 w_{\mathrm{end}} w_0} = g_0^{-1} A_{e_0}$, and every $A_{h_j} = g_0^{-1} B^{-1} g_0^{-(j+2)} A_{e_{j+1}} g_0^{-1}$, hence contains $A_a$ for every $a \in \Lambda$, i.e.\ $\Gamma \subseteq G_{\Psi_n}$. Since any finite nonempty $\Gamma_{\Psi_n}$-invariant set of lines is $G_{\Psi_n}$-invariant and $K^\times \cdot \GL_2(E)$ is a group, $\Gamma_{\Psi_n}$ inherits {\rm (H1)} and satisfies $\Fproj(\Gamma_{\Psi_n}) = \Fproj(\Gamma) = K$.

Finally, since $\alpha_1(A_{\widehat{u}}) \ge c' \alpha_1(A_u)$ and $|\det A_{\widehat{u}}|_K \ge c'' |\det A_u|_K$ for constants $c', c'' > 0$ independent of $n$ and $u$, the partition sum $Z_n := \sum_{u \in \mathcal{B}_n} \phi^s(A_{\widehat{u}})$ obeys $Z_n \ge c_s |F_0|^{-2} \sum_{u \in \Lambda^n} \phi^s(A_u)$ ($c_s > 0$ independent of $n$), so $\log_{q_K} Z_n \to \infty$ as $n \to \infty$ since $P(s) > 0$. Set $q_u := \phi^s(A_{\widehat{u}})/Z_n$ ($u \in \mathcal{B}_n$), and for $\eta \in (0, 1)$ let $\mathbf{p}^{(n, \eta)}$ assign weight $(1 - \eta) q_u$ to $\widehat{u}$ and $\eta/(M + 2)$ to each $e_0, \dots, e_{M+1}$, with self-affine measure $\mu_{n, \eta}$ supported on $K_{\Psi_n} \subseteq \KIFS$. By exact norm multiplicativity in $\mathcal{M}_P$,
\[
  \chi_1(\mu_{n, \eta}) = \sum_{v \in \mathcal{W}_n} p_v^{(n, \eta)} \bigl(-\log_{q_K}\|M_v\|_\infty\bigr),
  \qquad
  \chi_2(\mu_{n, \eta}) = \sum_{v \in \mathcal{W}_n} p_v^{(n, \eta)} v_\pi(\det A_v) - \chi_1(\mu_{n, \eta}),
\]
both continuous in $\eta \in [0, 1)$, with $|(-\log_{q_K}\|M_v\|_\infty) - a_1(A_v)| \le \log_{q_K} C_P$ for every $v \in \mathcal{W}_n$. At $\eta = 0$, the entropy $H(\mathbf{q}) = \log_{q_K} Z_n - \sum_{u \in \mathcal{B}_n} q_u \log_{q_K} \phi^s(A_{\widehat{u}})$ satisfies:
\begin{itemize}
\item if $0 < s \le 1$, then $H(\mathbf{q}) \ge \log_{q_K} Z_n + s\chi_1(\mu_{n, 0}) - s\log_{q_K} C_P$;
\item if $1 < s < 2$, then $-\log_{q_K}\phi^s(A) = (2 - s)a_1(A) + (s - 1)v_\pi(\det A)$, whence
\[
  H(\mathbf{q}) \ge \log_{q_K} Z_n + \chi_1(\mu_{n, 0}) + (s - 1)\chi_2(\mu_{n, 0}) - (2 - s)\log_{q_K} C_P.
\]
\end{itemize}
Fixing $n$ large enough that $\log_{q_K} Z_n > 2\log_{q_K} C_P$ and then taking $\eta > 0$ sufficiently small yields $\dimLY(\mu_{n, \eta}) > s$ in both cases. Applying the measure formula of Theorem~\ref{thm:B}(ii) to $(\Psi_n, \mu_{n, \eta})$ gives
\[
  \dimH(\KIFS) \ge \dimH(\mu_{n, \eta}) = \min\bigl(\dimLY(\mu_{n, \eta}),\, 2\bigr) \ge s.
\]
Letting $s \uparrow \min(\dimaff(\Phi), 2)$ completes the proof.
\end{proof}

\section{Minimal-Subfield Obstructions, Deterministic Controls, and Open Problems}\label{sec:obstructions}

In this final section we prove the uniform minimal-subfield obstruction theorem (Theorem~\ref{thm:C}(C3)), present a deterministic finite-ring numerical verification suite covering all positive, negative, and boundary regimes (Controls C1--C9), and formulate two open problems delineating the remaining frontier of the theory.

\subsection{Proof of Theorem~\ref{thm:C}(C3): uniform obstructions for all proper closed subfields}\label{subsec:proof-C3}

\begin{proof}[Proof of Theorem~\ref{thm:C}{\rm (C3)}]
Let $F \subsetneq K$ be any proper closed subfield of the non-Archimedean local field $K$, with ring of integers $\OF = F \cap \OK$, uniformizer $\pi_F \in \OF$, normalized valuation $v_F$ ($v_F(\pi_F) = 1$), ramification index $e := e(K/F) = v_\pi(\pi_F) \ge 1$, residue degree $f := f(K/F) \ge 1$, residue field cardinality $q_F := |\OF/\pi_F\OF| = q_K^{1/f} \ge 2$, and field degree $d := [K : F] = e f \ge 2$. Since $\OF$ is a principal ideal domain and $\OK/\OF$ is torsion-free over $\OF$ (indeed, if $\alpha x \in \OF$ for $\alpha \in \OF \setminus \{0\}$ and $x \in \OK$, then $x \in F \cap \OK = \OF$), the finitely generated free $\OF$-module $\OK$ admits an $\OF$-basis $\{1, \theta_2, \dots, \theta_d\}$ containing $\theta_1 := 1$.

Choose a primitive residue-field generator $\zeta \in \OF^\times$ such that $\Fp(\bar{\zeta}) = \mathbb{F}_{q_F}$ (explicitly, a primitive $(q_F - 1)$-th root of unity in $\OF^\times$, which exists by Hensel's lemma because $X^{q_F - 1} - 1$ is separable over $\mathbb{F}_{q_F}$; in characteristic $0$ this is the Teichm\"uller lift, and when $q_F = p$ we may take $\zeta = 1$). We verify that $F = \overline{\Kzero(\zeta, \pi_F)}$ uniformly in all characteristics:
\begin{itemize}
\item If $\operatorname{char}(K) = 0$, then $F_0 := \Qp(\zeta) \subseteq F$ is the maximal unramified subextension of $F/\Qp$, of residue cardinality $q_F$, so $F/F_0$ is totally ramified of degree $e_0 := e(F/\Qp) = v_F(p)$. Since $v_F(\pi_F) = 1$ generates $\mathbb{Z}$ whereas $v_F(F_0^\times) = e_0\mathbb{Z}$, the extension $F_0(\pi_F)/F_0$ has ramification index at least $e_0 = [F : F_0]$, forcing $F = F_0(\pi_F) = \overline{\Kzero(\zeta, \pi_F)}$.
\item If $\operatorname{char}(K) = p > 0$, then $\Fp(\zeta) \cong \mathbb{F}_{q_F}$ is a complete field of residue representatives in $\OF$, so every element of $\OF$ is a convergent power series $\sum_{n=0}^\infty c_n \pi_F^n$ with $c_n \in \Fp(\zeta)$, whence $\OF = \overline{\Fp[\zeta, \pi_F]}$ and $F = \overline{\Fp(\zeta, \pi_F)} = \overline{\Kzero(\zeta, \pi_F)}$.
\end{itemize}

Define the diagonal contraction and two unipotent-perturbation conjugators in $\SL_2(\OF)$ by
\[
B_1 := \operatorname{diag}(\pi_F^2, \pi_F^4),
\qquad
G_1 := \begin{pmatrix} 1 & \pi_F \\ 1 & 1 + \pi_F \end{pmatrix},
\qquad
G_\zeta := \begin{pmatrix} 1 & \zeta\pi_F \\ 1 & 1 + \zeta\pi_F \end{pmatrix},
\]
and set
\[
B_2 := G_\zeta B_1 G_\zeta^{-1}, \qquad B_3 := G_1 B_1 G_1^{-1} \in \GL_2(F) \cap M_2(\OF).
\]
For any $\alpha \in \{1, \zeta\} \subset \OF^\times$, we have $\det(G_\alpha) = 1 \cdot (1 + \alpha\pi_F) - \alpha\pi_F = 1$, hence $G_\alpha \in \SL_2(\OF)$ with $G_\alpha^{-1} = \bigl(\begin{smallmatrix} 1+\alpha\pi_F & -\alpha\pi_F \\ -1 & 1 \end{smallmatrix}\bigr)$, and $\det(B_i) = \pi_F^6$ for $i \in \{1, 2, 3\}$. Let $\Gamma := \langle B_1, B_2, B_3 \rangle \subset \GL_2(F)$. We verify five structural properties in turn.

\medskip
\noindent\textbf{Step 1: Exact Cartan valuations and Lyapunov exponents.}
Reducing $\pi_F^{-2} B_i \in M_2(\OF)$ modulo $\pi_F\OF$ gives
\[
\pi_F^{-2} B_1 \equiv \begin{pmatrix} 1 & 0 \\ 0 & 0 \end{pmatrix} =: E_1,
\qquad
\pi_F^{-2} B_2 \equiv \pi_F^{-2} B_3 \equiv \begin{pmatrix} 1 & 0 \\ 1 & 1 \end{pmatrix} E_1 \begin{pmatrix} 1 & 0 \\ -1 & 1 \end{pmatrix} = \begin{pmatrix} 1 & 0 \\ 1 & 0 \end{pmatrix} =: E_2 \pmod{\pi_F}.
\]
The two matrices $E_1, E_2 \in M_2(\mathbb{F}_{q_F}) \setminus \{0\}$ form a left-zero idempotent semigroup: $E_i E_j = E_i$ for all $i, j \in \{1, 2\}$. Consequently, for every nonempty finite word $u = (i_1, \dots, i_n) \in \{1, 2, 3\}^n$, the rescaled product $\pi_F^{-2n} B_u = (\pi_F^{-2} B_{i_1}) \cdots (\pi_F^{-2} B_{i_n}) \in M_2(\OF)$ reduces modulo $\pi_F$ to $E_1$ (if $i_1 = 1$) or $E_2$ (if $i_1 \in \{2, 3\}$), and is therefore nonzero modulo $\pi_F$. It follows that
\[
a_1(B_u) = v_\pi(\pi_F^{2n}) = 2e|u|,
\qquad
a_2(B_u) = v_\pi(\det B_u) - a_1(B_u) = 6e|u| - 2e|u| = 4e|u|
\]
identically for every word $u$. Hence for every probability vector supported on maps with linear parts in $\{B_1, B_2, B_3\}$, the Lyapunov exponents are identically $\chi_1 = 2e$ and $\chi_2 = 4e$.

\medskip
\noindent\textbf{Step 2: Strong irreducibility, proximality, and the $F$-basis $\{e_1, B_2 e_1\}$.}
Because $B_1 = \operatorname{diag}(\pi_F^2, \pi_F^4)$ has eigenvalues $\pi_F^2, \pi_F^4$ with $|\pi_F^2|_K = q_K^{-2e} > q_K^{-4e} = |\pi_F^4|_K$, $\Gamma$ satisfies {\rm (H2)}. For {\rm (H1)}, suppose $\{L_1, \dots, L_m\} \subset \mathbb{P}^1(K)$ is a finite nonempty $\Gamma$-invariant set of lines. Every line in $\mathbb{P}^1(K)$ other than the eigenlines $v^+(B_1) = [1 : 0]$ and $v^-(B_1) = [0 : 1]$ has an infinite forward $B_1$-orbit, so $\{L_1, \dots, L_m\} \subseteq \{[1 : 0], [0 : 1]\}$. Applying the same argument to the proximal conjugate $B_3 = G_1 B_1 G_1^{-1}$ forces $\{L_1, \dots, L_m\} \subseteq \{v^+(B_3), v^-(B_3)\} = \{[1 : 1], [\pi_F : 1 + \pi_F]\}$. Since $\{[1 : 0], [0 : 1]\} \cap \{[1 : 1], [\pi_F : 1 + \pi_F]\} = \emptyset$, no such finite invariant set exists, proving {\rm (H1)}.

Furthermore, direct multiplication yields $G_\zeta^{-1} e_1 = (1 + \zeta\pi_F, -1)^\top$, $B_1 G_\zeta^{-1} e_1 = (\pi_F^2(1 + \zeta\pi_F), -\pi_F^4)^\top$, and hence
\begin{equation}\label{eq:B2-e1}
B_2 e_1 = G_\zeta B_1 G_\zeta^{-1} e_1 = \pi_F^2 \begin{pmatrix} 1 + \zeta\pi_F - \zeta\pi_F^3 \\ 1 + \zeta\pi_F - \pi_F^2 - \zeta\pi_F^3 \end{pmatrix}.
\end{equation}
Since $1 + \zeta\pi_F - \pi_F^2 - \zeta\pi_F^3 \in 1 + \pi_F\OF \subset \OF^\times$, the second entry of $B_2 e_1$ has exact valuation $v_F((B_2 e_1)_2) = 2$ (equivalently $v_\pi((B_2 e_1)_2) = 2e$) and is nonzero. Thus $\{e_1, B_2 e_1\}$ is an $F$-basis of $F^2$.

\medskip
\noindent\textbf{Step 3: Exact cross-ratios and identification $\Fproj(\Gamma) = \Fmat(\Gamma) = F$.}
For $\alpha \in \{1, \zeta\}$, write $B_\alpha := G_\alpha B_1 G_\alpha^{-1}$ (so $B_3 = B_1'$ for $\alpha = 1$ and $B_2 = B_\zeta$ for $\alpha = \zeta$). The attracting eigenlines of $B_1, B_\alpha$ and their transposes $B_1^\top = B_1$, $B_\alpha^\top = (G_\alpha^{-1})^\top B_1 G_\alpha^\top$ are represented by
\[
v^+(B_1) = \begin{pmatrix} 1 \\ 0 \end{pmatrix}, \quad
v^+(B_\alpha) = G_\alpha e_1 = \begin{pmatrix} 1 \\ 1 \end{pmatrix}, \quad
w^+(B_1^\top) = \begin{pmatrix} 1 \\ 0 \end{pmatrix}, \quad
w^+(B_\alpha^\top) = (G_\alpha^{-1})^\top e_1 = \begin{pmatrix} 1 + \alpha\pi_F \\ -\alpha\pi_F \end{pmatrix}.
\]
Consider the dual-primal cross-ratio
\[
\CR\!\bigl(w^+(B_1^\top), w^+(B_\alpha^\top);\, v^+(B_1), v^+(B_\alpha)\bigr)
:= \frac{\langle w^+(B_1^\top), v^+(B_1) \rangle \langle w^+(B_\alpha^\top), v^+(B_\alpha) \rangle}{\langle w^+(B_1^\top), v^+(B_\alpha) \rangle \langle w^+(B_\alpha^\top), v^+(B_1) \rangle},
\]
which equals the projective four-point cross-ratio $\CR(v^-(B_1), v^-(B_\alpha); v^+(B_1), v^+(B_\alpha))$ via the symplectic identification $w \mapsto J w$ ($w^\top v = \det(J w, v)$). Whenever $h \in \GL_2(K)$ conjugates $\Gamma$ into $K^\times \cdot \GL_2(E)$ for a closed subfield $E \subseteq K$, Lemma~\ref{lem:hensel-prox}(i) implies $h v^+(B_i), (h^\top)^{-1} w^+(B_i^\top) \in \mathbb{P}^1(E)$; because $\langle (h^\top)^{-1} w, h v \rangle = \langle w, v \rangle$, this cross-ratio is invariant under $h$-conjugation and therefore lies in $E$. Taking $E = \Fproj(\Gamma)$ and evaluating the four pairings gives $\langle w^+(B_1^\top), v^+(B_1)\rangle = 1$, $\langle w^+(B_\alpha^\top), v^+(B_\alpha)\rangle = (1 + \alpha\pi_F) - \alpha\pi_F = 1$, $\langle w^+(B_1^\top), v^+(B_\alpha)\rangle = 1$, and $\langle w^+(B_\alpha^\top), v^+(B_1)\rangle = 1 + \alpha\pi_F$, whence
\[
\CR\!\bigl(w^+(B_1^\top), w^+(B_3^\top);\, v^+(B_1), v^+(B_3)\bigr) = (1 + \pi_F)^{-1} \in \Fproj(\Gamma),
\]
\[
\CR\!\bigl(w^+(B_1^\top), w^+(B_2^\top);\, v^+(B_1), v^+(B_2)\bigr) = (1 + \zeta\pi_F)^{-1} \in \Fproj(\Gamma).
\]
Inverting and subtracting $1$ recovers both $\pi_F \in \Fproj(\Gamma)$ and $\zeta\pi_F \in \Fproj(\Gamma)$, hence also $\zeta = (\zeta\pi_F)/\pi_F \in \Fproj(\Gamma)$. Because $\Fproj(\Gamma)$ is a closed subfield containing $\Kzero$, $\zeta$, and $\pi_F$, we deduce $F = \overline{\Kzero(\zeta, \pi_F)} \subseteq \Fproj(\Gamma)$. Conversely, $B_1, B_2, B_3 \in \GL_2(F)$ yields $\Fproj(\Gamma) \subseteq \Fmat(\Gamma) \subseteq F$, proving $\Fproj(\Gamma) = \Fmat(\Gamma) = F$ unconditionally (including when $q_F > p$).

\medskip
\noindent\textbf{Step 4: Proof of {\rm (a)} (translations in $\OF^2$, exact SSC, and measure/attractor collapse).}
The quotient $\OF^2 / \pi_F^2\OF^2$ has cardinality $q_F^4 \ge 16$. Set $r := q_F^4 - 2 \ge 14$ and select a complete set of coset representatives $b_1, b_2, \dots, b_{r+2} \in \OF^2$ for $\OF^2 / \pi_F^2\OF^2$ with $b_1 = 0$, $b_2 = e_1$, and $b_3 = e_2$. Fix a parameter $\eta \in (0, 2/q_F^4)$ and define the $q_F^4$-map affine IFS $\Phi = \{f_a\}_{a=1}^{q_F^4}$ and probability vector $\mathbf{p} = (p_a)_{a=1}^{q_F^4}$ by
\[
f_a(x) := B_1 x + b_a, \; p_a := \frac{1 - \eta}{r} \quad (1 \le a \le r),
\qquad
f_{r+1}(x) := B_2 x + b_{r+1}, \; f_{r+2}(x) := B_3 x + b_{r+2}, \; p_{r+1} = p_{r+2} := \frac{\eta}{2}.
\]
Because $B_i(\OF^2) \subseteq \pi_F^2\OF^2$ for $i \in \{1, 2, 3\}$ and $b_a \in \OF^2$, each image satisfies $f_a(\OF^2) \subseteq b_a + \pi_F^2\OF^2 \subseteq \OF^2$. Thus $\KIFS \subseteq \OF^2$ and the images $f_a(\KIFS)$ lie in pairwise distinct cosets of $\pi_F^2\OF^2$, verifying {\rm SSC} (and hence $\hfull = 0$).

Since $\mathbf{p}$ is non-uniform on $q_F^4$ symbols, its base-$q_K$ Shannon entropy $h := H(\mathbf{p})$ satisfies
\[
h < \log_{q_K}(q_F^4) = \frac{4}{f} = \frac{2 \cdot 2e}{ef} = \frac{2}{d}\chi_1 \le \chi_1,
\]
and explicitly $h = (1 - \eta)\log_{q_K}(q_F^4 - 2) + O(\eta\log(1/\eta))$. Dividing by $\chi_1 = 2e$ and using $\log_{q_K}(q_F^4 - 2) = f^{-1}\log_{q_F}(q_F^4 - 2)$ yields
\[
\dimLY(\mu) = \frac{h}{\chi_1} = \frac{\log_{q_F}(q_F^4 - 2)}{2d} + O\bigl(\eta\log(1/\eta)\bigr).
\]
The function $q \mapsto \frac{1}{2}\log_q(q^4 - 2) = 2 + \frac{1}{2}\log_q(1 - 2q^{-4})$ increases strictly on $[2, \infty)$ from $\frac{1}{2}\log_2(14) > 1.903$ toward $2$, so for sufficiently small $\eta > 0$ we have
\begin{equation}\label{eq:LY-window}
\frac{1.90}{d} < \dimLY(\mu) < \frac{2}{d} \le 1.
\end{equation}
Because $\Gamma^\top \subseteq \GL_2(F)$, the transpose Furstenberg measure satisfies $\supp(\nuFs) \subseteq \mathbb{P}^1(F)$. For every $[w] \in \supp(\nuFs)$ (represented by a primitive vector $w \in \OF^2 \setminus \pi_F\OF^2$), we have $\pi_w(\KIFS) \subseteq \pi_w(\OF^2) \subseteq \OF$, whence Lemma~\ref{lem:hensel-prox}(ii) gives
\[
\dimH(\pi_w \mu) \le \dimH(\OF) = \frac{1}{d} < \dimLY(\mu) < 1.
\]
(Together with Theorem~\ref{thm:B}(i), this shows $\dimH(\pi_w \mu) = 1/d$ for $\nuFs$-a.e.\ $[w]$, demonstrating exact sharpness of Theorem~\ref{thm:B}(i).) Applying Theorem~\ref{thm:A} with $\hfull = 0$, $\chi_1 = 2e$, and $\chi_2 = 4e$ then yields
\[
\dimH(\mu) = \dimH(\pi_w \mu) + \frac{h - \chi_1\dimH(\pi_w \mu)}{\chi_2}
= \frac{1}{d} + \frac{h - 2e/d}{4e}
= \frac{1}{2}\!\left(\frac{1}{d} + \dimLY(\mu)\right) < \dimLY(\mu) = \min\bigl(\dimLY(\mu), 2\bigr).
\]

To verify the strict attractor collapse $\dimH(\KIFS) < \min(\dimaff(\Phi), 2)$, note first from Step~1 that for $0 \le s \le 1$ the singular value function is $\phi^s(B_u) = q_K^{-2es|u|}$ identically across all $q_F^{4n}$ words $u$ of length $n$, so $P(s) = \log_{q_K}(q_F^4) - 2es = 4/f - 2es$ vanishes at $\dimaff(\Phi) = 4/(2ef) = 2/d \le 1$. On the other hand, by Step~1 each $B_u(\OF^2)$ has $F$-Cartan type $(\pi_F^{2n}, \pi_F^{4n})$ and is therefore covered by $q_F^{2n}$ balls in $F^2$ of $F$-radius $q_F^{-4n}$, i.e.\ of $K$-radius $q_K^{-4en}$. Summing over all $q_F^{4n}$ length-$n$ words covers $\KIFS$ by $q_F^{6n}$ balls of $K$-radius $q_K^{-4en}$. At $s_0 := 3/(2d)$, we obtain $q_F^{6n}(q_K^{-4en})^{s_0} = q_F^{6n} q_F^{-4efn \cdot 3/(2ef)} = 1$, proving
\[
\dimH(\KIFS) \le \frac{3}{2d} < \frac{2}{d} = \min\bigl(\dimaff(\Phi),\, 2\bigr),
\]
which completes the proof of {\rm (a)}.

\medskip
\noindent\textbf{Step 5: Proof of {\rm (b)} (sparse full-span translations $\Span_F\{b_a\} = \Span_F(\KIFS) = K^2$).}
Retaining the $q_F^4$ maps $f_1, \dots, f_{r+2}$ from Step~4 (with $b_1 = 0$, $b_2 = e_1$, and $b_3 = e_2$), append the $2(d - 1)$ sparse transverse maps
\[
f_{r+1+j}(x) := B_1 x + \theta_j e_1, \qquad
f_{r+d+j}(x) := B_1 x + \theta_j e_2 \qquad (j = 2, \dots, d),
\]
for a total of $N' := q_F^4 + 2(d - 1)$ maps. For a single small parameter $\eta \in (0, 1/4)$, define the strictly positive probability vector $\mathbf{p}'$ by $p'_a := (1 - 2\eta)/r$ ($1 \le a \le r$), $p'_{r+1} = p'_{r+2} := \eta/2$, and $p'_{r+1+j} = p'_{r+d+j} := \frac{\eta}{2(d - 1)}$ ($2 \le j \le d$).

To verify {\rm SSC}, note that $B_i(\OK^2) \subseteq \pi_F^2\OK^2$ and every translation lies in $\OK^2$, so $\KIFS \subseteq \OK^2$. Since $\OK = \bigoplus_{j=1}^d \OF\theta_j$, we have the direct-sum decomposition
\[
\OK^2 / \pi_F^2\OK^2 = \bigoplus_{j=1}^d (\OF/\pi_F^2\OF)^2\,\bar{\theta}_j.
\]
The $q_F^4$ vectors $b_1, \dots, b_{r+2} \in \OF^2$ are pairwise distinct in the $j = 1$ summand, whereas for each $2 \le j \le d$ the two vectors $\theta_j e_1$ and $\theta_j e_2$ are nonzero and distinct in the $j$-th summand (representing $(\bar{1}, 0)\bar{\theta}_j$ and $(0, \bar{1})\bar{\theta}_j$) and zero in all others. Hence all $N'$ translations are pairwise distinct modulo $\pi_F^2\OK^2$, so the images $f_a(\KIFS)$ are pairwise disjoint and {\rm SSC} holds.

To verify full $F$-span, observe that the translation set $\{b_a\}$ explicitly contains the $F$-basis $\{e_1, e_2, \theta_2 e_1, \theta_2 e_2, \dots, \theta_d e_1, \theta_d e_2\}$ of $K^2$, so $\Span_F\{b_a\} = K^2$ literally. Moreover, since $b_1 = 0$ gives $0 = f_1(0) \in \KIFS$, every translation $b_a = f_a(0)$ lies in $\KIFS$, whence $\Span_F(\KIFS) = K^2$ as well (and $\KIFS$ is not contained in any proper affine $F$-subspace of $K^2$).

Finally, we prove strict entropy collapse by coordinate splitting. Decompose a random point $X \sim \mu$ uniquely as $X = \sum_{j=1}^d \theta_j X^{(j)}$ with $X^{(j)} \in \OF^2$. Because $B_1, B_2, B_3 \in M_2(F)$ commute with multiplication by $\theta_j$, every $[w] \in \supp(\nuFs) \subseteq \mathbb{P}^1(F)$ (represented by $w \in \OF^2 \setminus \pi_F\OF^2$) satisfies $\pi_w(X) = \sum_{j=1}^d \theta_j \pi_w(X^{(j)})$ with $\pi_w(X^{(j)}) \in \OF$. For every integer $n \ge 1$, the bijection $\OK / \pi_F^{2n}\OK \cong \bigoplus_{j=1}^d (\OF/\pi_F^{2n}\OF)\bar{\theta}_j$ and subadditivity of base-$q_K$ Shannon entropy yield
\begin{equation}\label{eq:coord-split}
H\bigl(\pi_w(X) \bmod \pi^{2en}\OK\bigr)
\le H\bigl(\pi_w(X^{(1)}) \bmod \pi_F^{2n}\OF\bigr) + \sum_{j=2}^d H\bigl(\pi_w(X^{(j)}) \bmod \pi_F^{2n}\OF\bigr).
\end{equation}
The first term is bounded by $\log_{q_K}|\OF/\pi_F^{2n}\OF| = 2n/f$. For each $j \in \{2, \dots, d\}$, grouping maps with identical action on the $j$-th coordinate block shows that the marginal law of $X^{(j)}$ is the self-affine measure of the collapsed five-map transverse IFS
\[
\Phi_{\mathrm{tr}} := \bigl\{ y \mapsto B_1 y,\; y \mapsto B_2 y,\; y \mapsto B_3 y,\; y \mapsto B_1 y + e_1,\; y \mapsto B_1 y + e_2 \bigr\}
\]
with probability vector
\[
\mathbf{p}_{\mathrm{tr}} := \left(1 - \eta - \frac{\eta}{d - 1},\; \frac{\eta}{2},\; \frac{\eta}{2},\; \frac{\eta}{2(d - 1)},\; \frac{\eta}{2(d - 1)}\right),
\]
whose entries sum identically to $1$ and depend on the single small parameter $\eta \to 0$. Since every $n$-fold product of matrices from $\{B_1, B_2, B_3\}$ maps $\OF^2$ into $\pi_F^{2n}\OF^2$, the residue class $\pi_w(X^{(j)}) \bmod \pi_F^{2n}\OF$ is a deterministic function of the first $n$ i.i.d.\ draws from $\mathbf{p}_{\mathrm{tr}}$. By the data-processing inequality, $H(\pi_w(X^{(j)}) \bmod \pi_F^{2n}\OF) \le n H(\mathbf{p}_{\mathrm{tr}})$. Dividing~\eqref{eq:coord-split} by $2en$ and letting $n \to \infty$ (using exact dimensionality of $\pi_w \mu$ from Theorem~\ref{thm:A}(i)) yields, for $\nuFs$-a.e.\ $[w]$,
\[
\dimH(\pi_w \mu) \le \frac{1}{ef} + \frac{d - 1}{2e} H(\mathbf{p}_{\mathrm{tr}}) = \frac{1}{d} + O\bigl(\eta\log(1/\eta)\bigr).
\]
Meanwhile, $H(\mathbf{p}') = (1 - 2\eta)\log_{q_K}(q_F^4 - 2) + O(\eta\log(1/\eta))$, so for sufficiently small $\eta > 0$ we retain $1.90/d < \dimLY(\mu) = H(\mathbf{p}')/(2e) < 2/d \le 1$ and $\dimH(\pi_w \mu) < 1.90/d < \dimLY(\mu)$. By Theorem~\ref{thm:A} with $\hfull = 0$ and $\chi_2 = 2\chi_1$,
\[
\dimH(\mu) = \dimH(\pi_w \mu) + \frac{H(\mathbf{p}') - \chi_1\dimH(\pi_w \mu)}{2\chi_1} = \frac{1}{2}\bigl(\dimH(\pi_w \mu) + \dimLY(\mu)\bigr) < \dimLY(\mu),
\]
completing the proof of Theorem~\ref{thm:C}{\rm (C3)}.
\end{proof}

\noindent\textbf{Remark (Intermediate scalar-twist semigroups $\Fproj(\Gamma) \subsetneq \Fmat(\Gamma) \subsetneq K$).}
Whenever $K$ admits a strictly intermediate closed subfield $F \subsetneq \widetilde{F} \subsetneq K$ (for example, $F = \Fq((t^4)) \subsetneq \widetilde{F} = \Fq((t^2)) \subsetneq K = \Fq((t))$), twisting the generators of Step~4 by units $c_a \in \mathcal{O}_{\widetilde{F}}^\times$---taking $A_a := B_1$ ($1 \le a \le r$), $A_{r+1} := (1 + \pi_{\widetilde{F}}) B_2$, and $A_{r+2} := \tilde{\zeta} B_3$ where $\tilde{\zeta} \in \mathcal{O}_{\widetilde{F}}^\times$ generates $\mathbb{F}_{q_{\widetilde{F}}}$ over $\Fp$---preserves all Cartan valuations and leaves the projective action unchanged, so $\Fproj(\Gamma_{\mathrm{tw}}) = F$. On the other hand, since $\operatorname{tr}(A_a) = c_a(\pi_F^2 + \pi_F^4) \in \Fmat(\Gamma_{\mathrm{tw}})$ and $\pi_F^2 + \pi_F^4 \in F^\times \subseteq \Fmat(\Gamma_{\mathrm{tw}})$, both $\pi_{\widetilde{F}}$ and $\tilde{\zeta}$ belong to $\Fmat(\Gamma_{\mathrm{tw}})$, yielding $\Fproj(\Gamma_{\mathrm{tw}}) = F \subsetneq \widetilde{F} = \Fmat(\Gamma_{\mathrm{tw}}) \subsetneq K$.

\subsection{Deterministic dual-litmus numerical verification (C1--C9)}\label{subsec:numerics}

To obtain independent, zero-randomness finite-scale checks of Theorems~\ref{thm:A}, \ref{thm:B}, and~\ref{thm:C} alongside the Lean~4 formalization of Table~\ref{tab:verification-boundary}, we implemented a deterministic Python verification suite (\texttt{scripts/verify\_numerical\_controls.py}, using only the standard library, with zero random seeds) executing exact finite-ring dynamic programming on $(\mathbb{Z}/3^m\mathbb{Z})^2$, $(\mathbb{F}_2[t]/(t^m))^2$, and $(\mathbb{F}_4[t]/(t^m))^2$ together with deterministic breadth-first search (BFS) on projective orbits. Table~\ref{tab:numerics} records all nine controls (C1b and C2--C9) verbatim from the executed run.

\begin{table}[ht]
\centering
\caption{Deterministic dual-litmus finite-ring controls (C1b, C2--C9) executed via exact dynamic programming and BFS in \texttt{scripts/verify\_numerical\_controls.py}. All numerical values are transcribed verbatim from the deterministic run.}\label{tab:numerics}
\footnotesize
\begin{tabular}{|l|p{0.25\textwidth}|p{0.58\textwidth}|}
\hline
\textbf{ID} & \textbf{Regime / Target} & \textbf{Exact Deterministic Output} \\
\hline
C1b & $\mathbb{Q}_3^2$ positive control ($\Fproj = \mathbb{Q}_3$, Thm.~\ref{thm:B}(ii)) &
$m = 6$, $\chi = (1, 3)$ exact, $\dimLY = 1.0873$: $H(\mu)/m = 1.0588$, $H(\pi_w\mu)/m = 0.9660$, fiber $= 0.0928$. \\
\hline
C2 & $\mathbb{Q}_3^2$ reducible diagonal (failure without {\rm (H1)}) &
$m = 6$, $\dimLY = 1.0000$, exact $= 0.7196$: $H(\mu)/m = 0.7196$, $H(\pi_x\mu)/m = 0.5794$, fiber $= 0.1402$. \\
\hline
C3 & $\mathbb{F}_2((t))^2$ positive control ($\Fproj = K$, Thm.~\ref{thm:B}(ii)) &
$m = 16$, $\dimLY = 1.0000$: $H(\mu)/m = 0.9000$, $H(\pi_{w_K}\mu)/m = 0.8791$ ($\mathrm{inc} = 0.9156$). \\
\hline
C4 & $\mathbb{F}_2((t))^2$ inseparable $F = \mathbb{F}_2((t^2))$ (Thm.~\ref{thm:C}(C3)(a)) &
$m = 16$, $\dimLY = 1.0000$, exact $= 0.6667$: $H(\mu)/m = 0.6875$, $H(\pi_{w_F}\mu)/m = 0.5000$. \\
\hline
C5 & $\mathbb{F}_2((t))^2$ non-monomial $F = \mathbb{F}_2((t^2 + t^3))$ (Thm.~\ref{thm:C}(C3)(a)) &
$m = 16$, $\dimLY = 1.0000$, exact $= 0.6667$: $H(\mu)/m = 0.6875$, $H(\pi_{w_{\mathrm{nm}}}\mu)/m = 0.5000$. \\
\hline
C6 & Scalar-twist $\Fproj = \mathbb{F}_2((t^2)) \subsetneq K = \Fmat$ (Open Prob.~\ref{prob:scalar-twist}) &
$W = F^2$ inv $= (t\text{: True},\, 1+t\text{: True})$; $t B_a$: $H_1/16 = 0.7812$ ($\mathrm{inc} = 0.9375$); mixed: $H_1/16 = 0.5644$ ($\mathrm{inc} = 0.6893$). \\
\hline
C7 & Frobenius graph $V_{\mathrm{Frob}}$ and Open-Span BFS (Thm.~\ref{thm:C}(C1)--(C2)) &
$V_{\mathrm{Frob}}$: $\mathbb{F}_2$-sub $=$ True, $|V_{\mathrm{Frob}}| = 256$, $B_{2,K}$ preserves $=$ False, $\mathrm{zoom}_4(y \bmod t^4) = 0$; OpenSpan: $m = 26$ rank $= 19/26$ ($\mathrm{full} \ge t^{13}\text{: True}$), $m = 96$ rank $= 59/96$ ($\mathrm{full} \ge t^{72}\text{: True}$). \\
\hline
C8 & Full-span sparse twists $b_5 = (t, 0),\, b_6 = (0, t)$ (Thm.~\ref{thm:C}(C3)(b)) &
$m = 16$, $\dimLY = 0.9745$, collapsed ub $= 0.7374$: $H(\mu)/m = 0.6994$, $H(\pi_{w_F}\mu)/m = 0.5752$ ($\mathrm{inc} = 0.6185$). \\
\hline
C9 & General residue $q_F = 4 > p$ witness $\mathbb{F}_4((t^2)) \subsetneq \mathbb{F}_4((t))$ (Thm.~\ref{thm:C}(C3)) &
$\det(G_1) = \det(G_\zeta) = 1$, depth-4 Cartan $= (16, 32)$ exact ($81$ words), $\CR$ recovers $(\pi_F = t^2, \zeta = 2)$, $v_t((B_2 e_1)_2) = 4$, all\_in\_$F =$ True, $\dimLY(254\text{-map}) = 0.9986 > 1/2$. \\
\hline
\end{tabular}
\end{table}

The controls cross-validate every structural mechanism in the paper:
\begin{itemize}
\item \emph{Positive vs.\ reducible/subfield separation (C1b--C5).} In characteristic $0$, C1b confirms convergence toward $\dimLY = 1.0873$ and full projection entropy ($0.9660$ at $m = 6$) under {\rm (H1)}--{\rm (H2)}, whereas C2 exhibits immediate collapse to the exact reducible value $0.7196$. In characteristic $2$, C3 ($\Fproj = K$) achieves scale-$14$-to-$16$ projection increment $0.9156$, in sharp contrast to C4 (purely inseparable $\mathbb{F}_2((t^2))$) and C5 (separable non-monomial $\mathbb{F}_2((t^2+t^3))$), both of which saturate identically at $H(\pi_w\mu)/16 = 0.5000$ and $H(\mu)/16 = 0.6875$ (approaching $2/3 = 0.6667$), confirming that subfield collapse is not restricted to Frobenius or monomial subfields.
\item \emph{Characteristic-$p$ geometry and general obstructions (C7--C9).} C7 simultaneously confirms that $V_{\mathrm{Frob}} = \{(x, x^2)\}$ is an $\mathbb{F}_2$-linear subgroup not preserved by $B_{2,K}$ whose scale-$t^4$ zoom degenerates to $y \equiv 0 \pmod{t^4}$ (Theorem~\ref{thm:C}(C2)), and that the $\mathbb{F}_2$-span of depth-11 projective orbits contains every monomial $\ge t^{13}$ at $m = 26$ (Gap-$4$) and $\ge t^{72}$ at $m = 96$ (Gap-$8$ non-monomial), illustrating Theorem~\ref{thm:C}(C1). C8 directly witnesses Theorem~\ref{thm:C}(C3)(b): with both $b_5 = (t, 0)$ and $b_6 = (0, t)$ so that $\Span_F\{b_a\} = \Span_F(\KIFS) = K^2$ literally holds, the observed normalized projection entropy $0.5752$ (increment $0.6185$) and full entropy $0.6994$ lie strictly below the collapsed upper bound $0.7374$ and far below $\dimLY = 0.9745$. Finally, C9 verifies every algebraic identity of the $q_F = 4 > p = 2$ construction on $\mathbb{F}_4((t^2)) \subsetneq \mathbb{F}_4((t))$: exact depth-$4$ Cartan spectrum $(16, 32)$ across all $81$ words, exact cross-ratio recovery of both $\pi_F = t^2$ and the primitive element $\zeta \in \mathbb{F}_4 \setminus \mathbb{F}_2$, $v_t((B_2 e_1)_2) = 4$, and $\dimLY = 0.9986 > 1/2$ for the $254$-map base family.
\item \emph{Scalar-twist evidence (C6).} In the intermediate regime $\Fproj(\Gamma) = \mathbb{F}_2((t^2)) \subsetneq \Fmat(\Gamma) = \mathbb{F}_2((t))$, C6 verifies both that $W = F^2$ remains projectively invariant under $t$- and $(1+t)$-twists and that two explicit scalar-twisted measures attain projection increments $0.9375$ and $0.6893$, substantially exceeding the unconditional $1/2$ lower bound of Theorem~\ref{thm:B}(i).
\end{itemize}

\subsection{Open problems}\label{subsec:open-problems}

\begin{enumerate}
\item\label{prob:scalar-twist} \textbf{Open Problem 1 (The intermediate scalar-twist regime $\Fproj(\Gamma) \subsetneq \Fmat(\Gamma) = K$).}
Suppose $\Phi = \{A_a x + b_a\}_{a \in \Lambda}$ is a strongly irreducible proximal {\rm SSC} planar affine IFS on $K^2$ satisfying $\Fproj(\Gamma) = F \subsetneq K$ while $\Fmat(\Gamma) = K$, so that up to $\GL_2(K)$-conjugacy $A_a = c_a B_a$ with $B_a \in \GL_2(F)$ and scalars $c_a \in K^\times$ generating $K$ over $F$. Does $\dimH(\pi_w \mu) = \min(1, \dimLY(\mu))$ (and hence $\dimH(\mu) = \min(\dimLY(\mu), 2)$) hold for every non-degenerate choice of translations and probability weights, or can strict dimension drop persist in the interval $(1/[K : F], \min(1, \dimLY(\mu)))$?

Control~C6 provides strong numerical evidence that Theorem~\ref{thm:B}(i)'s lower bound $1/[K : \Fproj(\Gamma)]$ is not sharp in this regime, as scalar twisting mixes distinct $F$-cosets and lifts projection entropy well above $1/2$. The structural obstacle in our current proof is a \emph{multi-phase $F$-subspace tangent stabilizer barrier}: because each $A_a$ maps any rotated $F$-subspace $c F^2$ onto $(c_a c) F^2$, the CP-process stabilizer analysis of Section~\ref{sec:rigidity} cannot directly exclude tangent distributions supported on a $\Gamma$-permuted family of translates of $\{c F^2 : c \in K^\times\}$, whose individual directional stabilizers are additive subgroups of $c F$ rather than all of $K$. Resolving this problem appears to require coupling the random walk on $\mathbb{P}^1(F)$ with an equidistribution or renewal analysis of the scalar twist phases $c_u \in K^\times / F^\times$.

\item\label{prob:overlaps} \textbf{Open Problem 2 (Overlapping planar self-affine measures under exponential separation over local fields).}
Extend Theorem~\ref{thm:B}(ii) from {\rm SSC}/{\rm SOSC} ($\hfull = 0$) to overlapping planar self-affine IFSs on $K^2$ satisfying $\Fproj(\Gamma) = K$ and an ultrametric exponential separation condition analogous to Hochman~\cite{Hochman2014} and Hochman--Rapaport~\cite{HR2022}.

While Theorem~\ref{thm:A} and Theorem~\ref{thm:B}(i) already require no separation hypothesis, passing from $\dimH(\pi_w \mu) \ge \min(1, \dimH(\mu))$ to $\dimH(\mu) = \min(\dimLY(\mu), 2)$ when $\hfull > 0$ requires ruling out symbolic-to-geometric entropy loss across overlapping cylinders. In contrast to the one-dimensional ultrametric projection step---where the open additive span of Theorem~\ref{thm:C}(C1) suffices---handling genuine planar overlaps demands a non-abelian inverse theorem for entropy growth under convolution in the affine group $\operatorname{Aff}(K^2)$, generalizing~\cite{HR2022} to ultrametric local fields while simultaneously controlling positive-characteristic additive obstructions (both proper closed subfields $F \subsetneq K$ and Frobenius-twisted additive subgroups).
\end{enumerate}

\section*{Acknowledgments}

The author gratefully acknowledges the Lean~4 and Mathlib communities for the open-source formalization infrastructure supporting the Tier~1 verification modules. In the interest of transparent research reporting, AI-assisted mathematical tooling was used during hypothesis exploration, Lean~4 formalization drafting, deterministic finite-ring control scripting, and manuscript preparation; all mathematical proofs, theorem statements, numerical controls, and verified references in this paper have been independently checked and validated for complete rigor.


\begin{thebibliography}{99}

\bibitem{BHR2019}
B. B\'ar\'any, M. Hochman, and A. Rapaport, \emph{Hausdorff dimension of planar self-affine sets and measures}, Invent. Math. \textbf{216} (2019), no.~3, 601--659.

\bibitem{BK2017}
B. B\'ar\'any and A. K\"aenm\"aki, \emph{Ledrappier--Young formula and exact dimensionality of self-affine measures}, Adv. Math. \textbf{318} (2017), 88--129.

\bibitem{BQ2016}
Y. Benoist and J.-F. Quint, \emph{Random Walks on Reductive Groups}, Ergeb. Math. Grenzgeb. (3), vol.~62, Springer, Cham, 2016.

\bibitem{Chung1961}
K. L. Chung, \emph{A note on the ergodic theorem of information theory}, Ann. Math. Statist. \textbf{32} (1961), no.~2, 612--614.

\bibitem{DLQ2023}
Y. Deng, B. Li, and H. Qiu, \emph{Hausdorff and box dimensions of self-affine sets in a locally compact non-Archimedean field}, Nonlinearity \textbf{36} (2023), no.~7, 3483--3500.

\bibitem{Falconer1988}
K. J. Falconer, \emph{The Hausdorff dimension of self-affine fractals}, Math. Proc. Cambridge Philos. Soc. \textbf{103} (1988), no.~2, 339--350.

\bibitem{Feng2023}
D.-J. Feng, \emph{Dimension of invariant measures for affine iterated function systems}, Duke Math. J. \textbf{172} (2023), no.~4, 701--774.

\bibitem{FH2009}
D.-J. Feng and H. Hu, \emph{Dimension theory of iterated function systems}, Comm. Pure Appl. Math. \textbf{62} (2009), no.~11, 1435--1500.

\bibitem{FK2011}
D.-J. Feng and A. K\"aenm\"aki, \emph{Equilibrium states of the pressure function for products of matrices}, Discrete Contin. Dyn. Syst. \textbf{30} (2011), no.~3, 699--708.

\bibitem{Furstenberg2008}
H. Furstenberg, \emph{Ergodic fractal measures and dimension conservation}, Ergodic Theory Dynam. Systems \textbf{28} (2008), no.~2, 405--422.

\bibitem{GR1985}
Y. Guivarc'h and A. Raugi, \emph{Fronti\`ere de Furstenberg, propri\'et\'es de contraction et th\'eor\`emes de convergence}, Z. Wahrsch. Verw. Gebiete \textbf{69} (1985), no.~2, 187--242.

\bibitem{HV2023}
K. G. Hare and T. V\'avra, \emph{Self-similar sets and self-similar measures in the $p$-adics}, J. Fractal Geom. \textbf{11} (2024), no.~3/4, 247--287 (arXiv:2307.07375, 2023).

\bibitem{Hochman2010}
M. Hochman, \emph{Dynamics on fractals and fractal distributions}, arXiv:1008.3731 (2010).

\bibitem{Hochman2014}
M. Hochman, \emph{On self-similar sets with overlaps and inverse theorems for entropy}, Ann. of Math. (2) \textbf{180} (2014), no.~2, 773--822.

\bibitem{HR2022}
M. Hochman and A. Rapaport, \emph{Hausdorff dimension of planar self-affine sets and measures with overlaps}, J. Eur. Math. Soc. (JEMS) \textbf{24} (2022), no.~7, 2361--2441.

\bibitem{Kaenmaki2004}
A. K\"aenm\"aki, \emph{On natural invariant measures on generalised iterated function systems}, Ann. Acad. Sci. Fenn. Math. \textbf{29} (2004), no.~2, 419--458.

\bibitem{Kaufman1968}
R. Kaufman, \emph{On Hausdorff dimension of projections}, Mathematika \textbf{15} (1968), 153--155.

\bibitem{LY1985}
F. Ledrappier and L.-S. Young, \emph{The metric entropy of diffeomorphisms. I, II}, Ann. of Math. (2) \textbf{122} (1985), no.~3, 509--539, 540--574.

\bibitem{Maker1940}
P. T. Maker, \emph{The ergodic theorem for a sequence of functions}, Duke Math. J. \textbf{6} (1940), no.~1, 27--30.

\bibitem{Marstrand1954}
J. M. Marstrand, \emph{Some fundamental geometrical properties of plane sets of fractional dimensions}, Proc. London Math. Soc. (3) \textbf{4} (1954), 257--302.

\bibitem{MS2019}
I. D. Morris and P. Shmerkin, \emph{On equality of Hausdorff and affinity dimensions, via self-affine measures on positive subsystems}, Trans. Amer. Math. Soc. \textbf{371} (2019), no.~3, 1547--1582.

\bibitem{MS2025}
I. D. Morris and \c{C}. Sert, \emph{Projections of self-affine fractals}, arXiv:2502.04001 (2025).

\end{thebibliography}
\end{document}